\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.15in,top=1.15in,bottom=1.18in,headheight=15pt,headsep=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,fancyhdr,graphicx,needspace,longtable,tabularx}
\definecolor{ink}{RGB}{26,65,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={OPAC-001 and Ramanujan's Partition Congruences: Explicit Bijections, Optimal Rank and Crank Cycles, and Formal Verification},
 pdfsubject={OPAC-001 and Ramanujan's Partition Congruences: Explicit Bijections, Optimal Rank and Crank Cycles, and Formal Verification},
 pdfkeywords={OPAC-001, Dyson rank, crank, integer partitions, reflected cycles, Lean 4},
 pdfauthor={Simon Watts}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.13}
\newcommand{\scn}{s(N)}
\allowdisplaybreaks[2]
\title{\bfseries\Large OPAC-001 and Ramanujan's Partition Congruences:\\[4pt]
Explicit Bijections, Optimal Rank and Crank Cycles,\\[3pt] and Formal Verification}
\author{Simon Watts}
\date{\small Preprint, version 2 \enspace$\cdot$\enspace 24 December 2026\\[2pt]
First version 23 December 2026}
\newcommand{\gridfloor}[1]{\lfloor #1\rfloor}
\newcommand{\gridceil}[1]{\lceil #1\rceil}
\newcommand{\keepstatement}{\par\needspace{4\baselineskip}}
\AddToHook{env/theorem/before}{\keepstatement}
\AddToHook{env/lemma/before}{\keepstatement}
\AddToHook{env/proposition/before}{\keepstatement}
\AddToHook{env/corollary/before}{\keepstatement}
\begin{document}

\maketitle
\begin{abstract}
For partitions of \(5k+4\) and \(7k+5\) we construct permutations that
advance Dyson's rank by one modulo five and seven, respectively. Every
orbit has the prescribed length and conjugation reverses the permutation.
Signed walks give the rank-class bijections without assuming
equidistribution. A Ferrers boundary algorithm uses equal class sizes
to achieve polynomial evaluation cost. A third construction transfers
strips directly outside an exponentially small proportion of the diagrams.

For a finite set with integer weights and a weight-negating involution,
we characterize the existence of reflected residue-advancing cycles
of odd period \(p\ge3\) and spread at most \(p+1\). When the criterion
holds, one action minimizes spread, maximum jump and total variation
simultaneously. A Laurent quotient and the fixed-point count determine
the cost. We apply the criterion to binary words, ranks and cranks,
and study fibre restrictions for a five-core crank. We give algorithms
for both directions of the optimal actions and distinguish operation
counts from bit complexity. We also derive signed expansions and the
five- and seven-dissections of the rank series. The Lean developments
cover the principal cycle laws, optimization criterion, specified
evaluators and the stored labelled tables. Section~\ref{sec:lean}
records their hypotheses and scope.
\end{abstract}


\medskip\noindent\textbf{Two questions.}
How can a partition determine its own successor in the next rank class?
Once such cycles exist, how far must their integer ranks move?
Theorems~\ref{thm:main} and~\ref{thm:universal} answer these questions
by different methods. Their connection is the distinction between
residue counts and the distribution of the integer values above each residue.
\clearpage
\tableofcontents
\clearpage
\section*{Guide to the main results}
\addcontentsline{toc}{section}{Guide to the main results}
The first column links to each statement. The page locates its statement
and the last column identifies the scope of the associated formal development.
Appendix~\ref{app:lean} gives the declaration index.
\textbf{D} denotes a direct theorem for the stated formal model,
\textbf{H} a result conditional on an additional interface hypothesis,
and \textbf{P} selected components or an alternative formulation.
\textbf{C} denotes a finite computational check and \textbf{W} a
written argument without a corresponding formal claim. A code applies
only to the scope printed alongside it.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}l X r X@{}}
\toprule Result & Statement & p. & Lean coverage\\\midrule
\ref{thm:main} & Explicit OPAC-001 cycles & \pageref{thm:main} & \textbf{D} Both moduli and all admissible sizes\\
\ref{thm:lift} & Signed rank bijections & \pageref{thm:lift} & \textbf{D} Labelled maps and inverse laws\\
\ref{thm:allcoeff} & Coefficient matchings & \pageref{thm:allcoeff} & \textbf{P} Three families at all indices\\
\ref{thm:grid} & Ferrers boundary cycles & \pageref{thm:grid} & \textbf{P} Cycle laws and charged cost model\\
\ref{thm:strips} & Local strip extension & \pageref{thm:strips} & \textbf{P} Permutation and total evaluator\\
\ref{cor:moments} & Coverage and movement & \pageref{cor:moments} & \textbf{P} Cut formulation of the limits\\
\ref{thm:universal} & Optimal reflected cycles & \pageref{thm:universal} & \textbf{D} Criterion and simultaneous minima\\
\ref{cor:fixed} & Fixed-point threshold & \pageref{cor:fixed} & \textbf{D} Feasibility and variation cost\\
\ref{thm:words} & Three-one binary words & \pageref{thm:words} & \textbf{P} Specified word family\\
\ref{thm:interval} & Consecutive modified ranks & \pageref{thm:interval} & \textbf{P} Central capacity and cycle laws\\
\ref{thm:width} & Optimal Dyson rank & \pageref{thm:width} & \textbf{P} All bounds for reflected actions\\
\ref{thm:crankwidth} & Optimal ordinary crank & \pageref{thm:crankwidth} & \textbf{D} All bounds for \(k\ge1\)\\
\ref{thm:eight} & Five-core obstruction & \pageref{thm:eight} & \textbf{P} Finite size-34 bounds\\
\ref{thm:prefix} & One optimal successor & \pageref{thm:prefix} & \textbf{H} Conditional count interface\\
\bottomrule
\end{tabularx}
\end{center}
\paragraph{Dependencies.}
The two principal arguments can be read independently. In the diagram
each arrow records a mathematical input.
\[
\begin{array}{c}
\text{Splicing and coefficient matches (\S\S\ref{sec:splice}--\ref{sec:fe})}\\
\downarrow\\
\text{Labelled walks (\S\ref{sec:extract})}
\ \longrightarrow\ \text{Port cancellation and reflection (\S\ref{sec:divide})}\\
\downarrow\hspace{12em}\downarrow\\
\text{Class counts and boundaries (\S\ref{sec:grid})}
\quad\text{Strip fallback (\S\ref{sec:strips})}
\end{array}
\]
\[
\begin{gathered}
\text{Histogram and fixed objects (\S\ref{sec:universal})}
\longrightarrow\text{Optimization (\S\ref{sec:optimal})}\\
\downarrow\\
\text{Word, rank and crank applications}
\longrightarrow \text{Ordered evaluation (\S\S\ref{sec:prefix}--\ref{sec:cost})}
\end{gathered}
\]

\clearpage\part{Foundations and the OPAC problems}\label{part:1}
The definitions fix the conventions used by both principal theorems. The optimisation criterion requires only the finite weighted system.

\section{Rank cycles for OPAC-001}\label{sec:intro}
Write \(\mathcal{Y}(n)\) for the partitions of \(n\) and
\(\ell(\lambda)\) for the number of parts. Dyson's rank is
\[
 R(\lambda)=\lambda_1-\ell(\lambda),\qquad R(\varnothing)=0.
\]
Conjugation \(J\) of the Ferrers diagram negates the rank. Put
\(A_r(n,p)=\{\lambda\in\mathcal{Y}(n):R(\lambda)\equiv r\pmod p\}\).
When \(p,n\) are understood, write \(A_r\) with the subscript read
modulo \(p\).

Dyson conjectured that the five classes at size \(5t+4\) and the seven
classes at size \(7t+5\) are equinumerous within their respective
progressions~\cite{Dyson}. Atkin and Swinnerton-Dyer proved these
conjectures~\cite{ASD}. In \emph{Open Problems in Algebraic Combinatorics},
Stanton asks for explicit five- and seven-cycles realising these
rank-class bijections (\mbox{OPAC-001}~\cite{Stanton}). We use \(p\) for the modulus.

\begin{theorem}[Explicit OPAC-001 cycles]\label{thm:main}
Let \(p=5\) and \(n\equiv4\pmod5\), or \(p=7\) and \(n\equiv5\pmod7\),
with \(n\ge0\). The algorithm in Section~\ref{sec:how} defines a permutation \(f\) of
\(\mathcal{Y}(n)\) satisfying
\[
 R(f\lambda)\equiv R(\lambda)+1\pmod p,\qquad
 f^p=\mathrm{id},\qquad JfJ=f^{-1}.
\]
Every orbit has length exactly \(p\).
\end{theorem}

\paragraph{A first step at size nine.}
For $p=5$ the signed rule sends $(7,2)$ to $(8,1)$, increasing the
rank from $7-2=5$ to $8-2=6$. Section~\ref{sec:how} traces the winning
label. For a geometric example, the strip action $T$ of
Theorem~\ref{thm:strips} sends the hook $(5,1^4)$ to $(3,1^6)$.
The corner stays in place. Its four neighbours to the right and four
below become two to the right and six below, so the rank changes by
$-4\equiv1\pmod5$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{strip.pdf}
\caption{A reversible strip transfer for $T$. The two brown cells leave the
first row and extend the first column. Within $[2,6]$, add three to
$a-2$ modulo five and restore the offset two. Subtract three in the
same coordinates to move the cells back.}
\label{fig:strip}
\end{figure}

There are two routes to these cycle laws. The first proves equality
of the rank-class sizes as it builds the cycles. The second, in
Theorem~\ref{thm:grid}, uses that equality to compute a different
permutation \(g\) by reading the boundary of one diagram. For example,
at size nine, \(f(7,2)=(8,1)\) whereas \(g(7,2)=(2^3,1^3)\).

The main step in the first route is a construction on individual partitions with a small
auxiliary label. Write \([d]=\{0,\ldots,d-1\}\).

\begin{theorem}[Signed rank bijections]\label{thm:lift}
Under the hypotheses of Theorem~\ref{thm:main}, for every \(r\) there is an
explicit bijection
\[
 \Phi_r:A_r\times[d]\longrightarrow A_{r+1}\times[d],
 \qquad d=\begin{cases}5&p=5,\\14&p=7.\end{cases}
\]
The same signed walk computes both directions from the given partition
and its label, without listing either rank class.
\end{theorem}

\subsection{Computing one successor or predecessor}
\label{sec:how}
Write \(P(n)=|\mathcal{Y}(n)|\). A cycle visits each residue once.
Thus Theorem~\ref{thm:main} proves both equidistribution and
\[
 P(5k+4)\equiv0\pmod5,\qquad P(7k+5)\equiv0\pmod7.
\]
Sorting two classes and pairing equal positions would require their
sizes to agree. Here the signed walk supplies the inverse before
any equality of class sizes is used.

\paragraph{Input and conventions.}
Given \(p\) and a partition \(x\), compute its size and residue
\(r=R(x)\bmod p\). Set \(h=(p-1)/2\).
Each label is a port, numbered from zero. Use the following three
steps, with all residue indices taken modulo \(p\).

\begin{enumerate}
\item \textbf{Evaluate a labelled wire.}
For the pair of classes \(i,i+1\), start with the partition and
port at the leading triangular layer \(m=1-h\). Pair the mark locally
with an endpoint. Alternate the endpoint walk and local pairing
until a mark is reached. For a lower layer use its smaller-size
labelled bijection and continue until back on the leading layer.
The opposite end gives the inverse by the same instructions.
Section~\ref{sec:extract} specifies the elementary moves and signs.
Marks come first in increasing order. Endpoints are ordered by
decoration, family occurrence, endpoint choice and internal copy.
\item \textbf{Remove the ports.}
Each left shape proposes through zero. A right shape accepts the
least port whose inverse arrives at zero. A left input tests its
proposal at its destination. A right input scans its own ports.
Return the other shape on acceptance. Otherwise repeat with residual
wires. To evaluate one such wire follow the preceding wire, crossing
each accepted pair back at the same port number until reaching a
surviving shape. Reverse this path for an inverse query.
Call the resulting maps \(g_i\) and \(g_i^{-1}\).
\item \textbf{Close the cycle.}
Set \(B_0=\mathrm{id}\), \(B_j=g_{j-1}\cdots g_0\) and
\(B_{-j}=J B_j J\) for \(1\le j\le h\). Compute the rank-zero seed
\(s=B_r^{-1}x\) by reversing the indicated composition.
Return \(B_{r+1}s\) for a successor or \(B_{r-1}s\) for a predecessor.
\end{enumerate}

\paragraph{Example.}
For \(x=(7,2)\), \(p=5\), we have \(r=0\). Its proposal reaches
port two of \((8,1)\). The inverse wires at ports zero and one there
come from nonzero ports, so two wins. Hence \(f(x)=(8,1)\).
The inverse test returns \((7,2)\). The next successor is
\((6,1^3)\). Example~\ref{ex:nine} gives a second-round path.

\paragraph{Dependence on choices.}
The return paths use the finite subtraction argument of Doyle and Conway~\cite[Subtraction Theorem]{DC}.
Our construction supplies the signed partition walks and the ordered
labels on which cancellation operates. Changing port order can
change the answer. Section~\ref{sec:grid} removes the need for
ports and rerouting by using counts of boundary completions.
Section~\ref{sec:strips} gives a direct strip rule with a signed fallback.
A uniform geometric move without such a fallback remains open.

\subsection{What can be optimized?}
The cycle laws determine residues and leave considerable freedom in
the integer ranks. In ordinary rank the missing value next to the
smallest rank forces an orbit of spread at least \(p+1\).
Theorem~\ref{thm:width} shows this bound is sharp. In contrast, the
modified rank admits consecutive values on every orbit
(Theorem~\ref{thm:interval}). The general explanation is
Theorem~\ref{thm:universal}. It assigns a defect to each coefficient
of a centred Laurent quotient and takes account of fixed objects at
the centre. When the test passes, the total defect \(D\) gives the
minimum number of exceptional orbits under the spread cap and raises
the minimum total variation by \(2(p-1)D\) above the interval cost.
The particular signed or boundary successor need not realize these optima.

\section{Partitions, ranks, cranks and reflections}\label{sec:notation}
A Ferrers diagram has \(\lambda_i\) left-justified cells in row \(i\),
with rows ordered from longest to shortest. We write \(n\) or \(N\)
for its size. The letter \(N\) also denotes a coefficient energy in
the signed construction, where the weight equation specifies its meaning.
For \(N\ge2\) the Andrews--Garvan crank~\cite{AG} is the largest part
when there are no ones. With \(u>0\) ones, it is the number of parts
strictly larger than \(u\), less \(u\). The reflection for this statistic
is described in Section~\ref{sec:crank}. Sections~\ref{sec:modified}
and~\ref{sec:crank} specify the changes at the two extreme diagrams
for modified statistics.

A reflection \(I\) acts on the objects, while an integer weight \(w\)
records the statistic. The relations \(w(Ix)=-w(x)\) and \(IFI=F^{-1}\)
describe two different symmetries. The first pairs opposite weights.
The second reverses the actual arrows. For an orbit \(\mathcal O\),
its spread is \(\max_{\mathcal O}w-\min_{\mathcal O}w\). The maximum
of these spreads is \(W\), the greatest absolute change along a single
arrow is \(\Delta\), and the sum of these absolute changes is \(V\).
Movement of cells in a diagram is a separate cost, measured in
Section~\ref{sec:strips}.

The second proof uses only equality of the class sizes. Take
cardinalities in Theorem~\ref{thm:lift} and divide by \(d\), or use the
classical rank identities. The Lean boundary development takes the
dissection route independently of port reduction.

\subsection{Context and scope}
Propp asked for a map advancing rank at five~\cite{Propp}. The
cycle and reversal requirements give a common framework for both moduli.
\paragraph{From divisibility to a map.}
Ramanujan's 1919 paper~\cite{Ram1919} established the congruences
modulo five and seven. For example, \(P(9)=30\) is divisible by five.
Dyson's rank conjecture of 1944~\cite{Dyson} says more in this case.
Each rank residue occurs six times. Atkin and Swinnerton-Dyer
proved the rank identities in 1954~\cite{ASD}. The constructive
question posed by Stanton in 2019~\cite{Stanton} asks how to move
between the classes. At size nine, for example, the rule of
Section~\ref{sec:how} specifies which of the six partitions of
residue one follows \((7,2)\). The numerical equality alone does
not specify that choice. For partitions into three parts, Breuer,
Eichhorn and Kronholm~\cite{BEK} use polyhedral geometry to give
explicit permutations whose cycles witness divisibility by primes
congruent to \(-1\) modulo six.

\paragraph{The role of reflection.}
Conjugation already pairs opposite rank residues. Our successor
\(f\) advances the residue and satisfies \(JfJ=f^{-1}\), so the
two maps give an action of the dihedral group of order \(2p\).
There is a distinction between this action on all partitions of
a given size and a reflection of each separate cycle. Conjugation
can exchange two cycles. In Section~\ref{sec:structure} we show
that the cycles it preserves are precisely those whose seed in
residue zero is self-conjugate. 
The action depends on the port order, so the construction does
not single out a unique symmetry of Ferrers diagrams.

\paragraph{Independent work.}
Li, Lin and Zang~\cite{LLZ} solved the same problem independently, in a
preprint submitted to arXiv on 23 December 2026. The first version of
this paper has the same date and was completed without knowledge of
theirs. Their cycles satisfy the three laws of Theorem~\ref{thm:main}
and come from a threshold form of Dyson's row and column symmetry with
a matching on even cycles. At size nine theirs sends \((7,2)\) to
\((3,1^6)\), whereas \(f(7,2)=(8,1)\). They also construct explicit
crank cycles modulo five, seven and eleven without assuming equal class
sizes, and deduce congruences for spt-functions. Neither is done here.

\paragraph{What can be reused?}
The signed walks use the specific rank identities and triangular
weights of Sections~\ref{sec:fe}--\ref{sec:extract}. The reduction in
Section~\ref{sec:divide} needs only a two-sided map on equally
many labelled copies, with fixed port orders. Its return paths
implement finite subtraction~\cite{DC}. The round bound proved
there therefore applies to other finite labelled bijections as
well. Applying it to a different statistic still requires a suitable
labelled map.

The second route separates the rank calculation from a general
observation about binary trees. Given equally many accepted leaves at
a common depth, the rounding rule of Section~\ref{sec:grid} pairs
the leaves using only prefix counts. For partitions, the area and
width give a small table for computing these counts. Extending this
approach to another statistic would require an efficient way to count
its boundary completions.

The coefficient sets in Section~\ref{sec:fe} are motivated by
Hecke--Rogers expansions of the rank generating function. The first two
scalar identities recover equations (2.18) and (2.20) of the preprint version of
Garvan~\cite{Garvan} after a change of variables. See also
Bradley-Thrush~\cite{BT} for related expansions. Garvan discusses
the difficulty of extending this approach to seven in Sections~5--6
of his paper. We use a third family with both a definite quadratic
form and a form restricted to a cone. The feature needed here is an
involution at each individual coefficient. Scalar identities alone
would give no instructions for moving a labelled partition.

Parts~\ref{part:3}--\ref{part:5} treat displacement optima, crank
statistics and core restrictions. Appendices~\ref{sec:garvan}--\ref{sec:five}
return to the signed coefficient identities.

\clearpage\part{Explicit solutions to OPAC-001}\label{part:2}
The signed construction supplies the residue counts used by the boundary algorithm and the permutation used on the strip complement. Neither construction needs the optimality theorem.

\section{Signed sets and alternating paths}\label{sec:splice}
A signed set has signs in \(\{1,-1\}\). Write \(-S\) for reversal of
every sign and \(\sqcup\) for disjoint union, retaining all copy
indices. A \emph{match} on \(S\) is a sign-reversing involution of all
its elements. A match on \(S\sqcup(-T)\) may pair two elements of the
same summand. This freedom will be used when changing lattices.

\begin{lemma}[Splicing]\label{lem:splice}
Let \(S\) be a finite signed set and \(E\subseteq S\). Given a match
on \(S\) and a match on \(S\setminus E\), there is a specified match
on \(E\).
\end{lemma}
\begin{proof}
Use the two matches as edges of different colours, allowing parallel
edges. Start at \(x\in E\) and take the first colour, then alternate
until reaching \(E\) again. Every vertex outside \(E\) has one edge of
each colour. A finite component with an endpoint is a path, so this
walk terminates at a distinct endpoint. The path starts and ends with
the first colour. Its length is odd and its signs alternate. Reversing
the path gives the same rule from its other endpoint.
\end{proof}

This is the form of the involution principle of Garsia and
Milne~\cite{GM} used throughout. We also need a convention for small
ordered lists of distinct decorations with signed sum zero. Retain
the list order within each sign and pair the \(j\)-th positive entry
with the \(j\)-th negative entry. A common change of sign does not
change this rule. We apply it only with the underlying partition or
the unordered lattice coordinates fixed.

Set
\[
 T(m)=\frac{m(m-1)}2,\qquad \sigma(m)=(-1)^m,\qquad
 \mathcal C=\mathbb Z_{\ge0}^2\cup\mathbb Z_{<0}^2 ,
\]
where the two quadrants of integer points form the
cone \(\mathcal C\). The energies of the lattice points are
\[
 Q(a,b)=\frac{a^2+4ab+b^2+a+b}{2},\qquad
 D(a,b)=\frac{3a^2+3b^2+a+b}{2}.
\]
Both are integral. We will use \(Q\) only on \(\mathcal C\).

\section{Signed rank identities and lattice constructions}\label{sec:fe}

For each \(k\in\{1,2,3\}\) we shall match a signed set
\(Y_k(i,N)\) at every power \(i\in\mathbb Z\) and energy \(N\in\mathbb Z\).
The same local construction works for all three values of \(k\).
It relates two neighbouring coefficients. For \(k=1\) this already gives
a descent in energy.

\subsection{The coefficient sets}

A partition term of \(F_k(i,N)\) consists of an integer \(m\), a partition
\(\lambda\) and a copy index \(d\). Take \(d=0\) for \(k=1,2\) and
\(d\in\{0,1\}\) for \(k=3\). The sign is \(\sigma(m)\), the energy is
\(N=T(m)+|\lambda|\), and the power satisfies
\begin{equation}\label{eq:reduced}
   R(\lambda)+km\ \le i <\ R(\lambda)+k(1-m).
\end{equation}
In particular \(m\le 0\). We call this the reduced interval. To obtain it
from just the lower bound on \(i\), pair \(m\) with \(1-m\) whenever both
are allowed, keeping \(\lambda,d\) fixed. The two indices have equal
triangular weight and opposite signs.

A lattice term of \(H_k(i,N)\) is an ordered integer pair \((a,b)\)
with one of the tags in Table~\ref{tab:tags}. Write \(s=a+b\) in the
table. A term of energy \(D(a,b)\) has sign \(\sigma(s)\) and is allowed
on the whole lattice. A term of energy \(Q(a,b)\) is confined to the cone.
Its sign is \(\sigma(s)\) for \(a,b\ge0\) and \(-\sigma(s)\) for
\(a,b<0\). Only the tag \(C\) occurs in two copies, indexed by \(d=0,1\).
Define
\[
   Y_k(i,N)=F_k(i,N)\ \sqcup\ \bigl(-H_k(i,N)\bigr).
\]
In particular the lattice signs in \(Y_k\) are the negatives of the
ones just given. Both parts are finite and empty for \(N<0\). Indeed
\(T(m)\) grows quadratically, and both \(2D\) on the lattice and \(2Q\)
on the cone are at least \(|a|+|b|\). For the negative part of the cone
the mixed term \(4ab\) in \(2Q\) covers the linear terms, since
\(2ab\ge |a|+|b|\).

\begin{table}[htbp]
\centering
\caption{Lattice terms and the translation from side \(0\) to side \(1\).
Each energy is evaluated at \((a,b)\).}\label{tab:tags}
\begin{tabular}{ccccc}
\toprule
\(k\)&Tag&Energy&Power \(i\)&Translation\\
\midrule
1 & \(Q\)    & \(Q\) & \(a-b\)       & \((-1,1)\)\\
2 & \(Q_1\)  & \(Q\) & \(a+2b+1\)    & \((1,0)\)\\
2 & \(Q_2\)  & \(Q\) & \(-a-2b\)     & \((-1,0)\)\\
3 & \(C\) (twice) & \(D\) & \(1+3(a-b)\) & \((1,-1)\)\\
3 & \(D_+,Q_+\)& \(D,Q\) & \(2+3s\)     & \((1,1)\)\\
3 & \(D_-,Q_-\)& \(D,Q\) & \(-3s\)      & \((-1,-1)\)\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{The scalar identities.}
For clarity, we record how to recognise these coefficient sets in
generating functions. This calculation is independent of the
construction of the matches. Here we work in
\(\mathbb Z[z,z^{-1}][[q]]\), before reducing any powers modulo \(p\).
Write \(\mathcal R(z,q)=
\sum_\lambda z^{R(\lambda)}q^{|\lambda|}\), let \(b_1=b_2=1\),
\(b_3=2\), and write \(s(S)\) for the sum of the signs on \(S\).
The interval in \eqref{eq:reduced} gives
\begin{align*}
 (1-z)\sum_{i,N}s(F_k(i,N))z^i q^N
 &=b_k\mathcal R(z,q)\sum_{m\le0}
     \sigma(m)(z^{km}-z^{k(1-m)})q^{T(m)}\\
 &=b_k\mathcal R(z,q)\sum_{m\in\mathbb Z}
     \sigma(m)z^{km}q^{T(m)}.
\end{align*}
The Jacobi triple product writes the last sum as
\((1-z^k)\prod_{j\ge1}(1-q^j)(1-z^kq^j)(1-z^{-k}q^j)\).
Thus the scalar form of the match replaces the series of \(F_k\)
by the series of \(H_k\) in this calculation.

To see the first two Hecke--Rogers sums explicitly, put \(j=b\)
and take \(u=a+2b\) for \(b\ge0\), \(u=-a-2b-1\) for \(b<0\).
Then \(u\ge2|j|\), the energy is
\((u^2+u-3j^2-j)/2\), and the lattice sign in \(H_k\) is
\(\sigma(u+j)\). For \(H_2\) the powers are \(u+1,-u\).
For \(H_1\) they are \(u-3j\) when \(j\ge0\) and \(-u-3j-1\)
when \(j<0\). Averaging the first-family expression with its image
under \(z\mapsto z^{-1}\) leaves it unchanged by symmetry in
\(a,b\). In the negative half, replacing \(j\) by \(-j\) gives the
second pair of powers \(\pm(u-3j+1)\) with \(j>0\). These are the two expansions cited in Section~\ref{sec:intro}.
We next give the combinatorial construction.

\begin{proposition}\label{prop:fe}
Put \(i'=i+k^2-3\) and \(N'=N+i-1+T(k)\). There is an explicit
sign-reversing involution on
\begin{equation}\label{eq:fe}
      Y_k(i,N)\ \sqcup\ \sigma(k)Y_k(i',N').
\end{equation}
Consequently a match on either coefficient gives a match on the other.
\end{proposition}

\begin{proof}
Call the two summands sides \(0\) and \(1\). All signs below include
the factor \(\sigma(k)\) on side \(1\). We first enlarge the partition
terms and construct a match on the enlarged set. A second matching will
remove the extra terms.

\paragraph{Three kinds of partition vertices.}
Fix \(m,d\), put \(c=i-km\), and introduce vertices as follows.
\[
\begin{array}{cclc}
\text{vertex}& \text{rank condition}&\text{energy condition}&\text{sign}\\
\hline
 L_m(\lambda)& R(\lambda)\le c   & T(m)+|\lambda|=N   & \sigma(m)\\
 U_m(\mu)    & R(\mu)\le c-3     & T(m+k)+|\mu|=N'    & \sigma(m)\\
 M_m(\mu)    & \text{none}       & T(m+k)+|\mu|=N'    & -\sigma(m)
\end{array}
\]
The suppressed copy index is preserved until the boundary step.
The vertices \(L,U\) use just the lower power bound of
\eqref{eq:reduced} on sides \(0,1\), respectively. Indeed, the actual
partition index on side \(1\) is \(m+k\), so
\(i'-k(m+k)=c-3\) and \(\sigma(k)\sigma(m+k)=\sigma(m)\).
The middle vertices \(M\) allow every partition of the indicated size.
The enlarged set is finite by the same triangular weight bound as before.

\paragraph{The partition matching.}
Pair \(U_m(\mu)\) with \(M_m(\mu)\). The remaining middle vertices have
\(R(\mu)\ge c-2\). To match these with \(L_m(\lambda)\), delete the first
column of \(\lambda\), discard zero rows, and prepend a row of length
\[
     w=\ell(\lambda)+c-1,
\]
omitting this row if \(w=0\). Write \(\mu\) for the result.
The case \(\lambda=\varnothing,\ c=0\) is set aside. In all other cases
\(w\ge0\) and the largest remaining row has length at most \(w\), by
\(R(\lambda)\le c\). Thus the largest part of \(\mu\) is \(w\), using
zero as the width of the empty partition, and
\[
 R(\mu)\ge w-\ell(\lambda)-1=c-2,\qquad
 |\mu|=|\lambda|+c-1.
\]
The energy is correct because \(T(m+k)=T(m)+km+T(k)\).

Conversely, let \(w\) be the largest part of \(\mu\). Remove it if present,
add one to every remaining row, and pad with ones to length \(w-c+1\).
For nonempty \(\mu\) this length is at least \(\ell(\mu)-1\).
For empty \(\mu\) the rank bound gives \(c\le2\), so precisely
\(\mu=\varnothing,\ c=2\) must be set aside. In every allowed case the
result has width at most \(w+1\), hence rank at most \(c\).
These two operations undo each other, including the case \(w=0\) when
the inverse consists entirely of ones or is empty. The two exposed
vertices, with their required indices, are therefore
\[
\begin{array}{cclcc}
 &\text{vertex}& i & N &\text{sign}\\
\hline
 Z_m & L_m(\varnothing) & km & T(m) & \sigma(m)\\
 W_m & M_m(\varnothing) & km+2 & T(m)-1 & -\sigma(m).
\end{array}
\]

\paragraph{Translation and boundary matching.}
Translate the lattice terms of side \(0\) by Table~\ref{tab:tags}, keeping
the tag and copy. Use inverse translation on side \(1\).
For a \(Q\)-term require the endpoints to lie in the same half of the cone.
In table order, the energy increments are
\[
 a-b-1,\quad a+2b+1,\quad -a-2b,\quad
 3(a-b)+3,\quad 3s+4,\quad -3s+2.
\]
Each is \(i-1+T(k)\) for the corresponding power. The power increment
is \(k^2-3\), and the change in \(a+b\) has parity \(1-k\).
The extra sign of side \(1\) therefore gives opposite signs.

The unmatched lattice terms occur precisely where a coordinate would
move from \(0\) to \(-1\) or from \(-1\) to \(0\). Table~\ref{tab:boundary}
pairs them with the exposed partition vertices. In the table \([j]B(a,b)\)
denotes the term with tag \(B\) on side \(j\).
For \(k=3\), copy \(d=0\) uses the displayed order and \(d=1\) its
transpose in each strict range. In the equality cases the two entries
are given in copy order.

\begin{table}[htbp]
\centering
\caption{All exposed partners. On the first line \(Z_1\) and \(W_{-1}\)
are paired directly.}\label{tab:boundary}
\small
\begin{tabular}{ccll}
\toprule
\(k\) & Vertex & Range & Partner\\
\midrule
1 & \(Z_m\) & \(m\le0,\ m=1,\ m\ge2\)
  & \([0]Q(0,-m),\ W_{-1},\ [1]Q(-1,1-m)\)\\
1 & \(W_m\) & \(m\le-2,\ m=-1,\ m\ge0\)
  & \([0]Q(m+1,-1),\ Z_1,\ [1]Q(m,0)\)\\
\midrule
2 & \(Z_m\) & \(m\le0,\ m>0\)
  & \([0]Q_2(0,-m),\ [1]Q_2(-1,-m)\)\\
2 & \(W_m\) & \(m<-1,\ m\ge-1\)
  & \([0]Q_1(-1,m+1),\ [1]Q_1(0,m+1)\)\\
\midrule
3 & \(Z_m\) & \(m<0,\ m>0\)
  & \([0]Q_-(0,-m),\ [1]Q_-(-1,-m-1)\)\\
3 & \(Z_0\) & \(m=0\)
  & \([0]Q_-(0,0),\ [1]Q_-(-1,-1)\)\\
3 & \(W_m\) & \(m<-2,\ m>-2\)
  & \([0]Q_+(-1,m+1),\ [1]Q_+(0,m+2)\)\\
3 & \(W_{-2}\) & \(m=-2\)
  & \([0]Q_+(-1,-1),\ [1]Q_+(0,0)\)\\
\bottomrule
\end{tabular}
\end{table}

For completeness, the boundary checks use
\[
 Q(0,t)=Q(t,0)=T(-t),\qquad
 Q(-1,t)=Q(t,-1)=T(t-1)-1.
\]
Substituting in the table and subtracting \(j(k^2-3)\) from the power
and \(j(i-1+T(k))\) from the energy gives \((km,T(m))\) in the
\(Z_m\) rows and \((km+2,T(m)-1)\) in the \(W_m\) rows.
For example, \([1]Q_-(-1,-m-1)\) has power \(3m+6\) and energy
\(T(-m-2)-1=T(m)+3m+2\).
The sign of each lattice entry is
\(-\sigma(a+b+jk)\) on the nonnegative half and
\(\sigma(a+b+jk)\) on the negative half. This gives
\(-\sigma(m)\) for the \(Z_m\) partners and \(\sigma(m)\) for the
\(W_m\) partners. The direct pair for \(k=1\) has \((i,N)=(1,0)\)
and opposite signs. To invert the table, the tag and side determine
the possible moving coordinates. At each boundary the stationary or
other coordinate determines \(m\) uniquely. Only the double crossings
for \(k=3\) allow both coordinates at the boundary, and the specified
copy rule separates them. This completes the first matching.

\paragraph{Removing the extra vertices.}
On \(L\) use \(m\mapsto1-m\) whenever the partner satisfies the rank
bound. On \(U\) and \(M\) the reflection of the actual index \(m+k\)
gives \(m\mapsto1-m-2k\). Apply it on \(U\) when the partner is allowed
and on \(M\) unconditionally. These reflections preserve weight, reverse
sign and have no integer fixed points. Their unmatched vertices are exactly
the two reduced partition sets, by \eqref{eq:reduced}, together with all
lattice terms. Lemma~\ref{lem:splice} now gives a match on \eqref{eq:fe}.
A second application removes either summand for which a match is given,
since multiplying all signs on that summand by a common sign preserves
its matching.
\end{proof}

\begin{lemma}\label{lem:first}
There is a match on \(Y_1(i,N)\) for every \(i,N\in\mathbb Z\).
\end{lemma}
\begin{proof}
For negative energy the coefficient is empty. If \(i\le0\), use the
match at \((i-2,N+i-1)\) in Proposition~\ref{prop:fe}. If \(i>0\),
use the proposition in the other direction with the match at
\((i+2,N-i-1)\). In both cases the required energy is strictly smaller,
so induction gives the stated construction.
\end{proof}

\subsection{From the first family to the definite lattice}\label{sec:bridge}

For the next specialisation we need to retain the weight while allowing
the power to change. On the reduced partition side of the first family
write $j=i-R(\lambda)$. Forgetting $i$ then gives the triples
\[
    (m,j,\lambda),\qquad m\le j\le -m,
    \qquad N=T(m)+|\lambda|,\qquad \text{sign }\sigma(m).
\]
The coordinate $j$ is retained, so $i$ can always be recovered.

\begin{lemma}\label{lem:bridge}
At each weight $N$ there is an explicit sign-reversing involution on the
disjoint union of these triples and the ordered pairs $(a,b)\in\mathbb Z^2$
with $D(a,b)=N$, the latter given sign $-\sigma(a+b)$.
\end{lemma}

\begin{proof}
We first change coordinates, then perform two cancellations. Only the
exceptions to both cancellations will be paired with lattice points.

\smallskip
\noindent\textit{Charge and two strict partitions.}
Put
\[
 t=\begin{cases}m& j<0,\\1-m&j\ge0,\end{cases}
 \qquad
 I(t)=[\min(0,t),\max(0,t))\cap\mathbb Z .
\]
The new constraint is $j\in I(t)$, and the inverse is
$m=\min(t,1-t)$. In particular $T(t)=T(m)$.

Pad $\lambda$ by zeros and let $d$ be the number of nonnegative terms
of the strictly decreasing sequence $\lambda_\nu+t-\nu$, indexed from $\nu=1$.
Set $c=d-t$. Since $d\ge\max(t,0)$ we have $c\ge0$, and the tail
$\mu=(\lambda_{d+1},\lambda_{d+2},\ldots)$ has largest part at most $c$.
Form two strict lists
\[
 U_\nu=\lambda_\nu+t-\nu\quad(1\le \nu\le d),\qquad
 B_\nu=(J\mu)_\nu+c+1-\nu\quad(1\le \nu\le c),
\]
where $J\mu$ is also padded by zeros. The entries of $U$ are
nonnegative and those of $B$ positive. Write $z\in\{0,1\}$ for the
indicator that $0$ occurs in $U$, and $A$ for the positive entries of $U$.
Thus $A$ and $B$ are partitions into distinct parts.

Conversely, append a zero to $A$ if $z=1$ to recover $U$. Set
$d=\ell(A)+z$, $c=\ell(B)$ and $t=d-c$. Subtract the staircase
$(c,c-1,\ldots,1)$ from $B$ and conjugate the result to recover $\mu$.
Strict decrease gives a weakly decreasing nonnegative difference.
The first $d$ rows of $\lambda$ are $U_\nu+\nu-t$, followed by $\mu$.
They are weakly decreasing, and when $d>0$ their last entry is
$U_d+c\ge c$. Hence the rows fit together. Zero rows are discarded.
The next position $\lambda_{d+1}+t-d-1$ is negative, so the forward
procedure recovers exactly $d$ entries, even when zero rows were discarded.
The weight follows by summation,
\[
 |A|+|B|=|\lambda|+dt-\frac{d(d+1)}2+\frac{c(c+1)}2
         =|\lambda|+T(t).
\]

\smallskip
\noindent\textit{Toggling the zero position.}
For fixed $A,B$ write $u=\ell(A)-\ell(B)$, so $t=u+z$.
The two intervals $I(u)$ and $I(u+1)$ differ only at $j=u$.
For $j\ne u$ toggle $z$ and retain $A,B,j$. If $j<0$ both charges
are negative and $m=t$ in both cases. Otherwise both are positive and
$m=1-t$ in both cases. Thus the two values of $m$ differ by one and the
sign reverses.

There is exactly one remaining state per pair $A,B$. It has $j=u$ and
$z=0$ for $u<0$, $z=1$ for $u\ge0$. In this state $m=-|u|$, and hence
the sign is $\sigma(u)=(-1)^{\ell(A)+\ell(B)}$. Whenever we alter $A,B$
below, we recompute this unique state before applying the inverse
change of coordinates.

\smallskip
\noindent\textit{Franklin's involution~\cite{Franklin}.}
For a nonempty strict partition with $h$ parts let $s$ be its smallest
part and $v$ the length of the initial run of consecutive decreasing parts.
If $s\le v$ and $s<h$, remove the last part and increase the first $s$
parts by one each. The new initial run has length exactly $s$ and the new
smallest part exceeds $s$. If the run fills the new partition, the
smallest part is at least $s+2$.

If $s>v$ and either $v<h$ or $s>v+1$, decrease the first $v$ parts
by one each and append a part $v$. When $v<h$, the gap following the
run was at least two. When $v=h$, the condition $s>v+1$ keeps the
decreased last part strictly above the appended part. The result has
smallest part $v$ and initial run of length at least $v$. These two
rules therefore undo each other, preserve weight and change length by one.
The exceptions, left fixed, are
\[
 E_0=\varnothing,\qquad
 E_{-h}=(2h-1,\ldots,h),\qquad
 E_h=(2h,\ldots,h+1)\qquad(h\ge1).
\]
They satisfy $|E_a|=(3a^2+a)/2$ and $\ell(E_a)=|a|$.

Apply the rule to $A$ if possible, and otherwise to $B$ if possible.
The same component is selected on the return step. If both are
exceptional, pair $(E_a,E_b)$ with the ordered lattice point $(a,b)$.
Their common weight is $D(a,b)$ and their signs are opposite.
From a lattice point the inverse constructs these two exceptions and
their unique remaining state. This accounts for every object, including
the two objects of weight zero.
\end{proof}

\subsection{Specialisations and descent for the higher coefficients}
\label{sec:higher}

For $k=2$ the translation in Proposition~\ref{prop:fe} changes the
power by one, so it suffices to match one power at every energy.
For $k=3$ the step is six. We shall use two different ways of grouping
the powers to handle the resulting base cases.

For $k=2,3$ put
\[
  W_k(i,N)=\bigsqcup_{t\in\mathbb Z} Y_k(i+kt,N-t),
  \qquad
  V_k(i,N)=\bigsqcup_{t\in\mathbb Z} Y_k(i+kt,N).
\]
In either group every object retains its power $h=i+kt$ and its
individual energy $M$. Thus $W_k$ fixes $M+h/k=N+i/k$ and $V_k$ fixes
$M=N$, both at prescribed $h\bmod k$.

Both groups are finite. For a partition term, $M=T(m)+|\lambda|$.
By the reduced interval \eqref{eq:reduced} and $R(\lambda)\ge-|\lambda|$,
\[
 M+h/k \ \ge\ T(m)+m+(1-1/k)|\lambda|.
\]
The right side bounds both $|m|$ and $|\lambda|$ when the left side is
fixed, since $T(m)+m=m(m+1)/2$. Fixing $M$ also bounds these quantities,
and the interval bounds $h$. For a lattice term, write $L=|a|+|b|$.
The bounds $M\ge(a^2+b^2-L)/2$ and $|h|\le 3L+2$ follow from
Table~\ref{tab:tags}, using $ab\ge0$ on the cone. Hence both $M$ and
$M+h/k$ tend to infinity with $L$.

We will repeatedly use the following consequence of
Lemma~\ref{lem:splice}. Given a matching of an entire group and a
matching within each summand for $t\ne0$, we can match $Y_k(i,N)$.
Starting in the $t=0$ summand, take a group edge. If the result has
$t\ne0$, take that summand's edge, then another group edge, and
continue until returning to the $t=0$ summand. Finiteness and
reversibility give a terminating, sign-reversing involution.

\subsection{The weighted groups}

\begin{lemma}\label{lem:weighted}
There are explicit sign-reversing involutions on $W_2(i,N)$ for every
$i$, and on $W_3(i,N)$ for $i\not\equiv0\pmod3$.
\end{lemma}
\begin{proof}
For the partition terms keep $\lambda$ and any copy label fixed.
Write $R=R(\lambda)$ and change the power and index by
\[
 (h,m)\longmapsto
 \begin{cases}
   (h-km,m+1),&h<R,\\
   (h+k(m-1),m-1),&h\ge R .
 \end{cases}
\]
Indeed, in the first case $m<0$ and the new power lies in
$[R,R-km)$. This is exactly the portion at or above $R$ of the
interval for $m+1$. The second line is its inverse. The parity of
$m$ changes, and $T(m+1)-T(m)=m$ proves invariance of $M+h/k$.

For the $k=2$ lattice terms use $j=b$ and set
\[
 u=\begin{cases}a+2b,&b\ge0,\\-a-2b-1,&b<0.\end{cases}
\]
The cone condition is equivalent to $u\ge2|j|$, with $a$ recovered
from the corresponding line. Call the two entries at $(u,j)$ plus and
minus according as their powers are $u+1$ and $-u$. Thus plus is $Q_1$
for $j\ge0$ and $Q_2$ for $j<0$. These names specify the powers only.
Both entries have energy and sign in $Y_2$ given by
\[
 E(u,j)=\frac{u^2+u-3j^2-j}{2},\qquad \sigma(u+j+1).
\]
Pair plus at $(u,j)$ with minus at $(u+1,j)$. Their powers are
congruent modulo two and
\[
 E(u+1,j)-(u+1)/2=E(u,j)+(u+1)/2.
\]
This leaves just minus at $(2|j|,j)$ for each $j$. Its power is even,
its weighted energy is $E(2|j|,j)-|j|=T(j)$, and its sign is
$\sigma(j+1)$. Pair this entry with the corresponding one for $1-j$.

For $k=3$ only $C,D_+,Q_+$ occur in the indicated residue classes.
On either copy of $C$ and on $D_+$ send $a$ to $-1-a$, fixing $b$.
The energy $D$ increases by $2a+1$ and the power decreases by
$3(2a+1)$. The sign reverses since $a$ changes parity.
On $Q_+$ send $(a,b)$ to $(-1-a,-1-b)$. The energy $Q$ increases by
$2(a+b+1)$ and the power decreases by $6(a+b+1)$. This exchanges the
two regions of the cone while preserving the parity of $a+b$, so it
also reverses sign. All three rules preserve the power modulo three
and are involutions.
\end{proof}

\subsection{The fixed-energy groups for the third family}

\begin{lemma}\label{lem:flat}
For $v=1,2$ the group $V_3(v,N)$ has an explicit sign-reversing
involution.
\end{lemma}
\begin{proof}
In the reduced interval for a partition term put $R=R(\lambda)$ and
let $\delta$ be the least nonnegative residue of $v-R$ modulo three.
The powers in this residue class are exactly
\[
   h=R+3j+\delta,\qquad m\le j\le -m .
\]
Indeed, $j=\lfloor(h-R)/3\rfloor$ gives the inverse. Keep the label
$d\in\{0,1\}$ of the partition copy. Each copy has now been identified
with one full set of the triples $(m,j,\lambda)$ of
Lemma~\ref{lem:bridge}, with energy and sign unchanged.

If $v=1$, assign lattice copy $d$ of $C$ to partition copy $d$.
If $v=2$, assign $D_+$ to copy zero and $Q_+$ to copy one. In each
case retain $(a,b)$ and forget the power, which is determined by the
tag. These assignments exhaust the lattice terms by
Table~\ref{tab:tags}. For $C$ and $D_+$ the lattice side consists of
all definite points with the signs of the signed difference, so we
use Lemma~\ref{lem:bridge}. For $Q_+$ use Lemma~\ref{lem:first}
over all powers at energy $N$. In this identification a partition
triple has first-family power $R+j$, and a cone point has
first-family power $a-b$. After applying the corresponding matching,
restore the powers and copy labels by the inverse identifications.
\end{proof}

\subsection{From groups to individual powers}

\begin{theorem}\label{thm:allcoeff}
For $k=1,2,3$ and all integers $i,N$ there is an explicit
sign-reversing involution of $Y_k(i,N)$.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:first} covers $k=1$. For the other two families, a
matching at either end of a translation in Proposition~\ref{prop:fe}
gives a matching at the other end by splicing. A uniform change of sign
on a summand leaves its matching valid. We use only finite chains of
these translations.

\paragraph{The second family.}
The translation takes $(i,N)$ to $(i+1,N+i)$. Thus for any $j$ a
matching at $(0,B)$ gives one at $(j,B+T(j))$ by $|j|$ steps, since
$T(j+1)-T(j)=j$. Construct the base matchings by induction on $B$,
using the empty matching for $B<0$. At $(0,B)$ use $W_2(0,B)$ and
Lemma~\ref{lem:weighted}. The summand at $t\ne0$ has coordinates
$(2t,B-t)$ and needs only the base energy
\[
 B-t-T(2t)=B-2t^2<B .
\]
Splicing therefore solves the base case at energy $B$. For arbitrary
$(i,N)$ start at $B=N-T(i)$.

\paragraph{The third family.}
First deal with $i\not\equiv0\pmod3$. Set $r\in\{0,1\}$ equal to
$i-1\bmod3$. There are two possible base powers
\[
 i_-=1+(r-3),\qquad i_+=1+r .
\]
Write $i=1+b+6u$ with $b\in\{r-3,r\}$ and $u\in\mathbb Z$, uniquely.
Define $C_b(u)=u(3u+b)$. The translation takes $(i,N)$ to
$(i+6,N+i+2)$. Since
\[
 C_b(u+1)-C_b(u)=6u+b+3 ,
\]
we can transfer a matching at $(1+b,B)$ to $(1+b+6u,B+C_b(u))$
in $|u|$ steps. It remains to construct the two base matchings.

Again start with empty matchings at negative base energies. At each
$B\ge0$, construct the matching for $i_-$ first, using $W_3(i_-,B)$.
The summand at $t\ne0$ has coordinates $(i_-+3t,B-t)$. The following
table gives the base power it needs and the amount to subtract from $B$
to obtain its base energy.
\[
\begin{array}{ccc}
\toprule
t & \text{base power} & \text{decrease}\\
\midrule
2u   & i_- & C_{r-3}(u)+2u=3u^2+(r-1)u\\
2u+1 & i_+ & C_r(u)+2u+1=3u^2+(r+2)u+1\\
\bottomrule
\end{array}
\]
The first decrease is positive for $u\ne0$. The second is positive
for all integers $u$ since $r+2\le3$. Thus Lemma~\ref{lem:weighted}
and the earlier base matchings suffice.

Next use $V_3(i_+,B)$ and Lemma~\ref{lem:flat}. Here $i_+=1$ or $2$,
and the other summands have coordinates $(i_++3t,B)$. For $t=2u\ne0$
we need base $i_+$ at energy $B-C_r(u)<B$. For $t=2u-1$ we need
base $i_-$ at energy $B-C_{r-3}(u)$. Now
\[
 C_{r-3}(u)=3u(u-1)+ru\ge0
\]
for integral $u$, with equality just at $u=0$ or at $r=0,u=1$.
Both ties use the matching already constructed for $i_-$ at $B$.
This completes the induction, including the cases in which a
translated summand has negative base energy.

Finally, for $i\equiv0\pmod3$ use the sign-preserving identification
with $Y_3(2-i,N)$. On partition terms apply $J$ and replace $i$ by
$2-i$, preserving $m$ and the copy label. Negating the rank in
\eqref{eq:reduced} verifies the new interval, with the shift by two
accounting for its strict upper endpoint. On $C$ interchange $a,b$,
retaining the label. On the other lattice terms exchange $D_+$ with
$D_-$ and $Q_+$ with $Q_-$, retaining the coordinates. These rules
are involutive and give the indicated power. Transport the matching
at $2-i\equiv2\pmod3$ back through this identification.
\end{proof}

\section{Extracting the labelled bijections}\label{sec:extract}

We now work with a fixed admissible pair \(p,n\) as in
Theorem~\ref{thm:main}. To locate the rank classes \(A_r,A_{r+1}\), put
\[
 h=(p-1)/2,\qquad \gamma=T(h),\qquad E=n+\gamma,\qquad \tau=r+\gamma.
\]
We shall compare the two powers contributed by the endpoints of
each reduced interval. The choice of \(E\) shifts the desired
partition size to the first surviving triangular weight.
The energy in this section is \(E\). Powers are taken in
\(\mathbb Z/p\mathbb Z\). A polynomial in \(\mathbb Z[z]/(z^p-1)\)
will be written as a vector of coefficients in the order \(0,1,\ldots,p-1\).

\subsection{A signed set at one residue}

Write \(Y_k=\bigsqcup_iY_k(i,E)\), retaining the power of each term.
The monomial \(z^w\) adds \(w\) to that power. A negative coefficient
reverses signs and an absolute coefficient \(b\) makes \(b\) distinct
copies. In this notation form
\begin{equation}\label{eq:combo}
 \Omega_p(z)(1-z)L_p,\qquad
 \begin{array}{ccl}
 p & \Omega_p(z)&L_p\\
 \hline
 5&-z+2z^2-z^3 &(1+z)Y_1-Y_2\\
 7&1-2z+z^2 &-2(z^4+z^5)Y_1+2(z^3+z^4+z^5)Y_2+Y_3 .
 \end{array}
\end{equation}
The third family already has two copies on its partition side.
Retain only terms of power \(\tau\) modulo \(p\). All sets are finite
since the energy bounds the partition sizes and the lattice
coordinates, and the reduced intervals are finite.

Here are the decoration conventions. The four occurrences of \(\Omega_p\)
are indexed in order of exponents \(1,2,2,3\) for five and \(0,1,1,2\)
for seven. Write \(\alpha\) for such an occurrence and \(u_\alpha\)
for its exponent. Its sign is \(\sigma(u_\alpha)\). Each occurrence
in \(L_p\) specifies a family \(k\), a shift \(w\), a copy number and
a sign \(\eta\). Order the occurrences by \(k\), then \(w\), then copy
number, always increasing and starting copy numbers at zero. Write
\(e=0,1\) for the two terms of \(1-z\). A term of original power \(i\)
has final power and sign multiplier
\begin{equation}\label{eq:decs}
 i+u_\alpha+w+e,\qquad \sigma(u_\alpha)\eta\,\sigma(e).
\end{equation}
Keep \(\alpha\), the occurrence in \(L_p\), and \(e\) fixed.
The internal copy index \(d\) of the third family belongs to the
coefficient being matched and may change. Apply Theorem~\ref{thm:allcoeff} at the
original power \(i\). This matches the entire retained set.

For a fixed partition term and fixed \(\alpha,k,w\) and copies,
put \(l=R(\lambda)+km\), \(b=R(\lambda)+k(1-m)\).
For \(l<i<b\) pair \((i,0)\) with \((i-1,1)\) in the coordinates
\((i,e)\). This preserves the final power and reverses the sign.
The only remaining terms are
\[
 (l,0),\quad (b-1,1).
\]
Their powers before adding \(u_\alpha+w\) are \(l,b\).
By Lemma~\ref{lem:splice} we have a match on the union of these
endpoints and all retained lattice terms. We must next remove the
lattice terms without losing any endpoints.

\subsection{Matching the lattice terms}\label{sec:lattice}

For a fixed occurrence \(\alpha\), let \(v=\tau-u_\alpha\bmod p\).
Hold fixed the form \(Q\) or \(D\) and an unordered pair of coordinates
of energy \(E\). Take all its distinct orders. The sign in \(-H_k\)
is common to these orders and tags of the fixed form. Denote it by
\(\epsilon_Q(a,b)\) or \(\epsilon_D(a,b)\), respectively, so that
\[
 \epsilon_Q(a,b)=
 \begin{cases}-\sigma(a+b)&a,b\ge0,\\ \sigma(a+b)&a,b<0,\end{cases}
 \qquad \epsilon_D(a,b)=-\sigma(a+b).
\]
Temporarily suppress this sign and \(\sigma(u_\alpha)\).

\paragraph{Five.}
Here \(E\equiv0\pmod5\). Only \(Q\) occurs. Before multiplication
by \(1-z\), each order contributes
\[
 B(a,b)=(1+z)z^{a-b}-z^{a+2b+1}-z^{-a-2b}.
\]
The unordered residue pairs solving \(2Q\equiv0\pmod5\) are
\((0,0),(0,4),(3,3),(3,4)\). For equal residues \(B=0\) already.
For the two other pairs \(B(a,b)=-B(b,a)\) by substitution.
Thus at every \(v\) the signed list balances, including when \(a=b\)
and there is only one order.

\paragraph{Seven.}
Now \(2E\equiv2\pmod7\). The contributions at one order before
multiplication by \(1-z\) are
\begin{align*}
 B_Q(a,b)={}&-2(z^4+z^5)z^{a-b}
     +2(z^3+z^4+z^5)(z^{a+2b+1}+z^{-a-2b})\\
 &\quad+z^{2+3(a+b)}+z^{-3(a+b)},\\
 B_D(a,b)={}&2z^{1+3(a-b)}+z^{2+3(a+b)}+z^{-3(a+b)} .
\end{align*}
Table~\ref{tab:res} gives the complete residue calculation.
For example, for \((a,b)=(0,1)\) the first summand of \(B_Q\)
contributes \(-2(z^3+z^4)\), and the two powers in its second
summand are \(3,5\) modulo seven. To reproduce the whole table,
for \(a=0,\ldots,6\) and \(b=a,\ldots,6\) retain the pairs satisfying
\(a^2+4ab+b^2+a+b\equiv2\) for \(Q\), or
\(3a^2+3b^2+a+b\equiv2\) for \(D\). Add each displayed polynomial
to its transpose, reducing each power modulo seven.

\begin{table}[htbp]
\centering
\caption{Unordered residue pairs and the contribution of both orders
in modulus seven. No diagonal occurs.}\label{tab:res}
\begin{tabular}{ccc}
\toprule
Form & Residues & \(B(a,b)+B(b,a)\)\\
\midrule
\(Q\)&\((0,1),(0,5),(1,2),(2,4)\)&\((4,4,4,2,2,2,2)\)\\
\(D\)&\((0,3),(0,6),(2,3),(2,6)\)&\((0,0,0,2,2,2,2)\)\\
\bottomrule
\end{tabular}
\end{table}

Multiplication by \(1-z\) gives \(2(1-z^3)\) for \(Q\) and
\(-2(1-z^3)\) for \(D\). For \(v=0,3\) insert one auxiliary object
at each order of the fixed pair. With the suppressed signs restored,
the sign of this object for form \(G\in\{Q,D\}\) is
\begin{equation}\label{eq:aux}
 \sigma(u_\alpha)\epsilon_G(a,b)
 (-1)^{\mathbf 1_{G=D}+\mathbf 1_{v=0}} .
\end{equation}
There are two orders, so the auxiliaries exactly balance the list.

\paragraph{Cancelling the auxiliaries.}
For either modulus, pair the balanced list by the convention of
Section~\ref{sec:splice}. Take increasing coordinate order first,
then decreasing order if distinct. Within one order take the auxiliary
first if present, then the occurrences of \(L_p\) in the stated order,
then \(e\), tag and internal copy number, filtering for the required
power. The tag order is \(Q,Q_1,Q_2,C,D_+,Q_+,D_-,Q_-\).
For five this finishes the lattice matching.

For seven it remains to match the auxiliaries by themselves.
At fixed energy take the union over all powers of the first-family
match of Lemma~\ref{lem:first}. Its partition terms are precisely the
triples of Lemma~\ref{lem:bridge}. Adjoin the match of that lemma with
all its signs reversed. Pair identical triples in these two copies
and splice them out. This leaves a match on ordered cone points with
sign \(\epsilon_Q\) and ordered definite points with sign
\(-\epsilon_D\). A matched pair can belong to the same form. At fixed
\(\alpha,v\) these are exactly the signs of \eqref{eq:aux} up to a
common factor. The auxiliary set contains every such ordered point
of energy \(E\), since neither form has a diagonal at this residue.
Use this match to splice out the auxiliaries. We now have a match on
the lattice terms alone. A further application of Lemma~\ref{lem:splice}
to the endpoint and lattice union leaves a match on the partition
endpoints alone.

\subsection{Endpoints and the leading triangular weight}

Fix \(m\le0\) and \(\lambda\) with \(T(m)+|\lambda|=E\).
For \(u=m\bmod p\) set \(X_k(u)=z^{ku}-z^{k(1-u)}\) and
\begin{align*}
 U_5(u)&=(1+z)X_1(u)-X_2(u),\\
 U_7(u)&=-(z^4+z^5)X_1(u)+(z^3+z^4+z^5)X_2(u)+X_3(u).
\end{align*}
Put \(b=1\) for five and \(b=2\) for seven. By the two endpoints
in Section~\ref{sec:extract}, their signed polynomial including all
decorations, before restriction to \(\tau\), is
\[
 \sigma(m)z^{R(\lambda)} b \Omega_p(z) U_p(u).
\]
The common factor two for seven counts the two copies in each family.
The endpoint subtraction is already contained in \(X_k\).

Let \(\delta(u)=1\) at \(h\), \(-1\) at \(1-h\) modulo \(p\), and
zero elsewhere. Then
\begin{equation}\label{eq:endcalc}
 b\Omega_p(z)U_p(u)=\delta(u)d z^{\gamma-1}(1-z).
\end{equation}
Indeed \(U_p(1-u)=-U_p(u)\), and at the fixed residue \(2u=1\)
each \(X_k\) vanishes. Substituting \(0\) for five and \(0,2\) for
seven gives zero. The remaining calculation is
\[
\begin{array}{ccc}
\toprule
 p & U_p(h) & b\Omega_p(z)U_p(h)\\
\midrule
 5&(-1,0,1,2,-2)&5(1-z)\\
 7&(-2,-3,3,2,1,0,-1)&14z^2(1-z)\\
\bottomrule
\end{array}
\]
where the middle column is in coefficient order. One can also see
why the two multipliers \(\Omega_p\) work by taking a cyclic first
difference. With \(S_p=1+z+\cdots+z^{p-1}\) the middle column gives
\[
 (1-z)U_5(2)=S_5-5z^4,\qquad
 (1-z)U_7(3)=7z^2-S_7.
\]
A second difference kills \(S_p\). The extra factor \(-z\) in
\(\Omega_5=-z(1-z)^2\) brings the resulting power back to zero, whereas
\(\Omega_7=(1-z)^2\) retains the shift by two.

At \(\tau=r+\gamma\), equation~\eqref{eq:endcalc} leaves a nonzero sum
only if \(\delta(u)\ne0\) and \(R(\lambda)\equiv r\) or \(r+1\).
In these cases add \(d\) marks numbered \(0,\ldots,d-1\), each
with sign
\[
 \sigma(m)\delta(u)
 \begin{cases}
 +1 & R(\lambda)\equiv r,\\
 -1 & R(\lambda)\equiv r+1 .
 \end{cases}
\]
These are the negatives of the residual signs. Pair opposite entries
at this \((m,\lambda)\), with marks in increasing order first and
endpoints ordered by \(\alpha\), occurrence in \(L_p\), \(e\), and
internal copy number. Splice out the endpoints using their previously
constructed match. Where no marks are added, the two endpoint lists
pair with each other. The result after splicing matches marks alone.

\begin{proof}[Proof of Theorem~\ref{thm:lift}]
Induct on \(n\) in the stated progression. The largest nonpositive
\(m\) with \(\delta(m\bmod p)\ne0\) is \(m_0=1-h\).
Since \(T(m_0)=\gamma\), its marks have partition size \(n\).
For every other surviving \(m\) we have
\[
 T(m)>\gamma,\qquad T(m)\equiv \gamma\pmod p.
\]
The first assertion uses strict decrease of \(T\) on the nonpositive
integers. The second follows from \(T(1-h)=T(h)\) and invertibility
of two. Thus \(n'=E-T(m)\) is smaller than \(n\) and in the same
progression whenever a mark exists. At each such \(m\), pair the marks
by the lift at size \(n'\) and its inverse with the same \(r\).
This reverses signs because \(\sigma(m)\delta(m\bmod p)\) is constant
there. At the least admissible size there are no such marks.

Splice out these lower layers. The only remaining marks are exactly
\(A_r\times[d]\) and \(A_{r+1}\times[d]\) at \(m_0\), with constant
opposite signs. The induced involution restricts to the claimed
bijection and its inverse. Each splicing step follows one path from
its input. The lists used to pair decorations refer only to the
fixed partition or lattice pair in that step. No prior knowledge of
the number of partitions in either class was used.
\end{proof}

\begin{example}[A walk at size four]\label{ex:walk}
Take \(p=5\), \(r=0\), \(n=4\), so \(E=5\), \(\tau=1\) and
\(m_0=-1\). Write \(M_j(\lambda)\) for a mark at this leading
index. Number the four occurrences of \(\Omega_5\) from zero.
Let \(X_k(m,\lambda)\) denote an endpoint with \(\alpha=1\)
(the first occurrence of \(z^2\)), shift \(w=0\) and \(e=0\).
All endpoints in the following walk have these decorations.
At \((-1,(2,2))\) there is one positive endpoint and there are
six negative endpoints. The five positive marks come before the
positive endpoint, so mark zero takes the first negative endpoint,
namely \(X_1(-1,(2,2))\).

Use \(L\) for the local matching at fixed \((m,\lambda)\) and
\(H\) for the endpoint match after removing lattice terms. With
these two steps the outer walk reads
\[
\begin{aligned}
 M_0((2,2)) &\xrightarrow{L} X_1(-1,(2,2))
            \xrightarrow{H} X_1(0,(2,2,1))\\
 &\xrightarrow{L} X_2(0,(2,2,1))
            \xrightarrow{H} X_2(-1,(3,1))
            \xrightarrow{L} M_3((3,1)).
\end{aligned}
\]
The next possible index is \(-3\), whose triangular weight is six.
There is no smaller-size layer to visit. Hence
\(\Phi_0((2,2),0)=((3,1),3)\).
\end{example}

\section{Removing the labels and closing the cycles}\label{sec:divide}

Take \(A=A_r\), \(B=A_{r+1}\) and \(F=\Phi_r\). Call a label at a
vertex a \emph{port}. Regard \(F:A\times[d]\to B\times[d]\) as
wires between ports, traversed backwards using \(F^{-1}\). The
\emph{support} consists of the pairs of shapes joined by at least
one wire. The following reduction works for any two finite sides
and any \(d>0\).

\paragraph{One round.}
Each left vertex \(x\) proposes along port zero. At a right vertex
\(y\) inspect the ports \(j=0,\ldots,d-1\) in order. Accept the first
for which the port of \(F^{-1}(y,j)\) is zero. If none qualifies,
accept nothing. For a left input, compute \(F(x,0)=(y,j)\) and test
whether \(y\) accepts \(j\). For a right input, the accepting port
itself identifies the partner by the inverse walk.

\begin{lemma}\label{lem:perfect}
Acceptance is mutual, the accepted pairs are disjoint, and at least
one pair is accepted whenever the two sides are not both empty.
\end{lemma}
\begin{proof}
The port map is bijective. Each left vertex sends one proposal and
each right vertex receiving any proposals accepts exactly one.
The two tests agree because the wires have two-sided inverses.
In Lean an unsuccessful right search defaults to port zero, but
that port then has no zero-port preimage and fails the mutual test.
If either side is nonempty, so is the left side since \(d>0\).
\end{proof}

\paragraph{Return wires.}
Write \(M\) for the accepted pairs. Remove their vertices from the
two sides, leaving \(A',B'\). For each \((x,y)\in M\) connect
\((y,i)\) back to \((x,i)\) for \emph{every} \(i\in[d]\).
These return wires preserve the port number even when the proposal
went from zero to a nonzero port.

\begin{proposition}\label{prop:support}
Alternating forward and return wires induces a bijection
\(F':A'\times[d]\to B'\times[d]\). Repeating the round with this
new map defines a bijection \(g_r:A_r\to A_{r+1}\) computable in
both directions from an individual input.
\end{proposition}
\begin{proof}
Start at a remaining left port. Follow \(F\), returning along the
equal-numbered wire whenever the right vertex has been accepted.
The initial port has no predecessor and every port has at most one.
A first repetition would therefore give a predecessor at the start
or an earlier repetition. Finiteness forces a stop, necessarily at
a remaining right port. Reversal, beginning with \(F^{-1}\), gives
the inverse. Disjoint closed circuits need never be visited.
This is the path cancellation of Lemma~\ref{lem:splice}.

By Lemma~\ref{lem:perfect} the number of remaining vertices strictly
decreases in each nonempty round. Every vertex is accepted exactly
once. Its partner is accepted at the same round, which proves the
two inverse laws.

For evaluation, start with the given vertex and the signed walk.
If the vertex is accepted, return its partner. Otherwise repeat the
test at the same vertex with the residual map. A query to that map
uses only earlier queries and acceptance tests along its path.
Induction on the depth gives the same answer as simultaneous
reduction. The size bound proves termination and is never queried.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{ports.pdf}
\caption{Removing labels after the signed walk. At the accepted pair
$(u,v)$ the return wire keeps port $j$. Following $F$ again reaches
a remaining right port. Reading the path backwards inverts this
residual edge. The acceptance rule ultimately selects one partner per vertex.}
\label{fig:ports}
\end{figure}

\paragraph{How many rounds are needed?}
Consider simultaneous reduction of a finite labelled bijection with
\(d\ge1\) ports per vertex. Let \(m_i\) be the number of remaining
left vertices after \(i\) rounds, extending the sequence by zeros.
Then, for every \(k\ge0\),
\[
 d^k m_k\le (d-1)^k m_0,\qquad
 \sum_{i=0}^{k-1}m_i\le d(m_0-m_k).
\]
Indeed, each of the \(m_i\) proposals uses a distinct receiving
port. Group them by recipient. Each nonempty group contains at most
\(d\) proposals and gives exactly one accepted pair. Equivalently,
record for each proposal the accepted left vertex of its group
together with the receiving port of the proposal. These data recover
the recipient and then the proposer by the inverse wire. Hence
\[
 m_i\le d(m_i-m_{i+1}).
\]
Summation proves the second bound. Rearranging gives
\(d m_{i+1}\le(d-1)m_i\), which proves the first by induction.
For \(d>1\) and \(m_0>0\), any integer
\(k>\log(m_0)/\log(d/(d-1))\) suffices, since then \(m_k<1\).
With one port a single round suffices.

The one-round fraction \(1/d\) is sharp for general labelled
bijections. Give each side \(d\) vertices numbered from zero and
use \(F(x,i)=(i,x)\). All proposals arrive at vertex zero,
which accepts only the proposal from vertex zero. This example
does not assert sharpness for the particular partition walks.

Thus for fixed \(d\) the number of simultaneous rounds grows at
most logarithmically in the class size. The sum counts proposals
once per surviving left vertex per round. It does not count the
cost of tracing a residual wire or of repeating earlier queries
during evaluation on one input.

\paragraph{What depends on the labels.}
Identifying the ports of accepted pairs gives the common finite
summand in Doyle and Conway's cancellation argument~\cite[Subtraction Theorem]{DC}.
For constructive cardinal division see also Doyle and Qiu~\cite{DQ}. Here the ports have the fixed orders
of Section~\ref{sec:extract}. Independent renumbering can change
the result. For example, with two vertices on each side and one
wire between every left and right vertex, assign port zero at the
left vertices to opposite destinations. Both proposals succeed.
Swapping the two ports at each left vertex switches both destinations.
No perfect matching of the original support is sought. Such a
matching exists by Hall's theorem~\cite{Hall}, since \(d|S|\le
d|N(S)|\) by counting wires incident to a left subset \(S\).
Rerouting can instead produce pairs outside that support.

\begin{example}\label{ex:nine}
At \(n=9\) and \(p=5\) the following table gives the multiplicities for
\(\Phi_0\). We write \(1^j\) for \(j\) ones. The column headings
\(a,\ldots,f\) denote, in order,
\[
 (8,1),\quad (5,2,1,1),\quad(4,3,2),\quad(4,4,1),\quad
 (2,2,2,1^3),\quad(3,1^6).
\]
Number the rows from one. The entries count the original wires.
\[
\begin{array}{lrrrrrr}
\toprule
 x &a&b&c&d&e&f\\
\midrule
 (7,2)       &2&2&1&0&0&0\\
 (5,1^4)     &1&2&0&0&1&1\\
 (4,3,1,1)   &0&0&2&3&0&0\\
 (4,2,2,1)   &0&0&0&0&4&1\\
 (3,3,3)     &1&1&2&1&0&0\\
 (2,2,1^5)   &1&0&0&1&0&3\\
\bottomrule
\end{array}
\]
For example, the labels \(0,1,2,3,4\) on \((7,2)\) give
\((a,2),(b,3),(a,0),(c,2),(b,1)\), respectively. Every row and
column sums to five. Among the \(6!\) possible bijections, exactly 16 use only
nonzero entries, as can be checked by summing
\(\prod_{i=1}^6 \mathbf 1_{m_{i,\pi(i)}>0}\) over the permutations
\(\pi\), where \(m\) is the displayed matrix.
These multiplicities alone do not specify the proposals.
Write \(a_j\) for port \(j\) at column \(a\), and \(i_j\) for
port \(j\) at row \(i\). The zero ports reach, in row order,
\[
 a_2,\quad e_0,\quad c_1,\quad f_1,\quad c_3,\quad f_2 .
\]
Rows one through four succeed. In the second round the zero ports
of the last two rows follow the paths
\[
\begin{aligned}
 5_0&\to c_3\to 3_3\to d_4,\\
 6_0&\to f_2\to 4_2\to e_1\to 2_1\to f_3\to 4_3\to e_2
       \to 2_2\to b_0 .
\end{aligned}
\]
Their destinations differ, so both succeed. Thus \(g_0\) gives
\((a,e,c,f,d,b)\) in row order. The last pair has multiplicity zero
in the original table. The inverse follows the second path backwards.
\end{example}

\paragraph{Scale of the computation.}
At \(p=5\) and \(n=4,9,14,19,24\) each original adjacent support
is connected, with \(1,6,27,98,315\) vertices per side respectively.
For \(n=24\) and \(r=0\) the successive rounds accept
\(231,55,19,7,2,1\) pairs. These are finite checks on the labelled
tables. The checks in \texttt{Networks} and \texttt{RecordedRounds}
use the stored wires as input. Section~\ref{sec:lean} states how the
stored wires were compared with \(\Phi_r\). The recursion need not construct a component, but may repeat
earlier queries. We give no bound independent of size on its radius.

\paragraph{How much of a class is visited?}
The reference evaluator counts distinct shapes in the original
input class touched in one query, including the input, endpoints
of queried wires and any conjugates computed. It caches wire
queries and scans ports in increasing order. For the full successor
it follows the seed formula below without cancelling common factors.
We pool every input at each size, across all residues, and divide
by the size of one class. Entries are percentages. The final column
is the maximum attained separately in each of the three tests.
\begin{center}\small
\begin{tabular}{rrr|rrr|r}
\toprule
&&&\multicolumn{3}{c|}{Median share (\%)}&Maximum\\
$p$&$n$&Class size&$g_r$&$g_r^{-1}$&$f$&share (\%)\\
\midrule
5&4&1&100&100&100&100\\
5&9&6&33.33&16.67&16.67&100\\
5&14&27&11.11&3.70&7.41&100\\
5&19&98&3.06&1.02&2.04&100\\
5&24&315&0.95&0.32&0.63&100\\
7&5&1&100&100&100&100\\
\bottomrule
\end{tabular}
\end{center}
At size 24 the median successor query touches two of the 315
input shapes. Some calls visit the entire class. These counts
exclude other classes and work inside signed walks. We use stored
wire tables to measure access, not elapsed time. The singleton
case for seven gives no scaling evidence. The checks in
\texttt{AccessSummary} verify the medians, maxima and rounding
from the recorded counts. For a stored table that agrees with
\(\Phi_r\), the theorems \texttt{queryMap} and \texttt{turnMap} show
that a completed traced query returns \(g_r\), \(g_r^{-1}\) or \(f\).
At sizes 4, 5, 9 and 14 \texttt{AccessTrace} proves that the recorded
counts are those of the traced queries on the stored tables. At sizes 19
and 24 the same comparison was made by running the program.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set \(B_0=\mathrm{id}_{A_0}\), and for \(1\le j\le h\) put
\[
 B_j=g_{j-1}\circ\cdots\circ g_0,\qquad B_{-j}=J B_j J.
\]
These give bijections \(B_r:A_0\to A_r\) for all residues, since
\(J(A_r)=A_{-r}\) and \(p=2h+1\). For \(x\in A_r\) set
\[
 f(x)=B_{r+1}B_r^{-1}(x).
\]
Equivalently, the coordinates of \(x\) are \((r,s)\) where
\(s=B_r^{-1}x\in A_0\). On these coordinates the two operations are
\[
 f(r,s)=(r+1,s),\qquad J(r,s)=(-r,Js).
\]
This proves the rank increment, exact period and reversal, including
the step from \(h\) to \(-h\).
\end{proof}

For instance, one cycle at size nine, beginning at the first row of
Example~\ref{ex:nine}, is
\[
 (7,2)\to (8,1)\to (6,1^3)\to (3,2^2,1^2)\to (4,2,1^3)\to (7,2).
\]
The integer ranks along this cycle are \(5,6,2,-2,-1\).
The proof of \texttt{signedNine} checks all five arrows for
\texttt{turn5 1}. For the second round it uses the labelled table
above in both directions. Each reverse wire follows by involutivity.
The lookup agrees with the original wire function on every input,
using that function outside the table. Thus this acceleration
preserves the matching even along the longer path from row six.
At size five the seven-cycle, in cyclic notation, is
\[
 \bigl((3,1,1),\ (3,2),\ (4,1),\ (1^5),\ (5),\
          (2,1,1,1),\ (2,2,1)\bigr).
\]
The first \(h\) transitions from rank zero use \(g_0,\ldots,g_{h-1}\).
The remaining transitions use reflection and the common seed.
Applying the independently constructed \(g_r\) at every residue
would require a separate proof of closure.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{mirror.pdf}
\caption{The signed cycle $f$ at size nine and its conjugate.
Read the top row rightwards and the bottom row leftwards, wrapping
at each end. Vertical pairs transpose the diagrams. Labels give
integer rank and residue modulo five.}
\label{fig:mirror}
\end{figure}

\subsection{Reflection axes}\label{sec:structure}
Write \(s(N)\) for the number of self-conjugate partitions of \(N\).

\begin{proposition}\label{prop:axis}
Let $f$ be as in Theorem~\ref{thm:main}, at size $N$. For any integer
$t$, put $u=3t\bmod 5$ or $u=4t\bmod 7$, respectively.
The map $\lambda\mapsto f^u\lambda$ is a bijection from self-conjugate
partitions to the fixed points of $f^tJ$. The orbits under $f,J$ consist
of $s(N)$ orbits of size $p$ and $(P(N)/p-s(N))/2$ orbits of size $2p$.
\end{proposition}
\begin{proof}
In the coordinates $(r,x)$ from the proof of Theorem~\ref{thm:main},
$f^tJ$ sends $(r,x)$ to $(t-r,Jx)$. Its fixed points have $r=u$ and
$Jx=x$, since $2u=t\bmod p$. Each fixed seed gives one rotation cycle,
and each pair of distinct conjugate seeds gives two rotation cycles
exchanged by $J$. This also exhibits the inverse $f^{-u}$ on fixed points.
\end{proof}

More generally, on any finite set with equal residue classes of size
$w$, an involution negating residues and an odd modulus $p=2h+1$,
there are exactly $(w!)^h$ permutations with $p$-cycles advancing by one
and reversed by that involution. Choose the first $h$ bijections
between successive classes. Reflection and the identity after $p$ steps
determine every other arrow as in Section~\ref{sec:divide}.
Conversely those choices can be recovered from the permutation. This
count imposes no support restriction.

\section{Ferrers boundary bijections}\label{sec:grid}
We return to OPAC-001. In this section \(d\) denotes the length of a
boundary word. No copy of a partition carries a label. The input to
the rule is the list of row lengths, and its output is another such
list. The table stores only the number of completions of each boundary state.

\begin{theorem}[Ferrers boundary cycles]\label{thm:grid}
For every integer $k\geq 0$, take $(p,n)=(5,5k+4)$ or $(7,7k+5)$.
The boundary rule below computes a permutation $g$ of $\mathcal{Y}(n)$ and its inverse from the row lengths of a single diagram. It satisfies
\[
 R(g\lambda)\equiv R(\lambda)+1\pmod p,\qquad
 g^p=\mathrm{id},\qquad JgJ=g^{-1}.
\]
Every orbit has exactly $p$ distinct diagrams, one in each rank class.
For any $r,t$, the same boundary calculation also gives a bijection
$T_{rt}\colon A_r\to A_t$ with inverse $T_{tr}$.
\end{theorem}

The two actions obey the same cycle laws but can give different
orbits. The bounds on port reduction in Section~\ref{sec:divide}
concern \(f\) alone. Below we give separate cost bounds for \(g\).

\subsection{Counting completions of a diagram}\label{sec:gridcount}
Set $d=2n+1$. Start with a row bound $b=n$. Write a zero to decrease the bound by one when the next row is shorter than $b$. Write a one to take a row of length $b$, leaving $b$ unchanged. After the last row, pad with zeros to length $d$. For instance, at $n=9$ the boundary of $(7,2)$ is
\[
    00\,1\,0^5\,1\,0^{10}.
\]
Here superscripts on bits denote repetitions. There are at most $n$ rows and at most $n$ decreases before padding. Reading the ones at their current widths recovers the rows. Lean stores the word in reverse order to make each extension a list insertion at the front. All words here are printed in reading order.

\paragraph{A table shared by every residue.}
To count completions in $A_r$, keep the remaining area $a$, the current bound $b$,
the outstanding rank residue $s$, and a flag $e$ equal to one until the first row is taken and zero afterwards. Start at $(n,n,r,1)$. With positive area and bound, the allowed transitions are
\[
\begin{array}{c@{\quad}l@{\quad}l}
 0 & (a,b-1,s,e) & \text{lower the bound},\\[2pt]
 1 & (a-b,b,s+1-eb,0) & \text{take a row if }b\leq a .
\end{array}
\]
Each row adds one to the outstanding residue. Only the first row subtracts its length. Consequently the final residue is $r-R(\lambda)$. A completed diagram permits only zero padding. All illegal transitions have count zero.

Let $C(a,b,s,e)$ count valid continuations. A zero area contributes $[s=0]$ and a zero bound at positive area contributes zero. At positive area and bound,
\[
 C(a,b,s,e)=C(a,b-1,s,e)
 + \begin{cases}
   C(a-b,b,s+1-eb,0), & b\leq a,\\
   0,& b>a .
 \end{cases}
\]
Compute by increasing $a$ and then increasing $b$. Each active step decreases $a+b$, so every legal prefix leaves enough bits for this count to be exact.
Write $C_r(u)$ for the table value reached after prefix $u$, or zero after rejection. Thus $C_r(u0)+C_r(u1)=C_r(u)$ at lengths below $d$. At length $d$ the value is the indicator of a valid diagram in $A_r$.

\paragraph{Where equality enters.}
The empty prefix $\varepsilon$ has $C_r(\varepsilon)=|A_r|$. For these progressions the equality of all $|A_r|$ is the classical rank theorem \cite{Dyson,ASD}. In the Lean derivation the coefficient \texttt{ordinaryRank} at doubled area $2n$ equals $|A_r|-|A_0|$ for the standard representative of $r$. Since $2n\equiv3\pmod p$ in both cases, the corresponding dissection gives zero. This argument is independent of the boundary map.

Alternatively, taking cardinalities in Theorem~\ref{thm:lift} gives
the same equality. Thus this second construction depends on a
counting identity. It gives no independent proof of that identity.

\subsection{How one boundary determines another}
Fix residues $r,t$ and abbreviate $A=C_r$, $B=C_t$. For prefixes $u,v$ of lengths at most $d$, set
\[
 M(u,\varepsilon)=A(u),\qquad M(\varepsilon,v)=B(v).
\]
These agree at $(\varepsilon,\varepsilon)$. For steps $i,j\in\{0,1\}$ put $m=M(u,v)$, $X_i=M(ui,v)$ and $Y_j=M(u,vj)$. The following rule determines every remaining entry by increasing the sum of prefix lengths.
\[
\boxed{\displaystyle
 M(ui,vj)=
 \begin{cases}
  0,&m=0,\\
  \gridfloor{X_iY_j/m},&m>0,\ i=j,\\
  \gridceil{X_iY_j/m},&m>0,\ i\ne j .
 \end{cases}}
\]
\paragraph{Why the rounded entries fit together.}
At the outer edges the prefix counts split into their two child counts. Suppose the two splits at $(u,v)$ give $X_0+X_1=Y_0+Y_1=m$. For $m>0$, row $i$ of the new two-by-two array sums to $X_i$, since its diagonal and off-diagonal entries add to
\[
  \gridfloor{z}+\gridceil{X_i-z}=X_i,\qquad z=X_iY_i/m.
\]
The columns sum to $Y_j$ by symmetry. For $m=0$ every margin vanishes. This proves both splitting identities by induction. It also gives $M(u,v)\leq\min(A(u),B(v))$. Interchanging $A$ and $B$ transposes the array, because the rule is symmetric in the two steps and the two factors.

\paragraph{Why there is a unique image.}
Take a complete source word $w$ with $A(w)=1$. Start at $v=\varepsilon$.
Since $M(w,v)=1$, exactly one of $M(w,v0),M(w,v1)$ is one. Follow that child. After $d$ steps the resulting word $z$ has $M(w,z)=1$, hence $B(z)=1$. Decode $z$ to obtain $T_{rt}$. Transposition shows that the reverse procedure sends $z$ to $w$. This proves both inverse laws.

Summing the complete pairs below any two prefixes shows that $M(u,v)$ counts the actual matched pairs with those prefixes. The prescription therefore forces the map on valid leaves. This uniqueness is relative to the specified encoding and directions of rounding.

\paragraph{How to compute just one image.}
Keep one column of $d+1$ entries $M(u,v)$, where $u$ ranges over the prefixes of the given $w$. Initialise it with $A(u)$. To try $vj$, start a new column with $B(vj)$ and sweep down $w$ using two adjacent old entries and the preceding new entry. Try $j=1$ first. If the last entry is zero, use the column for $j=0$. Continue for $d$ steps. This computes only the columns needed along the selected output boundary.

\subsection{Making the transfers into cycles}
The individual transfers need not compose consistently through a third residue. To obtain cycles, choose one map $B_i$ from $A_0$ onto each $A_i$.
For $1\leq i\leq(p-1)/2$, define
\[
 B_0=\mathrm{id}_{A_0},\qquad B_i=T_{0i},\qquad B_{-i}=J B_i J.
\]
Conjugation negates the rank, so these maps have the indicated targets. Each inverse is computed by reversing the transfer and keeping any conjugations.
For $\lambda\in A_r$, put
\[
 F_k(\lambda)=B_{r+k}\bigl(B_r^{-1}(\lambda)\bigr),
 \qquad g=F_1,\qquad b=F_{p-1}.
\]
This requires at most two transfers. The intermediate diagram in $A_0$ is computed from the input. No information is carried from one application to the next.

\paragraph{Completion of the proof of Theorem~\ref{thm:grid}.}
The image lies in $A_{r+k}$. In $F_h F_k$ the two middle factors are inverse maps on the same class, giving $F_h F_k=F_{h+k}$. Since $F_0=\mathrm{id}$, it follows that $b=g^{-1}$ and $g^p=\mathrm{id}$. A return after $j$ steps forces $r+j\equiv r\pmod p$, so the period is exactly $p$. As $j$ ranges from $0$ to $p-1$, the residues $r+j$ occur exactly once each.

The definition gives $J B_i=B_{-i}J$ for all $i$. Writing $\lambda=B_r(\mu)$ yields
\[
 J g J \lambda=J B_{-r+1}(J\mu)=B_{r-1}(\mu)=b(\lambda).
\]
This completes the proof for both progressions. No step restricts the Durfee square, the number of rows or any intermediate depth. \hfill$\square$

\goodbreak
\begin{proposition}\label{prop:gridorder}
For every admissible \(n\ge9\), there exist \(x,y\in A_0\)
with \(x<y\) and \(g(y)<g(x)\) in lexicographic row order.
\end{proposition}
\begin{proof}
For every admissible $n\geq9$ there are at least two rank-zero shapes. Set $a=\gridfloor{(n-1)/2}$ and $c=n-2a+2$. Then $a\geq4$, $c\in\{3,4\}$, and
\[
   (a,c,1^{a-2}),\qquad (a,c-1,2,1^{a-3})
\]
both have area $n$, width $a$ and $a$ rows. By equidistribution, the two classes $A_0,A_1$ therefore each have a first boundary fork with both children nonempty. All leaves pass through their respective first forks, so the paired prefixes have full mass. All four margins there are positive. Both off-diagonal entries round up and are positive. Each contains an actual matched pair. The pair entering source child $0$ precedes the one entering source child $1$, while their images have the reverse order. Boundary order agrees with lexicographic row order, since a zero at the first difference lowers the next row width. As $g|_{A_0}=T_{01}$, this is an inversion of the successor itself.

\end{proof}
\paragraph{A further test of the pairwise rule.}
Could all transfers $T_{ab}$ between distinct residues just use fixed keys chosen separately for source and target? Suppose $S_a(x)=D_b(T_{ab}x)$ with each $D_b$ injective on $A_b$. For distinct $a,b,c$, whenever $T_{ab}x=T_{cb}z$ and $T_{ca}z=w$, we would have $S_a(x)=D_a(w)$. Exchanging $b$ and $c$ would have to give the same endpoint. The kernel-checked examples in \texttt{GridCases.lean} give different endpoints.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ccccc@{}}
\toprule
$(p,n)$ & $(a,b,c)$ & $x$ & $w$ & Endpoint after exchange\\
\midrule
$(5,14)$ & $(0,2,4)$ & $(7,7)$ & $(3,3,3,1^5)$ & $(4,4,3,3)$\\
$(7,12)$ & $(1,0,5)$ & $(4,4,4)$ & $(6,3,1^3)$ & $(5,5,1,1)$\\
\bottomrule
\end{tabular}
\end{center}
This obstruction concerns the family of raw transfers at those two sizes. The coherent action $F_k$ deliberately uses a common representative in $A_0$. Thus the obstruction does not extend to $F_k$.

\subsection{Two complete orbits}
\begin{figure}[htbp]
\centering
\textbf{Modulus 5, area 9}\par
\includegraphics[width=.95\linewidth]{five.pdf}\par
\textbf{Modulus 7, area 12}\par
\includegraphics[width=.95\linewidth]{seven.pdf}
\caption{Orbits of \(g\). Each last diagram returns to the first.
Dark cells mark the first row. Labels give integer rank and residue modulo the indicated modulus.}
\label{fig:grid}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{fork.pdf}
\caption{The first genuine fork for $(7,2)$. Rows extend $00$ on
the source side and columns extend $0$ on the target side. The unit
in the shaded cell forces the target left. Repeating the test isolates
the target at seven zeros.}
\label{fig:fork}
\end{figure}

\begin{example}\label{ex:grid}
We compute the first arrow of Figure~\ref{fig:grid}.
For $p=5$ and $\lambda=(7,2)$, the rank is $5$. The successor therefore uses $T_{01}$ alone. Here $A=C_0$ and $B=C_1$. The source begins $001$, with $A(00)=6$ and $A(001)=1$. The target starts with a forced zero. The recurrence in Section~\ref{sec:gridcount} gives
\[
\begin{array}{c|rrrrrrrr}
 k&0&1&2&3&4&5&6&7\\ \hline
 B(0^k)&6&6&5&5&5&4&2&1 .
\end{array}
\]
At the first pair of genuine forks, $u=00$ and $v=0$. In the order $0,1$, both margins are $(5,1)$. The rule gives
\[
 \begin{pmatrix}
 \gridfloor{25/6}&\gridceil{5/6}\\
 \gridceil{5/6}&\gridfloor{1/6}
 \end{pmatrix}
 =\begin{pmatrix}4&1\\1&0\end{pmatrix}.
\]
The source takes step $1$. The bottom row forces target step $0$.
All accepted source words start with $00$, and $001$ already isolates $(7,2)$.
As long as $B(v0)>0$, the row of mass one at this source fork receives
$\gridceil{B(v0)/B(v)}=1$ in column zero. In particular, at $v=0^6$ both margins are $(1,1)$ and the two off-diagonal entries are one. The prefix $0^7$ now has just one target completion. It is
\[
 0^7\,111\,0\,111\,0^5,\qquad
 T_{01}(7,2)=(2,2,2,1,1,1).
\]
Its rank is $-4$, as required. The transpose rule takes it back to $(7,2)$.
\end{example}
The two rows of Figure~\ref{fig:grid} start at \((7,2)\) and
\((4,4,4)\). Their successive integer ranks are
\(5,-4,-8,-2,-6\) and \(1,-5,-4,4,5,-1,0\), respectively.

\subsection{Size of the calculation}
With $d=2n+1$, the verified table dimensions and the operation counts for a single transfer are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lr@{}}
\toprule
Quantity & Bound\\
\midrule
Natural numbers stored in the completion table & $2p(n+1)(n+2)$ exactly\\
Prefix queries in a transfer & $\leq 3d+1$\\
Boundary steps read across those queries & $\leq 3d(d+1)/2$\\
Calls to the rounding rule & $\leq 2d^2$\\
Bits per table count & $\leq 2n+2$\\
Bits per rounding numerator & $\leq 4n+3$\\
\bottomrule
\end{tabular*}
\end{center}
The table includes one spare area row. Each step of $g$ shares one table between its transfers. A word of length $d$ has at most $2^d$ possible bit patterns. Thus each completion count is at most $2^d$, and $X_iY_j+m<2^{2d+1}$. The counts above concern mathematical operations. They exclude allocation, row encoding and decoding, conjugation and the time taken by integer arithmetic.

The counts depend on the entire permitted set of continuations.
The construction therefore does not imply that only a bounded
region of the Ferrers diagram changes.

\section{A strip move on almost all diagrams}\label{sec:strips}

There is a way to retain the count-free property of the signed
construction while making almost all of its evaluations elementary.
Measure the change from \(\lambda\) to \(\mu\) of equal size by
\(d(\lambda,\mu)=|\lambda\setminus\mu|\), using English Ferrers
diagrams with a common top left corner. This counts cells removed,
or equivalently cells added.

\begin{theorem}[Strip extension]\label{thm:strips}
For either progression of Theorem~\ref{thm:main} there is a permutation
\(T\) with the same three laws, computed without rank-class counts.
On the conjugation-stable set of diagrams with a selected block,
its successor moves either \(hi\) or \((h+1)i\) cells, where
\(h=(p-1)/2\) and \(i\) is the first selected index.
\end{theorem}

\begin{proof}
Let the Durfee square have side \(D\). For \(1\le i\le D\) let
\(a_i\) count columns of height \(i\) to its right, and \(b_i\)
rows of length \(i\) below. Thus
\[
 n=D^2+\sum_i i(a_i+b_i),\qquad R=\sum_i(a_i-b_i).
\]
Conjugation exchanges the two lists. With \(L=a_i+b_i+1\), the
possible \(a_i\)'s occupy the integer interval \([0,L-1]\).
Take \(\lfloor L/(2p)\rfloor\) disjoint blocks of length \(p\) from
each end. If the remaining interval has odd length at least \(p\),
take its central block of length \(p\) as well. The selected blocks
are carried to selected blocks by \(a\mapsto L-1-a\).

Use the least \(i\) for which \(a_i\) lies in a selected block.
If the block starts at \(j\), replace \(a_i\) by
\[
 j+\big((a_i-j+h+1)\bmod p\big)
\]
and change \(b_i\) by the opposite amount. Denote this map on its
domain \(U\) by \(S\). This moves \(h+1\) strips in one direction or
\(h\) in the other. The set of eligible indices is unchanged.
As \(2(h+1)\equiv1\pmod p\), the rank advances by one and \(S\)
has exact period \(p\). Reflection of a block reverses the translation,
so \(JSJ=S^{-1}\). The inverse uses the negative increment.
For example, at size nine and modulus five the hook \((5,1^4)\)
has \(a_1=b_1=4\). Its block is \([2,6]\) and the output is
\((3,1^6)\), with rank change \(-4\).

\paragraph{Closing the complement.}
For \(0\le j<h\), restrict the signed construction's unlabelled
bijection \(g_j:A_j\to A_{j+1}\) by the following cancellation.
Starting at \(x\notin U\), take \(y=g_j(x)\).
While \(y\in U\), replace \(y\) by \(g_j(S^{-1}y)\).
The partial successor on the target side is injective and its
image is \(g_j(U\cap A_j)\), which excludes the starting target.
Thus no target repeats and the process stops. The inverse starts
with \(g_j^{-1}\) and alternates \(S\) and \(g_j^{-1}\).
These bijections on the complements give the reflected seed construction
of Section~\ref{sec:divide}, since \(J\) preserves the complement.
Use that action there and \(S\) on \(U\). All tests are on single
diagrams. The complement still uses signed ports internally.

\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{fallback.pdf}
\caption{A whole orbit outside the strip domain at $n=4$, $p=5$.
For the hooks $L=4$ and for the square both lengths are one. No block
fits. Each residue occurs once, so the complementary action is forced.
Labels give rank and residue modulo five.}
\label{fig:fallback}
\end{figure}

\begin{corollary}[Coverage and movement]\label{cor:moments}
For the permutation of Theorem~\ref{thm:strips}, let \(n\) tend to infinity
along either admissible progression.
Outside a conjugation-stable union of complete orbits of relative size
\(O(\exp(-c_p\sqrt n))\), a single transfer of equal-length strips
computes \(T\) using no signed walk or auxiliary port. For fixed
\(r>0\) and a uniform partition of \(n\),
\[
 \lim_{n\to\infty}\mathbb E\big[d(\lambda,T\lambda)^r\big]
 =\frac{h(h+1)^r+(h+1)h^r}{p},\qquad h=(p-1)/2.
\]
In particular the mean numbers of cells moved tend to \(12/5\)
and \(24/7\), respectively.
\end{corollary}
\begin{proof}
\textit{Compression.}
Write $P=P(n)=|\mathcal Y(n)|$ and $s_i=a_i+b_i$.
Let $N_m(n,u)$ count diagrams satisfying $|a_i-b_i|<m$ through
index $u$, testing only indices present. For positive integers $m,B,k$ put
$R_*=8m+1$, $C=R_*^4 B$ and $A(m,B)=30+8C$. We claim
\[
 B^kN_m(n,4k)\le P\qquad(n\ge4(A(m,B)k)^2).
\]
We encode a diagram and $k$ independent digits $0\le r<B$.
Pad missing positions through $4k$ with blanks. For each group of
four positions, write $e_i=0$ for a blank and otherwise put
\[
 e_i=1+(s_i\bmod 4)+4(m+a_i-b_i)<R_*.
\]
Numbering locally, replace the four pairs by three:
\[
 (e_1+R_*(e_2+R_*(e_3+R_*(e_4+R_*r))),0),\quad
 (q_1,q_2),\quad(q_3,q_4),
 \qquad q_i=\lfloor s_i/4\rfloor,
\]
using zero quotients for blanks. Keep the remaining pairs in order.
The new side is $E=3k+\max(D-4k,0)$. Fill any unused area by
increasing the second component of the first output pair. Clear
that component to decode. The base-$R_*$ digits distinguish blanks
and recover the remainders and differences. Together with the
quotients these recover the original pairs and all $k$ digits.
Indeed, a present position satisfies $1\le m+a_i-b_i\le2m-1$,
so $5\le e_i\le8m$, including when both multiplicities vanish.
For $e_i>0$, divide $e_i-1=4u+t$ with $0\le t<4$. Then
$s_i=4q_i+t$, $a_i=(s_i+u-m)/2$ and $b_i=(s_i-u+m)/2$.
On the image these are nonnegative integers by the encoding equations.
The number of nonblank digits plus $E-3k$ recovers $D$, even for
$D<4$. The cleared component has weight one, so filling it with the
integer area deficit gives exactly $n$ without changing any digit.

To check that the area fits, let $W,W'$ be the nonsquare areas
before and after compression, prior to filling. Write $V$ for the
tail area in the output and $T_*$ for the sum of tail multiplicities.
The original tail weighs $V+kT_*$. Each quotient is stored at an
index at most twice its original index, so the quotients cost at most
$(W-V-kT_*)/2$. The $k$ signatures each cost at most $4kC$.
Consequently
\[
 2W'\le W+V+8Ck^2,\qquad E^2+kD\le D^2+13k^2,
\]
since for $D\ge4k$ we have $E=D-k$ and
$E^2+kD-D^2=k^2-kD$, while for $D<4k$ we have $E=3k$
and $9k^2+kD\le13k^2$. In group $j$ (starting at zero),
the first two quotients go to $3j+2\le2(4j+1)$ and the other
two to $3j+3\le2(4j+3)$. The signature is at most
$R_*^4B-1=C-1$. If $E^2+W'>n$,
then $W-V+2kD<(26+8C)k^2<Ak^2$, where $A=A(m,B)$.
Since $kT_*\le W-V$, both $D$ and $T_*$ are at most $Ak$.
Also $E\le Ak$, whence $V\le (Ak)^2$. This gives
$n=D^2+(W-V)+V\le3(Ak)^2$, a contradiction.

\textit{Three consequences.}
An unselected position has $|a_i-b_i|<2p\le14$, since the
uncovered middle has length less than $2p$. Take $B=2$ and
$k=\lfloor\sqrt n/(4A(14,1))\rfloor$. As $A(14,2)\le2A(14,1)$,
the complement has proportion at most $2^{-k}$, also trivial at $k=0$.
In particular $2^{-k}\le2\exp(-\sqrt n\log(2)/(4A(14,1)))$,
with the same constant for both moduli.
The construction preserves that complement and so does conjugation.

Next fix an integer $r\ge0$, set $k=2r+1$ and take
$B=\lfloor\sqrt n/(2kA(14,1))\rfloor$. For large $n$ this is positive
and $A(14,B)\le BA(14,1)$. Thus
$n^r N_{14}(n,4k)/P\le n^r/B^k\to0$.

Finally the first position alone fails with probability tending to zero.
Fix any $B\ge1$ and put $Q=84B$. At most $P/B$ diagrams are narrow
through four positions with $m=Q+1$ for sufficiently large $n$.
For any other first failure take the first $j\in\{2,3,4\}$ with
$|a_j-b_j|>Q$. Remove $Q$ from the larger multiplicity there,
preserving its strict lead. Increase $s_1$ by $jQ$, setting
\[
 a'_1=(j-2)+3(14+a_1-b_1+28r'),\qquad 0\le r'<B.
\]
Here $1\le14+a_1-b_1\le27$, so $0\le a'_1\le
2+3(27+28(B-1))=Q-1$. Thus $b'_1=s_1+jQ-a'_1>0$.
At $j$ the larger entry still exceeds its partner by at least one.
The loss of $jQ$ cells there equals the gain at index one.
Division by three and then by 28 recovers $j$, the difference and
$r'$. Undoing the transfer recovers the diagram. These failures
therefore also number at most $P/B$. More explicitly, the sign
of the new difference at $j$ identifies which entry to restore.
Subtracting $jQ$ from the new first sum and using the decoded
difference recovers its two original entries. Missing positions cannot
witness a large difference, so a first failure with $D=1$ lies in
the narrow class. The limiting upper proportion is at most $2/B$
for every fixed $B$, hence zero.

\textit{Movement.}
When index one is selected, the width changes by $h+1$ or $-h$.
The changes sum to zero on each orbit. Hence exactly $h$ steps move
$h+1$ cells and $h+1$ steps move $h$ cells. For an integer $r\ge0$
and $k=2r+1$, selection through $4k$ moves at most $16k$ cells.
Elsewhere at most $n$ cells move. In particular for any integer $M\ge1$,
eventually, uniformly for all $f:\mathbb N\to\mathbb N$ with
$f(i)\le S i^r$,
\[
 M\left|p\sum_\lambda f(d(\lambda,T\lambda))-
 P\big(hf(h+1)+(h+1)f(h)\big)\right|\le SP .
\]
Indeed after cancelling the first-position orbits, the absolute
difference divided by $SP$ for $S>0$ is bounded by $2p(16k)^r$
times the first failure proportion plus $p n^r N_{14}(n,4k)/P$.
The case $S=0$ is immediate.

For clarity, the following gives the rational formulation used in Lean.
For a positive real $\rho$ take all positive rational pairs $a,b$
with $a/b<\rho$. For precision $t\ge1$ let $f(i)$ be the greatest
integer $j\ge0$ for which $j^b\le t^b i^a$ for some such pair.
Then $f(i)\le t i^{\lceil\rho\rceil}$ and
\[
 f(i)/t\le i^\rho\le(f(i)+1)/t .
\]
For $i>1$ this follows by taking the supremum over rational exponents
from below, with $i=0,1$ immediate. Put $X=p\sum_\lambda f(d(\lambda,T\lambda))$
and $Y=P(hf(h+1)+(h+1)f(h))$. Using $2M$ in the preceding estimate
and $t\ge2M$ gives
\[
 M(X+pP)\le MY+tpP,\qquad M(Y+pP)\le MX+tpP .
\]
After division by $MtpP$ these compare the upper endpoint on each
side to the lower endpoint on the other within $1/M$. This proves
the limit for every $\rho>0$. At exponent one the value is $2h(h+1)/p$.
\end{proof}

\paragraph{What locality can mean.}
A single bounded patch cannot suffice. In a rectangle of height \(H\)
and width \(W\), any different diagram of the same size removes
\((H,W)\) and adds \((1,W+1)\) or \((H+1,1)\).
The changed cells therefore have sup-norm diameter at least
\(\min(H,W)-1\). Both dimensions can grow on either progression
by taking \(H\equiv1\) and \(W\) in the desired size class modulo \(p\).
This obstruction allows separated patches. A strip-only construction
on every diagram remains open here.

Appendix~\ref{app:finite} gives the residual counting series and
finite checks for the direct share of the strip action.

\clearpage\part{General theory of optimal reflected cycles}\label{part:3}
\section{Optimal reflected cycles for integer weights}\label{sec:universal}

Consider the cost of visiting all residues in cyclic order.
Equidistribution permits many choices of the individual objects.
Their integer weights can differ substantially within a residue class.
We prescribe reflection as well and ask how tightly one can keep each
cycle together. Section~\ref{sec:words} illustrates the extra cost of
reflection on binary words. Sections~\ref{sec:modified}--\ref{sec:core}
treat partitions. The main theorem and the word application do not
depend on the signed bijections in Part~\ref{part:2}.

Let \(X\) be finite and nonempty, \(w:X\to\mathbb Z\), and \(I\) an
involution with \(w(Ix)=-w(x)\). Put \(s=|\mathrm{Fix}(I)|\) and
\(p=2h+1\ge3\). An admissible permutation \(F\) satisfies
\[
 F^p=1,\qquad w(Fx)\equiv w(x)+1\pmod p,\qquad IFI=F^{-1}.
\]
Every orbit has length exactly \(p\). Let \(W\) be the greatest difference
of two weights on one orbit, \(\Delta=\max_x|w(Fx)-w(x)|\), and
\(V=\sum_x|w(Fx)-w(x)|\). An exceptional orbit has nonconsecutive weights.

Use midpoint indices, so the quotient here is shifted by \(h\) from the
starting indices in Section~\ref{sec:criterion}. Write
\[
 H=\sum_{j=-h}^h z^j,\qquad P=\sum_{x\in X}z^{w(x)},\qquad B=P/H.
\]
Require \(B\in\mathbb Z[z,z^{-1}]\). Equivalently all residue counts are
equal, by reduction modulo \(z^p-1\) and the divisibility of \(z^p-1\)
by \(H\). Every admissible action meets this requirement. We have
\(B_i=[z^i]B=B_{-i}\) and \(B_0\equiv B(1)=|X|/p\equiv s\pmod2\).
Define
\begin{align}
 d_i&=\max(0,-B_i)\quad(i\ne0),&
 d_0&=\max\{0,-B_0,(s-B_0)/2\},\label{eq:udefect}\\
 c_i&=B_i+d_i-d_{i-1}-d_{i+1},&
 D&=\sum_i d_i.\label{eq:urest}
\end{align}

\section{The optimal reflected-cycle theorem}\label{sec:optimal}
We use the centred quotient and the defects in
\eqref{eq:udefect}--\eqref{eq:urest}. The exceptional-orbit minimum
has a spread restriction. The three cost minima do not.
\begin{theorem}[Optimal reflected cycles]\label{thm:universal}
There is an admissible action with \(W\le p+1\) if and only if
\begin{equation}\label{eq:utest}
 c_i\ge0\quad(i\in\mathbb Z),\qquad c_0+d_0\ge s.
\end{equation}
When these tests pass, a single action attains
\[
 \min W=\min\Delta=\begin{cases}p-1&D=0,\\p+1&D>0,\end{cases}
 \qquad \min V=2(p-1)(|X|/p+D).
\]
These three minima range over all admissible actions. Among those with
\(W\le p+1\), the minimum number of exceptional orbits is \(D\), attained
by the same action. The lower bound on \(V\) holds even if the tests fail.
\end{theorem}

\paragraph{The two central obstructions.}
For \(p=5\) take two copies of \(\{-3,-1,0,1,3\}\) with \(I\)
exchanging the copies and negating weights. Residue succession works.
Here \(B=2(z^{-1}-1+z)\) and \(s=0\). The fixed-point term in
\eqref{eq:udefect} gives just one, whereas the negative coefficient
requires two exceptional cycles. In fact $d_0=\max(0,2,1)=2$,
all $c_i=0$ and $D=2$. Each copy in residue order has absolute jumps
$1,4,6,4,1$, including the closing step. Thus $W=\Delta=6$ and
$V=2(1+4+6+4+1)=32$, attaining all three bounds.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{central.pdf}
\caption{Two copies exchanged by reflection. Read the top row to
the right and the bottom row to the left for $F$, with wraparound.
Even the two zeroes are exchanged. With no fixed objects, it is
$B_0=-2$ that forces both exceptional copies.}
\label{fig:central}
\end{figure}

Conversely take \(B=z^{-2}-z^{-1}+2-z+z^2\).
The polynomial \(HB\) comes from two exceptional sets centred at
\(\pm1\). Declare both zeroes fixed and pair all opposite nonzero weights.
Now \(d_{-1}=d_1=1\) and all other \(d_i\) and all \(c_i\) vanish.
The central capacity test fails despite coefficient nonnegativity.

\subsection{A proof by upper tails}
For an orbit \(O\) write \(r_O(t)\) for its unique weight congruent to
\(t\) modulo \(p\), and set
\[
 u_O(t)=\mathbf1_{\{r_O(t)\ge t\}},\qquad
 q_O(i)=u_O(i+h)-u_O(i+h+1).
\]
Then \(B_i=\sum_O q_O(i)\). Indeed,
\(u_O(t)-u_O(t+p)=\mathbf1_{\{t\in w(O)\}}\).
Taking consecutive differences gives the coefficient recurrence for
division by \(H\). Explicitly, writing \(Q_i=\sum_O q_O(i)\) gives
\[
 Q_i-Q_{i+p}=[z^{i+h}]P-[z^{i+h+1}]P=B_i-B_{i+p}.
\]
Both sequences vanish sufficiently far to the right.
Equivalently, each edge \(a\to b\) contributes
\[
 z^h\frac{z^b-z^{a+1}}{1-z^p}
\]
to the orbit quotient. Summing the numerators proves the identity.
At any given exponent only the edge from residue \(i+h\) can contribute,
with sign \(q_O(i)\).

Suppose \(W\le p+1\). If \(b\ge a+2\) then \(u_O(a)\ge u_O(b)\),
since a violation gives weights at most \(a-p\) and at least \(b\).
Consequently every consecutive pair and triple of \(B_i\)'s has
nonnegative sum. An invariant orbit has all weights in
\([-h-1,h+1]\) by negation symmetry. Hence
\(u_O(a)=1\) for \(a<h\) and \(u_O(b)=0\) for \(b>h+1\).
There are exactly \(s\) invariant orbits, since each contains a unique
object of residue zero and reflection fixes that object. Telescoping yields
\[
 B_0+2B_1\ge s,\qquad B_0+2B_1+2B_2\ge s.
\]
For \(|i|\ge2\), the pair and triple inequalities give
\(\max(0,B_i)\ge d_{i-1}+d_{i+1}\) by considering which neighbours
are negative. At \(i=1\) we need
\(\max(0,B_1)\ge d_0+d_2\). If \(B_1<0\), then
\(B_0\ge s-2B_1>s\) and \(B_2\ge-B_1>0\), so both terms vanish.
Otherwise \(B_1\) and \(B_1+B_2\) are each at least
\(0,-B_0,(s-B_0)/2\) by the pair, triple and centred inequalities.
This proves the required bound. Reflection handles \(-1\). If \(B_1<0\), then \(B_0\ge s+2d_1\).
Otherwise \(d_1=0\) and the definition gives \(B_0+d_0\ge0\) and
\(B_0+2d_0\ge s\). This proves \eqref{eq:utest}.

\subsection{Construction and sharpness}
For each \(i\) use \(c_i\) copies of \(L_i=[i-h,i+h]\) and \(d_i\)
copies of
\[
 E(i)=\{i-h-1,i+h+1\}\cup[i-h+1,i+h-1].
\]
Each contains every residue once. Its quotient is respectively \(z^i\)
or \(z^i(z^{-1}-1+z)\). Equation~\eqref{eq:urest} gives the prescribed
histogram. Pair opposite noncentral copies. At the centre choose exactly
\(s\) invariant copies and pair the rest within type. Here are explicit
choices. If \(d_0=0\), reserve \(s\) intervals. If \(c_0=0\), reserve
\(s\) exceptional copies. In either case \(c_0+d_0\equiv s\pmod2\).
If both counts are positive, then \(d_0>-B_0\), so
\(c_0+d_0=B_0+2d_0-2d_1\le s\) and equality holds by the test.
Reserve every central copy in this case.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{coefficients.pdf}
\caption{One copy at centre zero for $p=5$. Blank cells mark missing
weights. Replacing $\pm2$ by $\pm3$ preserves the residue multiset
and contributes $-1$ at the centre of the quotient. Variation is
calculated in residue order.}
\label{fig:coefficients}
\end{figure}

Reflect positions by negating the weight and passing to the partner
copy, with invariant copies their own partners. Match fixed objects to
fixed positions, free pairs at zero to free pairs at zero, and positive
fibres to positive slots. Use reflection for negative fibres. The resulting
weight-preserving bijection commutes with the involutions. Transport
residue succession on each copy to obtain \(F\).

For the lower bounds, let \(N_i\) count the orbits with \(q_O(i)=-1\).
Then \(N_i\ge\max(0,-B_i)\). On an invariant orbit the representatives
of \(h\) and \(h+1\) are negatives, so \(q_O(0)=\pm1\).
Thus \(B_0+2N_0\ge s\), proving \(N_0\ge d_0\). Under the spread cap a
negative value at \(i\) forces the two extremes \(i-h-1,i+h+1\).
An orbit can contribute at most one such index and is then exceptional.
This proves the exceptional count bound.

Remove the cap. Write each jump as \(1+pj\), and let
\(A_O=\sum_{\text{edges of }O}\max(j,0)\). The edge expression above
has precisely \(j\) negative monomials for \(j>0\), and none otherwise.
Hence \(\sum_O A_O\ge\sum_i N_i\ge D\). Since \(\sum j=-1\) on
each orbit, at most \(A_O+1\) jumps are negative. Half the variation
is the sum of the positive jumps, at least
\(p-1-A_O+pA_O=(p-1)(1+A_O)\). This proves the claimed lower bound.
An interval has one descent of size \(p-1\). An exceptional copy has
one jump \(p+1\), two jumps \(1-p\), and \(p-3\) unit jumps.
These achieve equality, including at \(p=3\).
Every orbit needs a descent of size at least \(p-1\).
If \(\Delta\le p\), all jumps are \(1\) or \(1-p\), with exactly one
descent per orbit. This forces intervals and \(D=0\).
Since \(W\ge\Delta\), the proof is complete. \hfill\(\square\)

\paragraph{A second proof of necessity.}
At width \(p+1\) the endpoints exclude their inner neighbours by
residue repetition, forcing \(E(i)\). Width \(p\) is impossible.
If a capped action uses \(a_i\) intervals and \(e_i\) exceptional sets
centred at \(i\), then
\begin{equation}\label{eq:twotypes}
 B_i=a_i+e_{i-1}-e_i+e_{i+1},\qquad e_{-i}=e_i,\qquad a_0+e_0\ge s.
\end{equation}
These relations with \(a_i,e_i\ge0\) already imply the test. First
\(-B_i\le e_i\) and \(B_0+2e_0=a_0+e_0+2e_1\ge s\), so
\(\varepsilon_i=e_i-d_i\) is nonnegative. Substitution gives
\[
 c_i=a_i-\varepsilon_i+\varepsilon_{i-1}+\varepsilon_{i+1}.
\]
If \(d_j>0\), then \(\varepsilon_j\ge e_{j-1}\) and
\(\varepsilon_j\ge e_{j+1}\). For \(j\ne0\) and for \(d_0=-B_0\) this
holds since \(\varepsilon_j=a_j+e_{j-1}+e_{j+1}\). For
\(d_0=(s-B_0)/2\) we have \(2\varepsilon_0=(a_0+e_0-s)+2e_1\) and
\(e_{-1}=e_1\). Hence \(c_i\ge0\) when a neighbour \(j\) of \(i\) has
\(d_j>0\), because then \(\varepsilon_j\ge e_i\ge\varepsilon_i\).
Otherwise \(c_i=B_i+d_i\ge0\) by definition. Finally
\(c_0+d_0=a_0-e_0+2\varepsilon_1+2d_0\). If \(d_1>0\) this is at least
\(a_0+e_0\ge s\), and if \(d_1=0\) it is \(B_0+2d_0\ge s\). This gives
the same test without upper tails.

\paragraph{Varying the number of fixed objects.}
Suppose the weights stay fixed while the reversing involution varies.
Only objects of weight zero can be fixed. We ask how many of them
can be fixed while preserving the spread cap, and how the optimum
changes. Define
\[
 b_i=\max(0,-B_i),\qquad a_i=B_i+b_i-b_{i-1}-b_{i+1},\qquad
 D_*=\sum_i b_i .
\]
These are the values of $d_i,c_i,D$ at the formal parameter $s=0$.
This substitution is algebraic even when the number of objects of
weight zero is odd.

\begin{corollary}[Fixed-point threshold]\label{cor:fixed}
Assume $B$ is a Laurent polynomial. For a given weight-negating
involution with $s$ fixed objects, an admissible action with $W\le p+1$
exists exactly when all $a_i\ge0$ and
\[
 s\le S:=B_0+2B_1-2\max(0,-B_2).
\]
Whenever feasible, the minimum variation over all admissible actions is
\[
 2(p-1)(|X|/p+D_*)+(p-1)\max(0,s-|B_0|).
\]
\end{corollary}

\begin{proof}
By parity the integer $t=\max(0,s-|B_0|)/2$ is nonnegative.
Only $d_0$ changes, to $b_0+t$. Thus $c_0=a_0+t$,
$c_{\pm1}=a_1-t$, and all other $c_i$ equal $a_i$.
The identities
\[
 a_0=\max(B_0,0)-2b_1,\qquad
 S=|B_0|-2b_1+2a_1
\]
follow by substitution and symmetry.
If $b_1=0$, then $a_0\ge0$ and $c_0+d_0=|B_0|+2t\ge s$.
The remaining central restriction $a_1\ge t$ says precisely
$a_1\ge0$ and $s\le S$.
If $b_1>0$, then $a_1=-b_0-b_2\le0$. Either set of tests
forces $a_1=b_0=b_2=0$. Now $S=B_0-2b_1=a_0$.
The original tests force $t=0$ and $s\le S$.
Conversely $s\le S$ forces $t=0$ and gives the central capacity.
This proves the equivalence. Substitute $D=D_*+t$ in
Theorem~\ref{thm:universal} to obtain the formula.
\end{proof}

For example, take $p=5$ and $B=z^{-1}+z$. There are two intervals
centred at $-1$ and $1$, with two objects of weight zero.
An involution exchanging the zeroes gives $s=0$ and minimum
variation $16$. Fixing both zeroes gives $s=S=2$ and minimum
variation $24$. The latter optimum uses $L_0$ and $E(0)$.
The histogram is the same in both cases. The declaration \texttt{twinExample} checks the numerical substitution.
The declarations \texttt{fixedOptimum} and \texttt{fixedPrice}
in \texttt{FixedThreshold.lean} give the criterion and cost formula.

\paragraph{Failure just beyond the threshold.}
For $p=5$ take $B=z^{-2}-z^{-1}+2-z+z^2$ as in the second
central obstruction. Here $b_1=1$, $a_i=0$ for all $i$, $S=0$
and $P_0=2$. Exchanging the zeroes attains the threshold with
two reflected exceptional orbits and variation $32$. Fixing both
zeroes is the next parity-compatible choice. It keeps the coefficient
tests unchanged but violates $c_0+d_0\ge s$. This distinguishes
failure of the spread cap from failure of residue equidistribution.

\begin{proposition}[Attainable fixed counts]\label{prop:attainable}
Suppose $B$ is a Laurent polynomial and $a_i\ge0$ for every $i$.
Write $P_j=[z^j]P$. Among weight-negating involutions for which the
spread cap is feasible, the possible numbers of fixed objects are
precisely the integers $s$ with $0\le s\le S$ and $s\equiv P_0\pmod2$.
In particular $S$ is attained.
\end{proposition}
\begin{proof}
By symmetry and substitution,
\[
 S=a_0+b_0+2a_1.
\]
The baseline decomposition consists of $a_i$ copies of $L_i$ and
$b_i$ copies of $E(i)$ at each centre. Each central copy and each
interval centred at $1$ or $-1$ contains one zero. These copies account
for $S$ distinct zeroes, so $0\le S\le P_0$. Moreover
$S\equiv B_0\equiv |X|\equiv P_0\pmod2$.
Fix any $s$ zeroes of the indicated parity, pair the remaining zeroes,
and match opposite nonzero weights. Corollary~\ref{cor:fixed} gives
feasibility and the converse bound. Every nonfixed object belongs to a pair.
\end{proof}

When $b_1=0$, there are $|B_0|$ central copies at baseline.
Each additional pair of fixed objects can be accommodated by the
multiset identity
\[
 L_{-1}\uplus L_1=L_0\uplus E(0).
\]
There are $a_1$ available exchanges, each costing $2(p-1)$.
When $b_1>0$, the proof of Corollary~\ref{cor:fixed} gives
$S<|B_0|$ and no feasible fixed count incurs a surcharge.

\begin{proposition}[Equality in the variation bound]\label{prop:slack}
For any admissible action write each edge increment as $1+pj_e$.
Let $N_i$ be the number of orbits on which $q_O(i)=-1$.
With $m=|X|/p$ and $x_+=\max(x,0)$,
\[
 \frac{V}{2}-(p-1)(m+D)
 =(p-1)\sum_i(N_i-d_i)+\sum_e(-j_e-1)_+ .
\]
Equality in the lower bound holds exactly when $N_i=d_i$ for all
$i$ and every $j_e\ge-1$.
\end{proposition}
\begin{proof}
On one orbit the sum of the $j_e$ is $-1$. Thus the number of
descents is $1+A_O-\sum_{e\in O}(-j_e-1)_+$, where
$A_O=\sum_{e\in O}(j_e)_+$. Every other edge is positive.
The positive jumps sum to $p$ minus the number of descents plus
$pA_O$. This sum is half the orbit variation.
In the edge expansion of the quotient, distinct edges of one orbit
contribute in distinct residue classes of exponents, so
$\sum_O A_O=\sum_i N_i$. Summing proves the identity.
The proof of Theorem~\ref{thm:universal} gives $N_i\ge d_i$
without the cap, so each term on the right is nonnegative.
\end{proof}

\subsection{Relation to earlier work}\label{sec:relation}
Propp's question on rank advancement modulo five~\cite{Propp} predates the OPAC formulation. Stanton's problems~\cite{Stanton} and the positivity results
of~\cite{BGRT,BMR} motivate the quotient. Alexandersson and
Amini~\cite{AAcone} give existence criteria for cyclic sieving,
and Rao and Suk~\cite{RSdihedral} study sieving for dihedral groups.
Here the weight of each object and the reversing involution are prescribed,
and the objectives depend on integer lifts of residues.
Chao and Liang~\cite{ChaoLiang} arrange distinct numbers on a line or
circle with extreme total variation, and Liao, Shieh and
Tsai~\cite{LST} maximise it over several circles. There the numbers are
placed freely, with no condition on residues and no reversing involution.

Armstrong's standard sets~\cite[Section~9]{Armstrong} give a direct
antecedent for the unrestricted interval construction. His greedy
argument uses only the number of objects at each height. With a common
translation of weights and $[p]_z=z^hH$, it produces the consecutive
blocks when $B$ has nonnegative coefficients. The issue here is how to
accommodate a prescribed reversal and how to measure the cost of departures
from consecutive blocks. For the connection between quotient positivity
and maps between congruence classes, see also~\cite[Section~1]{FMR}.

The tail argument has a finite transport interpretation. In the absence
of a reversal constraint, list each residue fibre by increasing weight,
breaking ties arbitrarily but consistently. Match equal positions across
each successive pair of lists, including the last and the first.
The position stays constant around the cycle, so the resulting
permutation has period $p$. Each matching minimises total absolute
distance. Indeed, for $a\le b$ and $c\le d$ one has
\[
 |a-c|+|b-d|\le |a-d|+|b-c|.
\]
Exchange partners to give the first left entry a least right entry
and proceed by induction. Summing over the edges proves optimality
even against independently chosen matchings. This is the finite
equal-mass case of the line transport formula of Vallender~\cite{Vallender}.
The list assertions are \texttt{sortedMinimum}, \texttt{aligned} and
\texttt{routeMinimum} in \texttt{Transport.lean}. Equal positions
alone need not implement a prescribed reflection. Corollary~\ref{cor:fixed}
quantifies its effect under the feasibility hypothesis.

Prefix enumeration and rounding have independent antecedents
\cite{NW,KnuthRound}. The contribution proposed here is the joint
criterion and sharp simultaneous realization. We make no priority
claim for the component techniques.

\section{Reflected interval decompositions}\label{sec:intervals}
Throughout this section \(p=2h+1\ge3\). We allow positive integer
step \(b\) and give a counting refinement for cycles without gaps.
\subsection{A criterion for consecutive values}\label{sec:criterion}

Let $X$ be a finite set with an integer statistic $w$ and an involution
$I$ such that $w(Ix)=-w(x)$. Let $s=|\operatorname{Fix} I|$ and
$a_j=|\{x:w(x)=j\}|$. For a positive integer $b$ we ask for cycles
whose weights, read cyclically from the least weight, are
\[
             j,\quad j+b,\quad\ldots,\quad j+(p-1)b .
\]
Call these \emph{interval cycles of step $b$}. Put
$[p]_{z^b}=\sum_{i=0}^{p-1}z^{bi}$ and suppose
\[
 C(z)=\frac{\sum_m a_m z^m}{[p]_{z^b}}=\sum_j c_j z^j
\]
is a Laurent polynomial. If it is not, even an unrestricted interval
decomposition is impossible. The indices of $c_j$ record starting
weights. Symmetry gives $c_j=c_{-2bh-j}$.

The unrestricted existence argument below is the standard-set
construction of~\cite[Section~9]{Armstrong}, applied separately in each
residue class modulo $b$ after rescaling.

\begin{theorem}[Interval criterion]\label{thm:criterion}
A permutation $F$ of $X$ consisting of interval cycles of step $b$
with $IFI=F^{-1}$ exists exactly when
\[
                    c_j\ge0 \ \text{for all }j,\qquad c_{-bh}\ge s.
\]
In that case all such permutations are conjugate by weight-preserving
permutations commuting with $I$. Their number is
\begin{equation}\label{eq:count}
 \frac{2^{u-v} u!\prod_{m>0}a_m!}{v!\prod_{j>-bh}c_j!},
 \qquad u=(a_0-s)/2,\qquad v=(c_{-bh}-s)/2 .
\end{equation}
Without the reversal condition, nonnegativity alone suffices and
the number is $\prod_m a_m!/\prod_j c_j!$.
\end{theorem}

\begin{proof}
Each orbit contributes $z^j$ to the quotient. An $I$-fixed object
belongs to an invariant interval, necessarily the centred one with
start $-bh$, which has just one zero. This proves necessity.
Conversely, make $c_j$ copies of each interval. Pair noncentred copies
with their negatives. Reserve $s$ centred copies for the fixed objects
and pair the other centred copies. This is possible since
\[
 c_{-bh}\equiv C(1)\equiv pC(1)\equiv s\pmod2,
\]
using oddness, reflection of starts and pairing by $I$. Reflect positions
by negating their weights, moving to the partner copy or staying in a
reserved copy. Fill the reserved zeroes with the fixed objects and the
other zeroes by pairs. Fill positive positions by weight and the negative
ones by reflection. The product $[p]_{z^b}C(z)$ guarantees the exact counts.
Turning forward within each copy gives the desired action.

Any two such decompositions can be identified copy by copy respecting
reflection and weights. This proves transitivity under the indicated
group, whose order is $s!\,2^u u!\prod_{m>0}a_m!$. The stabiliser
can permute the $s$ invariant copies, permute and flip the $v$ pairs of
centred copies, and permute pairs of intervals with each given positive
centre. A weight-preserving identification between two intervals of the
same type is unique. This gives~\eqref{eq:count}. Without reflection
one fills all positions independently by weight and divides by the
permutations of identical copies.
\end{proof}

\paragraph{Counting capped minimizers.}
Return to the unit step and the midpoint notation $c_i,d_i$ of
Theorem~\ref{thm:universal}. The next formula extends the reflected
count to mixtures of the two orbit shapes.

\begin{proposition}\label{prop:countoptimal}
Assume the tests of Theorem~\ref{thm:universal} pass. Write
$P_j=[z^j]P$, $f=\min(s,c_0)$, $g=s-f$ and
\[
 u=(P_0-s)/2,\qquad v=(c_0-f)/2,\qquad r=(d_0-g)/2.
\]
The number of permutations of the labelled objects that minimize
$V$ among admissible actions with $W\le p+1$ is
\[
 \frac{s!\,2^u u!\prod_{j>0}P_j!}
 {f!\,g!\,2^{v+r}v!\,r!\prod_{i>0}c_i!\,d_i!}.
\]
\end{proposition}
\begin{proof}
A capped action consists of intervals and exceptional orbits by
\eqref{eq:twotypes}. Each exceptional orbit centred at $i$ contributes
one negative term at $i$ and an interval contributes none.
Theorem~\ref{thm:universal} and Proposition~\ref{prop:slack} force
exactly $d_i$ exceptional copies at every centre in a minimizer.
Equation~\eqref{eq:twotypes} then forces $c_i$ interval copies.
Conversely these counts give the minimum by the two orbit costs.

If both central types occur then $c_0+d_0=s$ by the construction
in Theorem~\ref{thm:universal}. If only one occurs, all fixed objects
use that type. Thus $f$ intervals and $g$ exceptional copies are
invariant. The others at zero form $v$ and $r$ pairs respectively.

Fix a deck with these multiplicities and prescribed reflection.
There are $s!$ assignments of fixed objects to fixed slots,
$2^u u!$ assignments of free zero pairs, and $\prod_{j>0}P_j!$
assignments at positive weights. Reflection determines the rest.
Two assignments give the same permutation exactly when they differ
by a weight-preserving relabelling of the deck commuting with both
reflection and succession. Such a relabelling must match whole copies
of equal type and centre, since the weight set identifies both and
there is just one slot of each weight in a copy. Invariant copies
give $f!g!$ choices, central pairs give $2^{v+r}v!r!$, and positive
centres give $\prod_{i>0}c_i!d_i!$ with negative centres forced.
Dividing by this common fibre size proves the formula.
\end{proof}

\paragraph{Independent enumeration.}
We tested Corollary~\ref{cor:fixed} and Proposition~\ref{prop:countoptimal}
by listing permutations on labelled objects. For $(p,q_{\max},L)$ equal
to $(3,4,5),(5,3,6),(7,2,7)$ we used every nonempty symmetric
histogram in $[-L,L]$ with $q\le q_{\max}$ objects per residue.
For each possible $s$ one involution suffices, since pairs of opposite
weights and pairs of free zeroes may be relabelled. Fix the row order
of the residue-zero objects. Every possible permutation satisfying
period and advancement then corresponds uniquely to a choice of a
permutation for each of the other $p-1$ columns, reading each row
cyclically. This avoids any division by an orbit stabiliser in the test.
Of 284,826 candidates, 10,662 satisfied reflection. Among 573 systems
(215 with no fixed objects), 144 admitted the cap. In each feasible
case the unrestricted minimum variation equalled the capped minimum
and the number of capped minimisers agreed with the formula. The
script \texttt{enumerate\_actions.py} checks all these comparisons.
The finite test supplements the proofs above.

\subsection{What an individual edge must do}\label{sec:edge}

Assume $p\ge3$. Suppose a permutation on $X$ has all increments in $\{b,b-bp\}$.
Let $\delta_m$ count its downward jumps from weight $m$. Conservation
at weight $m+b$ gives $a_{m+b}=a_m-\delta_m+\delta_{m+bp}$. Hence
\begin{equation}\label{eq:drops}
 \delta_m=\sum_{i\ge0}(a_{m+ibp}-a_{m+b+ibp})=c_{m+b-bp}.
\end{equation}
The last equality follows by multiplying $C$ by $1-z^{bp}$ and
telescoping. Thus the quotient determines the exact number of drops
from each weight even before imposing a period condition. Conversely
such a permutation exists whenever $C$ is nonnegative, by the
unrestricted part of Theorem~\ref{thm:criterion}. On a $p$-cycle
the two permitted increments force exactly one drop, since their
sum is zero.

For the reflected construction with $b=1$ one can test the closing
edge without computing it. Let $x$ be a residue-zero seed and let
$d(x)$ count drops of $1-p$ on the first $h$ forward steps. For every
seed require the two allowed increments on those steps. Then the
assembled permutation has consecutive weights on each cycle if and
only if
\begin{equation}\label{eq:dropcriterion}
                    d(x)+d(Ix)\le1\qquad\text{for every seed }x.
\end{equation}
Indeed the reflected steps have the same increments as the forward
steps from $Ix$. The remaining step has increment
$1-p+p(d(x)+d(Ix))$. For a fixed seed, both counts must therefore
be zero. This gives a test on any proposed family of forward matchings,
including ones subject to restrictions on their edges.

Write \(P(N)\) for the number of partitions of \(N\), and \(s(N)\)
for the number fixed by conjugation.
\section{Binary words with three ones}\label{sec:words}

An example separates the two sources of exceptional cycles.
Here all quotient coefficients are nonnegative. Every exception is
forced by the given reflection.

\begin{theorem}[Three-one words]\label{thm:words}
Let \(p=6m\pm1\ge5\), \(m\ge1\), and \(h=(p-1)/2\).
Index the positions of a binary word by \(-h,\ldots,h\).
On words with three ones take \(w\) to be the sum of their positions
and \(I\) to be word reversal. Among admissible actions,
\[
 \min W=\min\Delta=p+1,\qquad
 \min V=2(p-1)\left(\frac{(p-1)(p-2)}6+m\right).
\]
Under \(W\le p+1\) the fewest exceptional cycles is \(m\).
One action realizes all these minima. Primality is unnecessary.
\end{theorem}

\begin{proof}
For comparison, rotation of positions by the inverse of three modulo
\(p\) already advances the statistic by one and is reversed by \(I\).
This proves residue balance. The metric problem concerns the integer
representatives in the indicated window.

The subset expansion of the Gaussian binomial gives
\[
 P(z)=z^{-3(h-1)}\genfrac{[}{]}{0pt}{}{p}{3}_{\!z},\qquad
 B(z)=z^{-(p-4)}\frac{(1-z^{p-1})(1-z^{p-2})}{(1-z^2)(1-z^3)}.
\]
Indeed, sorting the three positions and subtracting the initial triple
\((-h,1-h,2-h)\) gives three weakly increasing entries from zero
to \(p-3\). The unshifted quotient is the rational \(q\)-Catalan
polynomial for \((3,p-3)\), a special case of the broader theory
discussed in~\cite{Armstrong}. An elementary coefficient argument
suffices here. Up to its middle degree \(p-4\), neither numerator
correction contributes. By symmetry,
\[
 B_i=\#\{(a,b)\in\mathbb Z_{\ge0}^2:2a+3b=p-4-|i|\}.
\]
In particular \(B_i\ge0\). Each fixed triple is \((-a,0,a)\) with
\(1\le a\le h\), so \(s=h\). Counting \(b\)'s of the required parity gives
\[
\begin{array}{c|ccc}
 p&s&B_0&B_1\\ \hline
 6m-1&3m-1&m-1&m\\
 6m+1&3m&m&m
\end{array}
\]
In both rows $S=B_0+2B_1=h$. Thus word reversal attains the largest
feasible fixed count for this histogram.

Thus \(d_0=m\) and every other \(d_i=0\).
We have \(c_{\pm1}=0\), \(c_0=B_0+m\), and \(c_i=B_i\) for
\(|i|\ge2\). The capacity inequality is tight, \(c_0+d_0=s\).
Theorem~\ref{thm:universal} proves the assertions.
\end{proof}

\paragraph{Why ordinary rotation is insufficient.}
For \(m\ge2\) compare the optimal jump \(p+1\) with the rotation
by \(t=3^{-1}\bmod p\) positions. If \(p=6m-1\), then \(t=2m\).
Choose three positions among the final \(t\). All three wrap and
the jump is \(3t-3p=1-2p\). If \(p=6m+1\), then \(t=4m+1\).
Choose three positions among the first \(p-t=2m\). None wraps,
giving jump \(3t=2p+1\). The rotation satisfies the group laws but
cannot minimize the maximum jump in either family.

\paragraph{Evaluating one word.}
For a fixed weight \(w\) and leftmost position \(a\), the possible
middle positions \(b\) are exactly
\[
 \max(a+1,w-a-h)\le b\le\min(h-1,\lfloor(w-a-1)/2\rfloor).
\]
The last position is \(w-a-b\). At zero use \(b=0\) for fixed points
and \(b>0\) for free pair representatives. Match each list in
lexicographic order to its blocks in increasing centre order,
putting the central intervals before the central exceptional copies at
zero. At positive weights list all intervals first and then any
exceptional copies. At zero a free pair uses the positive centre.
The inverse scans the same counts. For \(t\ge0\), computing the number of solutions
of \(2a+3b=t\) requires just the number of integers in
\([0,\lfloor t/3\rfloor]\) congruent to \(t\) modulo two. There are none
for \(t<0\). Thus a scan uses \(O(p)\) arithmetic operations and
\(O(\log p)\)-bit indices. The supplied \texttt{triples.py} uses
a direct parity sum for transparency.

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{words.pdf}
\caption{The exceptional orbit from \texttt{triples.py} at $p=5$.
A filled position contributes its coordinate. The final word returns
to the first. Reversal negates the sum. The other five words
have consecutive weights, giving total variation $16+8=24$.}
\label{fig:words}
\end{figure}

For two ones, reversal instead forces every orbit to be invariant.
Appendix~\ref{app:words} gives the comparison and the obstruction for
\(p\ge7\).

\clearpage\part{Sharp results for rank and crank}\label{part:4}
The arguments use the abstract criterion of Part~\ref{part:3} with separate positivity and reflection inputs for each statistic. They do not require a particular signed walk.

\section{Consecutive modified ranks}\label{sec:modified}

Let $p=2h+1$ be $5$ or $7$, and let $N$ be $5k+4$ or $7k+5$, respectively,
for $k\ge0$. Write $J$ for partition conjugation and $R$ for the largest
part minus the number of parts. Stanton's modified rank $M$ changes the
ranks of $(N)$ and $(1^N)$ to $N-2$ and $2-N$, respectively~\cite{Stanton}.
Write $a_j$ for the number of partitions of $N$ of modified rank $j$.

\begin{theorem}[Consecutive modified ranks]\label{thm:interval}
Put $C(z)=\sum_j c_jz^j=(\sum_j a_jz^j)/[p]_z$.
At every admissible size $c_{-h}\ge s(N)$, with equality exactly at
\[
  (p,N)=(5,4),(5,9),(5,14),(7,5),(7,12),(7,19).
\]
At every other size the surplus is at least two.
The partitions of $N$ can be arranged in cycles of length $p$ such that the
modified ranks in each cycle are $p$ consecutive integers, read in
increasing order with wraparound, and $JFJ=F^{-1}$ for the resulting
permutation $F$.
\end{theorem}

\paragraph{Transfer of the residue cycles.}
Let $S$ interchange $(N)$ and $(1^N)$ and fix everything else.
Since $2N-3\equiv0\bmod p$, we have $M(x)\equiv R(Sx)\bmod p$.
Also $S^2=1$ and $SJ=JS$. If $f$ is the ordinary-rank action of Theorem~\ref{thm:main},
$SfS$ advances the modified rank by one modulo $p$ and retains exact
period and conjugation reversal. The declarations \texttt{modified5} and
\texttt{modified7} in \texttt{DirectModified.lean} prove this for all $k$. In particular the polynomial
$\sum a_jz^j$ is divisible by $[p]_z=1+z+\cdots+z^{p-1}$, since each orbit
contributes $[p]_z$ modulo $z^p-1$.

The transfer gives the residue law directly. To obtain consecutive
\emph{integer} values we shall use the rank inequalities of~\cite{BMR}
and assign partitions to positions globally.

\subsection{A common estimate for ranks and cranks}
Let $P(n)=0$ for $n<0$ and $P(0)=1$.

\begin{lemma}\label{lem:tailbound}
For integers $N\ge16000$ and $t\ge N/2-12$ we have
\[
             g(t):=P(t)-2P(t-1)+P(t-2)>s(N).
\]
\end{lemma}
\begin{proof}
There are $P(t)-P(t-1)$ partitions of $t$ into parts at least two.
Increasing the largest part by one maps the analogous partitions
of $t-1$ bijectively to those of $t$ with unique largest part.
Thus $g(t)$ counts those with repeated largest part. We inject the
self-conjugate shapes of size $N$ into this set.

\paragraph{The input.}
The diagonal hook lengths $h_1>\cdots>h_\ell$ of a self-conjugate
diagram are distinct odd parts summing to $N$. To reconstruct the
diagram, give the $i$th diagonal cell an arm and a leg of length
$(h_i-1)/2$ each. Subtract $(2\ell-1,2\ell-3,\ldots,1)$ from the
hook lengths, divide by two and conjugate. The multiplicities $d_i$
of the resulting parts satisfy
\[
 \sum_{i=1}^{\ell}i d_i=u=(N-\ell^2)/2.
\]
In either construction below the filler for a remainder $r\ge a$ uses
parts in $[a,2a-1]$. Write $r=qa+b$ with $0\le b<a$ and take $q-1$
copies of $a$ and one $a+b$.

\paragraph{At least thirteen diagonal cells.}
Use $d_i$ copies of $i$ for $2\le i\le\ell$. Add two parts $2\ell+2$
and fill the remainder with $a=\ell+1$. The remainder is at least
$\ell^2/2-4\ell-16\ge \ell+1$ for $\ell\ge13$. The largest part is even
and recovers $\ell$. Discard the filler and the two largest parts,
then recover $d_1$ from the weight $u$.

\paragraph{At most twelve diagonal cells.}
Choose the least $j$ maximising $j d_j$. Add two parts
$L=51+2(\ell(\ell-1)/2+j-1)$, an odd number between 51 and 205.
For $i\ne j$ write $d_i=2q_i+b_i$ with $b_i=0$ or $1$. Insert
$q_i$ parts $2i$ and $b_i$ parts $2i+1$. Their total excess over
$u-jd_j$ is at most $\sum_{i=1}^{12}(i+1)=90$.
Since $jd_j\ge u/\ell$, the stored parts weigh at most
$u-jd_j+90$. Including the two parts $L$, the remainder is at least
\[
 t-(u-jd_j+90)-2L
 \ge -12+\frac{16000-144}{24}-90-410
 =\frac{446}{3}>26.
\]
Here $t-u\ge-12$, $jd_j\ge (16000-144)/24$ and $L\le205$.
Fill with $a=26$.
The largest part decodes $(\ell,j)$ by the disjoint triangular ranges.
Parts below 26 recover all $d_i$ except $d_j$, determined by $u$.
Thus the map is injective and its two cases are disjoint.

A filler part may equal $L=51$, which does not affect the decoding.
Every image has largest part at least 28. For even $t$ the all-twos
partition is missed, and for odd $t$ the partition with three threes
and all remaining parts two is missed.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:interval}}
\begin{proof}
By~\cite[Theorem 1.6]{BMR}, $c_j\ge0$ at every admissible size.
For $N\ge39$ the ordinary count at $m$ is at least the count at
$m+1$ for $0\le m\le N-3$.
There is one ordinary partition at rank $N-3$, namely $(N-1,1)$,
and none at $N-2$. Thus the modification gives $a_m\ge a_{m+1}$ for
all $m\ge0$. Comparing coefficients in
$(1-z^p)C(z)=(1-z)\sum a_jz^j$ and summing towards the upper end yields
\begin{equation}\label{tail}
 c_{-h}=\sum_{i\ge0}(a_{h+ip}-a_{h+1+ip}).
\end{equation}

For $N\ge16000$ each summand is nonnegative. We exhibit one that
alone exceeds $s(N)$.

\paragraph{The target.}
Take the least $m\ge\lfloor N/2\rfloor$ congruent to $h\bmod p$.
Then $t=N-1-m\ge N/2-7$. Neither $m$ nor $m+1$ is modified.
Delete the largest part of a rank-$m$ partition and increase each
remaining part by one. With $b$ remaining parts the deleted part is
$m+b+1$, so the output is a partition of $t$ into parts at least two.
This is reversible since the restored first part exceeds $N/2$.
For rank $m+1$ the same operation gives size $t-1$.
Increasing the largest part of the latter partition by one accounts
exactly for the outputs of size $t$ with a unique largest part.
Consequently $a_m-a_{m+1}$ counts partitions of $t$ into parts at least
two with the largest part repeated.

This gives $g(t)>s(N)$
by Lemma~\ref{lem:tailbound}.

\paragraph{Finite range.}
For $N<16000$ we check the inequality using exact integers.
Let $P(n)$ denote the ordinary partition number, with $P(0)=1$
and $P(n)=0$ for $n<0$. Euler's pentagonal recurrence gives
\[
 P(n)=\sum_{i\ge1}(-1)^{i-1}
 \left(P\bigl(n-i(3i-1)/2\bigr)+P\bigl(n-i(3i+1)/2\bigr)\right)
 \quad(n>0).
\]
Independently, $\scn$ is the coefficient of $q^N$ in
$\prod_{j\ge1}(1+q^{2j-1})$ by the diagonal hook description.
In the program each odd factor is applied in descending order of
degree, so it can be used at most once.

\paragraph{Computing exact ranks.}
Let $B_m(n)$ count partitions of $n$ of ordinary rank at least $m$.
For $m\ge0$ and $n>0$ Dyson's map~\cite{DysonSym} gives
\[
 B_m(n)= P(n-m-1)-B_{m+3}(n-m-1).
\]
Indeed, delete the largest part $w$ of a partition on the left, add one
to every remaining part and pad with ones to length $w-m-1$.
The rank hypothesis guarantees that the padding is possible. The
result has size $n-m-1$ and rank at most $m+2$. Conversely delete
the first column of such a partition of length $b$, discard zeroes
and prepend $b+m+1$. The upper rank bound makes that a largest part.
This includes the empty input on the smaller side. At negative sizes
both counts on the right vanish.

Iterate the recurrence and subtract the expression for $B_{m+1}(N)$
from that for $B_m(N)$. With $w_j=N-jm-j(3j-1)/2$, this gives
\[
 a_m=\sum_{j\ge1}(-1)^{j-1}
 \bigl(P(w_j)-P(w_j-j)\bigr)
 +\mathbf 1_{m=N-2}-\mathbf 1_{m=N-1},\qquad m\ge0 .
\]
The recursion ends at nonpositive size because the rank threshold
after any step is positive.

\paragraph{Results.}
For $39\le N<16000$ the first term $a_h-a_{h+1}$ in~\eqref{tail}
alone is at least $\scn+2$. The check covers 3,193 progression terms for
five and 2,280 for seven. For the twelve smaller cases use all of
\eqref{tail}. The table records $(N,\scn,c_{-h})$.
\begin{center}
\begin{tabular}{cl}
\toprule
$p$ & Triples in increasing size\\
\midrule
5 & $(4,1,1),\ (9,2,2),\ (14,3,3),\ (19,6,10),$\\
  & $(24,11,21),\ (29,17,63),\ (34,26,138)$\\[3pt]
7 & $(5,1,1),\ (12,3,3),\ (19,6,6),\ (26,12,28),\ (33,25,85)$\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{Finite.py} implements these calculations.
In fact \texttt{TailFirstDrop.lean} proves
$a_h-a_{h+1}\ge s(N)+2$ at all admissible $N\ge39$, without an
upper cutoff.
The parity in Theorem~\ref{thm:criterion} makes every positive
surplus at least two. That theorem now gives the cycles.
\end{proof}

\subsection{A sharp support obstruction at size nine}\label{sec:nine}
To see what prevents a direct proof by the original walks, take $N=9$
and $p=5$. Transport the labelled maps by applying $S$ before and after
the walk, leaving the labels unchanged. From $x=(3,1^6)$ of rank $-4$,
the five output modified ranks in label order are
\[
             2,\quad 7,\quad 7,\quad 2,\quad 7 .
\]
All exceed $-3$. In a cycle on five consecutive ranks the next rank
must be $-3$ or $-8$. Thus no choice among these edges can succeed.
This rules out selection on the original support. It does not rule out rerouting.

In the original construction two maps, $0\to1$ and $1\to2$ modulo five,
determine all cycles by reflection in rank zero. By~\eqref{eq:dropcriterion} any admissible forward choice must respect the drop bound. Exactly one additional
pair in these two maps suffices here. Allow
\[
                  (3,1^6)\ \longmapsto\ (3,2,1^4).
\]
It merges two ones and raises the integer rank from $-4$ to $-3$.
Here are six cycles. Read each row from left to right and back to the
first entry. The right column gives the set of integer ranks in that row.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{cccccc}
\toprule
$0$ & $1$ & $2$ & $3$ & $4$ & Interval\\
\midrule
$(7,2)$ & $(8,1)$ & $(9)$ & $(6,2,1)$ & $(7,1^2)$ & $[3,7]$\\
$(5,1^4)$ & $(5,2,1^2)$ & $(5,3,1)$ & $(3,2^2,1^2)$ & $(4,2,1^3)$ & $[-2,2]$\\
$(4,3,1^2)$ & $(4,3,2)$ & $(5,2^2)$ & $(5,4)$ & $(6,3)$ & $[0,4]$\\
$(4,2^2,1)$ & $(2^3,1^3)$ & $(2^4,1)$ & $(3^2,1^3)$ & $(3^2,2,1)$ & $[-4,0]$\\
$(3^3)$ & $(4^2,1)$ & $(6,1^3)$ & $(4,1^5)$ & $(3,2^3)$ & $[-2,2]$\\
$(2^2,1^5)$ & $\mathbf{(3,1^6)}$ & $\mathbf{(3,2,1^4)}$ & $(1^9)$ & $(2,1^7)$ & $[-7,-3]$\\
\bottomrule
\end{tabular}
\end{center}
The two centred rows are fixed as sets by conjugation. The other
rows form two reflected pairs. Summing the starting monomials gives
$C(z)=z^{-7}+z^{-4}+2z^{-2}+1+z^3$.

\paragraph{Verification and open direction.}
\texttt{Nine.lean} checks coverage, disjointness, the integer ranks and
reflection. \texttt{ExampleObstruction.lean} proves that eleven of
the twelve forward pairs belong to the transported support, with
the one exception in bold. \texttt{Support.py} checks the same data. The example suggests looking for a direct rule to modify the
signed walks without assuming positivity. It gives no general bound on
the number of new pairs needed.

\section{Sharp spread and jump bounds for ordinary rank}\label{sec:width}

We now minimise the largest rank displacement, allowing several orbits
to have gaps. Write $N=pk+h+2$, where $p=2h+1$ is $5$ or $7$. For a
permutation $F$ of the partitions of $N$ with $p$-cycles advancing
ordinary rank by one modulo $p$, define
\[
 W(F)=\max_{\mathcal O}\bigl(\max_{\lambda\in\mathcal O}R(\lambda)
              -\min_{\lambda\in\mathcal O}R(\lambda)\bigr),
 \qquad
 \Delta(F)=\max_\lambda |R(F\lambda)-R(\lambda)| ,
\]
where $\mathcal O$ runs over the orbits. Call an orbit with
nonconsecutive ranks exceptional.

\begin{theorem}[Optimal Dyson rank]\label{thm:width}
Both minima are $p+1$, attained simultaneously with $JFJ=F^{-1}$.
Among actions with this symmetry and $W(F)=p+1$, the least number
of exceptional orbits is one if $k=0$, three for
\[
 (p,N)=(5,9),(5,14),(7,12),(7,19),
\]
and two in all other cases.
\end{theorem}

\begin{proof}
Put $L=1-N$. Rank $L$ occurs once and rank $L+1$ is absent.
The orbit containing $L$ must represent the residue of $L+1$, hence
must reach at least $L+p+1$. Also, if $\Delta(F)\le p$, every jump is
$1$ or $1-p$. Their sum around each orbit forces exactly one jump of
$1-p$, giving consecutive ranks. This contradicts the spread bound.

Besides ordinary intervals of $p$ ranks we use the sets
\begin{equation}\label{eq:Edef}
 E_j=\{j,j+p+1\}\cup\{j+2,\ldots,j+p-1\},\qquad
 \sum_{r\in E_j}z^r=z^j(1-z+z^2)[p]_z .
\end{equation}
Each represents all residues once. The cyclic order is determined by
residue advancement, beginning $j,j+p+1,j+2,\ldots,j+p-1$.
For $k=0$ direct enumeration at $N=4,5$ gives just $E_L$, and
negation reverses this order.

Assume $k\ge1$. The extreme orbits are distinct since $2N-2>p+1$.
For spread at most $p+1$ their rank sets must be $E_L$ and
$-E_L=E_{L+2kp}$. Indeed the missing $L+1$ forces $L+p+1$, while
$L+p$ would repeat the first residue. Let $B(z)$ be the ordinary
rank polynomial divided by $[p]_z$. Undoing the modification gives
\[
 B(z)=C(z)+(1-z)^2\sum_{t=0}^{2k}z^{L+pt},
\]
since $N-2-L=(2k+1)p$. After removing the two forced sets the
remaining quotient is
\[
 U(z)=C(z)-z^{L+1}-z^{L+2kp+1}
               +(1-z)^2\sum_{t=1}^{2k-1}z^{L+pt}.
\]

We claim that $U$ is nonnegative. The subtractions at the two ends
remove the extreme coefficients of $C$, each equal to one. The
interior decreases are by two at $x=L+1+pt$ for $1\le t\le 2k-1$.
By reflection of starts $x\mapsto1-p-x$ take $x\ge-h$. For $N\ge39$,
\[
 c_x=\sum_{b\ge1}(a_{x+pb-1}-a_{x+pb})
\]
has nonnegative summands by modified-rank monotonicity.
The indices $x+pb$ include $N-1$ and $N-1-p$, since
$x\le N-1-2p$ and $x\equiv N-1\pmod p$.
The first contributes one and the second contributes
$P(p+1)-2P(p)+P(p-1)$, where $P$ is the ordinary partition
function. Indeed at ranks $m=N-2-p,N-1-p$ deleting the first row
and adding one to each remaining row gives a partition of $N-1-m$
with parts at least two. The inverse works since $m\ge N/2$.
This second contribution is two for $p=5$ and three for $p=7$.
For $k\ge1$ and $N<39$, direct enumeration gives the following
minima over the interior indices in increasing order of $N$.
\[
\begin{array}{c|c|c}
p& N & \min_{1\le t\le2k-1} c_{L+1+pt}\\ \hline
5&9,14,19,24,29,34&2,3,3,3,3,3\\
7&12,19,26,33&3,4,4,4
\end{array}
\]
The accompanying \texttt{Width.py} computes these values using
$c_j=c_{j-p}+a_j-a_{j-1}$, starting below the support.

It remains to make the construction reversible under conjugation.
Pair the forced sets by negation. The coefficient of $z^{-h}$ in
$U$ is $c_{-h}-2$, since $L+1+kp=-h$. If $c_{-h}\ge s(N)+2$,
the remaining intervals admit the slot assignment of
Theorem~\ref{thm:criterion}. The two forced sets have no zero
and are filled in conjugate pairs. This gives the minimum of two
exceptional orbits.

By Theorem~\ref{thm:interval} and the finite checks, the remaining
cases are precisely the four listed, each with $c_{-h}=s(N)$.
Two exceptional orbits cannot suffice, since then the remaining
centred intervals supply only $s(N)-2$ slots for fixed shapes.
Use the additional set $E_{-h-1}$, which is stable under negation.
Removing it subtracts one at $-h-1$ and $-h+1$ and adds one at
$-h$ in $U$. Both subtractions are available from the $t=k$ term
above. We now have $s(N)-1$ centred intervals and the centred
exceptional set. Assign one fixed shape to the zero of each, pair
the remaining intervals by negation, and fill opposite ranks by
conjugation. This gives $JFJ=F^{-1}$ because negating residues
reverses their cyclic order. In all cases $\Delta(F)\le W(F)=p+1$.
\end{proof}

\begin{corollary}\label{cor:one}
If the restriction on spread is dropped, exactly one exceptional
orbit suffices and is necessary, still with $JFJ=F^{-1}$.
Its spread is necessarily $2N-2$.
\end{corollary}
\begin{proof}
Both extremes must belong to exceptional orbits because of the
missing neighbours. For a single such orbit use the rank set
\[
  \{1-N,N-1\}\cup\{1-h,\ldots,h-1\}.
\]
The extremes have residues $h,-h$, completing the list of residues.
Reserve one self-conjugate shape at zero. Such a shape exists by
the diagonal hooks $(N)$ for odd $N$ and $(N-1,1)$ for even $N$.
Order by residue and pair opposite ranks by conjugation.

To check that all positions can be filled, replace the extreme
ranks of this set by the modified values $2-N,N-2$. Write $B_*(z)$
for the sum of its modified monomials divided by $[p]_z$.
For $j\le-h$, multiplication by $(1-z)/(1-z^p)$ gives
\[
 [z^j]B_*=\mathbf1_{j\ge2-N,\ j\equiv-h\ (p)}
             -\mathbf1_{j\ge3-N,\ j\equiv1-h\ (p)}.
\]
All positive entries here are at $j=2-N+pt$, $0\le t\le k$.
There $c_j\ge1$ by the extreme and interior estimates in the proof
of Theorem~\ref{thm:width}, including $c_{-h}=1$ when $k=0$.
By symmetry $C-B_*$ is nonnegative everywhere, so the prescribed
positions are available. Its central coefficient is $c_{-h}-1\ge
s(N)-1$. Theorem~\ref{thm:criterion} fills the remainder, on which
ordinary and modified ranks agree.
\end{proof}

\begin{corollary}\label{cor:variation}
Let $e$ be the minimum exceptional-orbit count of
Theorem~\ref{thm:width}. Among all ordinary rank actions as above
satisfying $JFJ=F^{-1}$, with no restriction on spread or jumps,
\[
 \min_F\sum_{\lambda\vdash N}|R(F\lambda)-R(\lambda)|
   =2(p-1)\left(\frac{P(N)}p+e\right).
\]
The construction of Theorem~\ref{thm:width} attains this minimum.
\end{corollary}

\begin{proof}
On an orbit $\mathcal O$, write the jumps as $1+pj_i$, put
$A_{\mathcal O}=\sum_i\max(j_i,0)$ and let $q$ count the positive
jumps. Since $\sum_i j_i=-1$, the negative $j_i$ have total absolute
value $A_{\mathcal O}+1$. Hence $p-q\le A_{\mathcal O}+1$. Half the
variation on this orbit is the sum of the positive jumps,
\[
 V_{\mathcal O}=q+pA_{\mathcal O}
       \ge(p-1)(1+A_{\mathcal O}).
\]
Equality holds on ordinary intervals with $A_{\mathcal O}=0$
and on $E_j$ with $A_{\mathcal O}=1$, where there are two jumps of
$1-p$ and one of $p+1$. Also $A_{\mathcal O}=0$ forces an ordinary
interval. Thus it suffices to prove $\sum_{\mathcal O} A_{\mathcal O}
\ge e$.

The spread of an orbit is at most $V_{\mathcal O}$ by following
the cycle from its minimum to its maximum. Since $q\le p-1$,
an orbit containing both extremes has
\[
 (2k+1)p+1=2N-2\le V_{\mathcal O}\le p-1+pA_{\mathcal O},
\]
so $A_{\mathcal O}\ge2k+1$. This suffices, including when $k=0$.
Otherwise the two extreme orbits are both exceptional because the
ranks immediately inside the extremes are absent. This proves the
bound unless $e=3$ and the two extreme orbits are the only
exceptional ones.

In this last case $J$ interchanges the two extreme orbits. All
$s(N)$ fixed shapes therefore lie on distinct centred ordinary
intervals. For any orbit let $u,v$ be its unique ranks in residues
$h,-h$ respectively. The contribution of this orbit to
$[z^{-h}]B(z)$ is
\[
 \mathbf{1}_{u\ge h}-\mathbf{1}_{v\ge h+1}.
\]
Indeed the orbit polynomial is divisible by $[p]_z$ because the
residues occur once each, and the upper-tail coefficient formula
counts precisely these two events with opposite signs. An ordinary
interval contributes one if centred and zero otherwise. But
$[z^{-h}]B(z)=c_{-h}-2=s(N)-2$ by the formula for $B$.
Both exceptional orbits must therefore contribute $-1$.
On the orbit containing $L$ we have $u=L$ and $v\ge h+1$,
so its spread is at least $h+1-L=(k+1)p+1$. The upper bound
$V_{\mathcal O}\le p-1+pA_{\mathcal O}$ now forces
$A_{\mathcal O}\ge k+1\ge2$. Together with the other exceptional
orbit this proves the required inequality.
\end{proof}

\section{Crank intervals reversed by pseudo-conjugation}\label{sec:crank}

The interval criterion also distinguishes the four crank quotients in
Stanton's OPAC-003 and OPAC-004 from their refinements with a prescribed
reflection. Here that reflection is Berkovich and Garvan's
pseudo-conjugation \(I\)~\cite[Appendix A]{BG02}.

For a partition of \(N\ge2\), let \(u\) be the number of ones.
The Andrews--Garvan crank~\cite{AG} equals the largest part if \(u=0\).
If \(u>0\), it equals \(v-u\), where \(v\) counts parts greater than \(u\).
Use the ordinary crank for step \(b=2\). For step \(b=1\) use
Stanton's modified crank, replacing the values at \((N)\) and
\((1^N)\) by \(N-p\) and \(p-N\), respectively.

We recall the reflection in coordinates to specify its action even on
crank zero. In a partition without ones replace one largest part \(u\)
by \(u\) ones. The inverse applies when \(u>0\) and \(v=0\). If both
\(u,v>0\), let \(\alpha\) consist of the parts in \([2,u]\).
Subtract \(u+1\) from each of the \(v\) large parts and conjugate the
diagram of these differences. Write the result as \((\beta,1^e)\), where
\(\beta\) has parts in \([2,v]\). The data are reversible and
\[
 N=uv+u+v+|\alpha|+|\beta|+e.
\]
The map \(I\) interchanges \((u,\alpha)\) with \((v,\beta)\) and
retains \(e\). It negates both crank statistics, since it also
interchanges the two extreme partitions. Its fixed points have
\(u=v,\ \alpha=\beta\). Thus their number is \(s(N)\), by the
Berkovich--Garvan identity~\cite[(A.2)--(A.4)]{BG02}
\begin{equation}\label{eq:crankfixed}
 1+q+\sum_{u\ge1}
 \frac{q^{u(u+2)}}{(1-q)\prod_{j=2}^u(1-q^{2j})}
 =\prod_{j\ge0}(1+q^{2j+1}).
\end{equation}
The initial \(1+q\) concerns sizes outside our range.

\begin{theorem}[Crank intervals]\label{thm:crank}
For each row of the table let \(N=pk+r\), \(k\ge0\), and
\(h=(p-1)/2\). A decomposition into \(p\)-cycles on arithmetic
progressions of crank values of step \(b\), advancing by \(b\)
modulo \(p\) and satisfying \(IFI=F^{-1}\), exists exactly when
\(k\ne1\). Here \(F\) denotes the successor permutation.
Writing \(c_{-bh}\) for the central coefficient of the quotient by
\([p]_{z^b}\), the last two columns give all cases of deficit and
equality. At all other sizes \(c_{-bh}>s(N)\).
\[
\begin{array}{ccc|c|c}
 p&r&b&N\text{ with }c_{-bh}=s(N)-2&N\text{ with }c_{-bh}=s(N)\\ \hline
 5 &4&1&9 &4,14,19\\
 7 &5&1&12&5,19\\
 11&6&1&17&6\\
 5 &4&2&9 &4,14
\end{array}
\]
\end{theorem}

\begin{proof}
Write \(M(m,N)\) for the ordinary crank counts and \(a_m\) for the
counts in the relevant row. The required quotient is a nonnegative
Laurent polynomial by Bringmann, Gomez, Rolen and Tripp~\cite[Theorem 1.3]{BGRT}.
By Theorem~\ref{thm:criterion} it remains to compare \(s(N)\) with
\begin{equation}\label{eq:crankcentre}
 c_{-bh}=\sum_{j\ge0}
   \bigl(a_{bh+jbp}-a_{bh+jbp+b}\bigr).
\end{equation}
Indeed, multiplying back by \(1-z^b\) and telescoping from the
positive end gives this formula.

Assume \(N\ge130\). We need only the range \(2\le m\le N-2\)
of \(M(m,N)\ge M(m+1,N)\) for \(N\ge44\)
from Ji and Zang~\cite[Theorem 1.7]{JiZang}.
For \(N/2\le m\le N\) we have
\begin{equation}\label{eq:cranktail}
 M(m,N)=P(N-m)-P(N-m-1),
\end{equation}
where \(P\) vanishes on negative arguments. Indeed a partition
with \(u\ge1\) ones and crank \(m\) has size at least
\(u+(u+m)(u+1)>N\). With no ones, deleting a largest part \(m\)
leaves a partition into parts at least two of size \(N-m\le m\).

For \(b=1\) the modification removes the increase from \(N-1\)
to \(N\). Adding one to the count at \(N-p\) preserves
monotonicity, since the preceding drop from \eqref{eq:cranktail} is
\[
  P(p+1)-2P(p)+P(p-1)=2,3,7
  \quad\text{for }p=5,7,11,\ \text{respectively}.
\]
For \(b=2\) the only possible adverse comparison is from \(N-2\)
to \(N\), and both counts are one by \eqref{eq:cranktail}.
Thus all terms in \eqref{eq:crankcentre} are nonnegative in both
cases.

Choose the first \(m=bh+jbp\) with \(m\ge N/2\) and put \(t=N-m\).
Then \(N/2-11<t\le N/2\), and \(m+b<N-p\). This single summand
is bounded below by
\[
 M(m,N)-M(m+1,N)=P(t)-2P(t-1)+P(t-2).
\]
For \(N\ge16000\) this exceeds \(s(N)\) by
Lemma~\ref{lem:tailbound}.

For reproducibility we give the remaining integer checks.
For \(130\le N<16000\) the same strict inequality holds at the
specified \(t\) in each row. For \(N<130\) evaluate
\eqref{eq:crankcentre} directly using~\cite[(3.1)]{BG02}
\[
 M(m,N)=\sum_{j\ge1}(-1)^{j-1}
 \left(P(N-mj-\tbinom{j}{2})-P(N-mj-\tbinom{j}{2}-j)\right),
 \qquad m\ge0,\ N\ge2,
\]
and adjust the two extreme terms when \(b=1\). The only
nonpositive differences \(c_{-bh}-s(N)\) are those displayed in
the theorem. The two ranges contain respectively
\(3174,2267,1442,3174\) and \(26,18,12,26\) inputs in table order.
The accompanying \texttt{Crank.py} computes \(P\) by adjoining
successively all allowed parts, and \(s\) from
\eqref{eq:crankfixed}. Each added factor \((1-q^i)^{-1}\)
uses the update \(d_j\gets d_j+d_{j-i}\) in increasing order
of \(j\ge i\).
\end{proof}

\begin{corollary}\label{cor:repair}
In each deficient case of Theorem~\ref{thm:crank}, exactly one
orbit outside the prescribed progression form is necessary and
sufficient. If each orbit must remain in one class modulo \(b\)
(constant parity for \(b=2\)),
the minimum possible maximum spread and the minimum possible maximum
absolute jump are both \(b(p+1)\). One action attains both.
\end{corollary}

\begin{proof}
In the four deficient cases the two neighbouring coefficients
\(c_{-bh-b}\) and \(c_{-bh+b}\) both equal one, by the same calculation
as \eqref{eq:crankcentre} with \(bh\) replaced by \(bh+b\) for the
second coefficient and reflection for the first. Using the formula \eqref{eq:Edef}, valid also for \(p=11\), take one orbit with
weights
\[
 bE_{-h-1}=b\bigl(\{-(h+1),h+1\}\cup\{1-h,\ldots,h-1\}\bigr).
\]
Its elements represent all residues once, and its polynomial divided
by \([p]_{z^b}\) is
\(z^{-bh}(z^{-b}-1+z^b)\). Removing it leaves a nonnegative
quotient with central coefficient \(s(N)-1\). Thus the indicated
weights are available. Use one fixed point at zero and one
\(I\)-pair for each pair of opposite nonzero weights. Order the
orbit by advancement by \(b\) modulo \(p\), so that \(I\) reverses it.
Theorem~\ref{thm:criterion} applies to the remaining set.

For the lower bounds, divide differences from the minimum weight in
each orbit by \(b\). These integers cover all residues once and
advance by one modulo \(p\). If their spread is at most \(p\), then
it is at most \(p-1\), since both endpoints of a spread of \(p\)
would have equal residue. If their absolute jumps are at most \(p\),
the jumps can only be \(1\) and \(1-p\), with exactly one of the latter
by summation. Either restriction on all orbits would give only
intervals, contrary to Theorem~\ref{thm:crank}.
\end{proof}

\subsection{Sharp bounds for the ordinary crank}\label{sec:ordinarycrank}

Keep the three progressions \(N=pk+r\) of Theorem~\ref{thm:crank}.
Use the ordinary crank \(K\) throughout. Define \(W,\Delta\) and exceptional
orbits as in Section~\ref{sec:width} with \(K\) in place of \(R\).
Here a cycle advances by one modulo \(p\), and we impose \(IFI=F^{-1}\).

\begin{theorem}[Optimal ordinary crank]\label{thm:crankwidth}
Let \(k\ge1\). The minimum values of \(W\) and \(\Delta\) both equal
\(p+1\). Among the actions of minimum spread, the fewest exceptional
orbits possible is \(e=2+\mathbf 1_{k=1}\). Even without the spread
constraint,
\[
 \min_F\sum_{\lambda\vdash N}|K(F\lambda)-K(\lambda)|
      =2(p-1)\left(\frac{P(N)}p+e\right).
\]
One action attains all these bounds simultaneously.
\end{theorem}

\begin{proof}
The weights \(\pm N\) occur once each and \(\pm(N-1)\) are absent.
As in Theorem~\ref{thm:width}, this forces \(W,\Delta\ge p+1\), and at
spread \(p+1\) the extreme cycles have distinct weight sets
\(E_{-N}\) and \(-E_{-N}=E_{N-p-1}\).

Let \(C\) be the quotient by \([p]_z\) of the modified crank polynomial.
Restoring the ordinary crank gives the quotient
\[
 B=C+z^{-N}-z^{1-N}+z^{N-p+1}-z^{N-p}.
\]
Thus removing the two forced sets leaves
\(U=C-z^{2-N}-z^{N-p-1}\).
These are precisely the two extreme terms of \(C\), with coefficients
one by \eqref{eq:cranktail}. The quotient \(U\) is nonnegative,
and its central coefficient equals that of \(C\).

For \(k\ge2\) the interval criterion fills the rest, since
Theorem~\ref{thm:crank} gives \(c_{-h}\ge s(N)\).
For \(k=1\) the same coefficient is \(s(N)-2\), ruling out a
completion by intervals. The two neighbours of the centre are
unaffected by the subtractions, so Corollary~\ref{cor:repair}
again permits one additional set \(E_{-h-1}\).
Neither extreme set contains zero. Fill them by opposite \(I\)-pairs
and use the interval assignment on the remaining objects, reserving
a fixed point for the additional set when present. This construction
has \(\Delta\le W=p+1\) and the asserted exceptional-orbit count.

For total variation use \(A_{\mathcal O},V_{\mathcal O}\) from
Corollary~\ref{cor:variation}. It suffices to show
\(\sum_{\mathcal O}A_{\mathcal O}\ge e\).
An orbit containing both extremes has
\(p-1+pA_{\mathcal O}\ge V_{\mathcal O}\ge2N>3p-1\),
so \(A_{\mathcal O}\ge3\). Otherwise the two extreme orbits
are exceptional. Only \(k=1\) with no further exceptional orbits needs
attention. The involution exchanges the two extreme orbits, forcing
at least \(s(N)\) centred intervals. Since \([z^{-h}]B=s(N)-2\),
both extreme orbits contribute \(-1\) to this coefficient by the
same residue calculation as in Corollary~\ref{cor:variation}.
In particular the orbit through \(-N\) reaches a weight at least
\(h+1\), so \(p-1+pA_{\mathcal O}\ge V_{\mathcal O}\ge N+h+1>2p-1\).
This forces \(A_{\mathcal O}\ge2\), as required.
\end{proof}

For \(k=0\) there are \(p\) partitions, with one crank in each residue
class. The residue law therefore determines every image. There is just
one admissible action, and it forms a single cycle. Listing its successive ordinary
cranks from zero gives all the bounds directly.
\[
\begin{array}{cc|l|rrr}
 p&N&\text{cranks}&W&\Delta&\text{total variation}\\\hline
 5&4&0,-4,2,-2,4&8&6&24\\
 7&5&0,1,-5,3,-3,5,-1&10&8&36\\
 11&6&0,1,2,3,4,-6,6,-4,-3,-2,-1&12&12&40
\end{array}
\]

\begin{corollary}\label{cor:othersteps}
For ordinary rank at all sizes in Theorem~\ref{thm:width} and
ordinary crank at the sizes in Theorem~\ref{thm:crankwidth},
replace advancement by one with advancement by \(a\) modulo \(p\),
where \(2\le a\le p-2\). Then
\[
 \min W=p+1,\qquad \min \Delta=\max\{a,p-a\},\qquad
 \min_F\text{ total variation}=2a(p-a)P(N)/p.
\]
For each statistic the powers of one action realise all these
optima and retain the reversal symmetry.
\end{corollary}

\begin{proof}
The spread bound uses only the residues present.
Every jump \(d\equiv a\pmod p\) is either at least \(a\) or at most
\(a-p\), and both signs occur. Moreover
\(p\max(d,0)\ge a(d+p-a)\), with equality for \(d=a,a-p\).
Summing on each cycle gives positive variation at least \(a(p-a)\).
Now take the \(a\)-th power of the actions constructed above.
Every jump has absolute value at most \(p+1\), hence is \(a\) or
\(a-p\), since the next possibilities are \(a+p\ge p+2\) and
\(a-2p\le-p-2\). This proves simultaneous attainment. For step
\(p-1\) inversion gives exactly the bounds for step one.
\end{proof}

\section{Rank-to-crank bijections respecting reflection}\label{sec:intertwine}
In Question~1 of~\cite{BMR} the authors ask about the meaning of the
quotient coefficients and about bijections between ranks and cranks.
Theorem~\ref{thm:criterion} interprets each coefficient as a forced
orbit count. One can also count the bijections respecting the two
involutions.

\begin{proposition}\label{prop:intertwine}
Let \(p=5,7\) on the rank progressions of Theorem~\ref{thm:main}.
Take ordinary rank or modified rank, and ordinary crank or its
step-one modification. With \(w=P(N)/p\), \(s=s(N)\) and \(u=(w-s)/2\),
there are exactly
\[
                  s!\,2^u u!\,(w!)^h
\]
bijections \(T\) from the partitions of \(N\) to themselves taking
rank to crank modulo \(p\) and satisfying \(TJ=IT\).
\end{proposition}
\begin{proof}
Both statistics have \(w\) objects in each residue. For rank use
Theorem~\ref{thm:main} and its transfer, and for crank use the
divisibility in~\cite{BGRT} and the fact that its modification changes
the two extreme values by multiples of \(p\). Choose the \(h\)
bijections at residues \(1,\ldots,h\) freely. Reflection then determines
them at their negatives. At zero, match the \(s\) fixed points by
\eqref{eq:crankfixed}. Match the \(u\) remaining pairs freely, including
a choice of orientation for each. These choices are independent and
recoverable.
\end{proof}
Thus \(TfT^{-1}\) transports the ordinary rank action to an
\(I\)-reversed crank action whenever \(T\) uses ordinary rank.
The file \texttt{DirectCrank.lean} proves this transport for the direct cycles. This count allows global choices. It gives no distinguished rule
on individual diagrams.

\clearpage\part{Five-core cranks and further OPAC applications}\label{part:5}
The fibre constraints use core coordinates and a separate analysis of which weights can occur within each fibre. The unrestricted optima alone do not imply these constraints.

\section{The five-core crank and fixed quotient components}\label{sec:core}

We now turn to the integer statistic of OPAC-005~\cite{Stanton}.
Write \(j(\lambda)=\sum_{(a,b)\in\lambda}(-1)^{a+b}\) for the BG-rank.
Let \(r_i\) count the cells with column minus row congruent to \(i\)
modulo five and put \(n_i=r_i-r_{i+1}\), with cyclic subscripts.
For \(|\lambda|=5n+4\) the five-core coordinates
of Berkovich and Garvan~\cite[(4.9)--(4.16)]{BG08} satisfy
\[
 \begin{aligned}
 &\textstyle\sum_{i=0}^4\alpha_i=1,\quad
 n_0=\alpha_0+\alpha_4,\quad n_1=-\alpha_0+\alpha_1+\alpha_4,\\
 &n_2=-\alpha_1+\alpha_2,\quad
 n_3=-\alpha_2+\alpha_3-\alpha_4,\quad n_4=-\alpha_3-\alpha_4 .
 \end{aligned}
\]
Use the full integer \(\kappa=\sum_{i=0}^4 i\alpha_i\).
We seek cycles of five on consecutive \(\kappa\)-values, in cyclically
increasing order, preserving size and BG-rank.

Recall the core and quotient decomposition~\cite{GKS}. The 10-core
and the ten component partitions of the 10-quotient determine the
partition uniquely. Use the abacus with a multiple of ten beads,
so that the numbering of runners is fixed. Each box of the quotient
adds ten to the size. Removing a rim hook of ten preserves \(j\),
since its cells alternate in colour. It preserves \(\kappa\) as well,
since the contents are ten consecutive integers and all \(r_i\)
decrease by two. Thus both statistics depend only on the 10-core.

\begin{corollary}[Action form of Xiong's positivity theorem]\label{cor:core}
Fix any \(m\) of the ten runners. At all sizes \(5n+4\) the cycles
can be chosen to leave these \(m\) components unchanged and to commute
with replacing them by arbitrary partitions if and only if \(m\le9\).
\end{corollary}
\begin{proof}
Put
\[
 \Psi=\sum_{n\ge0}q^{n+1}\sum_{\lambda\vdash 5n+4}
       u^{j(\lambda)}z^{\kappa(\lambda)},\qquad
 E_2(q)=\prod_{d\ge1}(1-q^{2d}).
\]
The generating function for the specified components empty is
\(E_2(q)^m\Psi\), since each unrestricted component contributes
\(E_2(q)^{-1}\). Xiong~\cite{Xiong} proves nonnegativity of
\(E_2(q)^m\Psi/[5]_z\) exactly up to \(m=9\). The Lean proof
establishes this threshold by explicit injections on the
charge coordinates. By the unrestricted
part of Theorem~\ref{thm:criterion}, applied separately at each
power of \(q,u\), this is equivalent to interval cycles with these
components empty. Extend the permutation by the identity on the
chosen components. Conversely any action as stated restricts to the
empty components. This proves the assertion.
\end{proof}

\subsection{How many cycles must leave a fibre?}
The negative coefficient for the empty 10-quotient has a quantitative
interpretation. We give the general argument since it applies to any
division into fibres.

\begin{theorem}[Fibre crossing bound]\label{thm:cut}
Let a finite set of objects of integer weight be divided into fibres. Suppose the
weight polynomial of each fibre \(X\) is divisible by \([p]_z\),
\(p\ge3\), with Laurent quotient \(C_X=\sum c_i(X)z^i\).
Consider a decomposition of all objects into step-one interval cycles
of length \(p\). If \(c_t(X)=-d<0\), at least \(2d\) cycles meet both
\(X\) and its complement, and at least \(4d\) arrows change fibre.

Suppose this is the only negative entry among all the \(C_X\),
both \(c_{t-1}(X)\) and \(c_{t+1}(X)\) are at least \(d\), and
\(\sum_{Y\ne X}c_t(Y)\ge d\). Then both bounds are exact.
\end{theorem}

\begin{proof}
In each cycle consider the arrow from residue \(t-1\) to residue \(t\).
Let \(u,v\) be its weights and \(x,y\) the indicators of membership
in \(X\) at its ends. We have \(v\le u+1\). The recurrence
\(c_i(X)-c_{i-p}(X)=a_i(X)-a_{i-1}(X)\), where \(a_i(X)\) counts
objects of weight \(i\) in \(X\), gives
\[
 d=\sum_{\text{cycles}}\bigl(x\mathbf1_{u<t}-y\mathbf1_{v\le t}\bigr).
\]
A summand is at most \(x(1-y)\), since \(u<t\) implies \(v\le t\).
There are therefore at least \(d\) such arrows leaving \(X\).
Divisibility gives equally many objects of the two residues in
\(X\), so at least \(d\) such arrows enter it. Each cycle has only
one arrow of the specified residues. Each of these \(2d\) or more
cycles must cross the cut at least twice. In Lean,
\texttt{SpecificCut.lean} replaces each label by its membership
indicator in \(X\). This preserves \(C_X\) and counts precisely the
cycles and arrows crossing this cut.

For equality reserve \(d\) copies of \(E_{t-1}\) in \(X\). By
\eqref{eq:Edef} each subtracts \(z^{t-1}-z^t+z^{t+1}\) from \(C_X\).
The remainder is nonnegative, which also guarantees availability of
the reserved objects. Pair each copy with an interval starting at \(t\)
in a fibre \(Y\ne X\), using the assumed supply. Subtracting \(t\)
from all weights for display, form the two cycles
\[
 ((-1)_X,0_Y,1_Y,\ldots,(p-2)_Y),\qquad
 (1_X,2_X,\ldots,(p-2)_X,(p-1)_Y,p_X).
\]
Each interval crosses the cut exactly twice. Fill the remaining
intervals within individual fibres as in Theorem~\ref{thm:criterion}.
\end{proof}

\begin{theorem}[The size-34 obstruction]\label{thm:eight}
At size \(34\), the minimum number of cycles on which the full
10-quotient varies is eight. The minimum number of individual arrows
changing that quotient is sixteen. Both minima can be attained while
keeping any nine prescribed components fixed. For smaller admissible
sizes the minima are zero.
\end{theorem}
\begin{proof}
Here we give a finite proof independent of the positivity theorem.
For 10-cores of size \(N\) and BG-rank \(j\), let \(a_i\) count those
with \(\kappa=i\). Form \(c_i=c_{i-5}+a_i-a_{i-1}\) from below the
support. At sizes \(4,9,14,19,24,29,34\) the quotients are Laurent polynomials.
All coefficients are nonnegative except at \((N,j,i)=(34,0,0)\).
For \(N=34,j=0\) the full row from \(-6\) to \(6\) is
\[
 4,\ 4,\ 1,\ 20,\ 7,\ 18,\ -4,\ 18,\ 7,\ 20,\ 1,\ 4,\ 4 .
\]
At \(N=24,j=0\) we have \(c_0=8\). These checks can be reproduced
by listing partitions of the seven sizes and retaining a shape of
length \(l\) precisely when the set
\(\{\lambda_i+l-i:1\le i\le l\}\) contains \(b-10\) for each of its
elements \(b\ge10\). This is the abacus test for a 10-core, independent
of the number of padded rows. The file \texttt{Core.py} gives the
enumeration and checks the quotient tails.

At size 34 apply Theorem~\ref{thm:cut} at BG-rank zero, taking
the 10-quotient as the fibre index. Each fibre has the polynomial
for the core size obtained by subtracting ten times the total
quotient size. For the empty quotient we have \(t=0,d=4\), with
both neighbours equal to 18. Choose a single other fibre having one
box on the freely chosen runner and no others. Its core size is 24,
so the eight available starts at zero suffice. This attains eight
mixed cycles and sixteen changes while fixing the other nine runners.
At all other BG-ranks and all smaller admissible sizes the nonnegative
quotients permit cycles within individual fibres.
\end{proof}

\clearpage\part{Algorithms and computational complexity}\label{part:6}
The slot algorithm takes its multiplicities from the reflected decomposition. Its evaluation bounds also require the continuation counts developed here.

\section{Computing optimal successors and predecessors}\label{sec:prefix}

The existence proof uses finite matching. Its computational content
can be separated from the enumeration of the underlying sets. Here
we give a precise interface in which the evaluator can be verified.
The method uses ordered prefix blocks, a classical ranking and unranking
idea~\cite{NW,Wilf}. It does not need the two-tree rounding rule.

\begin{theorem}[Evaluation with prefix counts]\label{thm:prefix}
Suppose the test of Theorem~\ref{thm:universal} passes and its deck
of interval and exceptional copies is available by block multiplicities.
Suppose the object and slot representations below have respective
depths \(L_X,L_Y\), with equal root counts for each key. Then one
optimal successor can be evaluated with at most
\(2(L_X+L_Y)\) prefix-count queries. The same bound holds for the
predecessor. No table indexed by all objects is required.
\end{theorem}

\begin{proof}
A key specifies a positive absolute weight, a fixed zero or a free
zero pair. Each object carries an orientation bit and the binary path
of its representative. Positive weights are representatives and one
of each free zero pair is chosen consistently. A fixed zero has only
one allowed orientation. Reflection leaves the key and path unchanged
and flips orientation exactly on free pairs. The key and orientation
must determine the weight. Use the same conventions on slots. For
each allowed orientation the encoding and decoding must be inverse
between that fibre and the accepted paths for its key.

Use forced padding to a fixed depth. For each prefix the mass is the
sum of its two child masses, with terminal masses zero or one.
Encode an accepted path by its zero-based index. At each right branch
add the mass of the left child. To decode, compare the index to the
left mass and subtract it on a right branch. Induction on the remaining
depth gives both inverse identities and shows that every index stays
below its current mass. Every subtree of depth \(d\) has mass at most
\(2^d\).

Read the input key, orientation and path, then encode the path and
decode the index in the corresponding slot tree, retaining key and
orientation. This defines a bijection \(U\) preserving weights and
intertwining reflection. Rotate the slot by one residue, recompute its
key and orientation, then use the inverse transfer. The result is
\(U^{-1}\rho U\), where \(\rho\) denotes rotation within one copy.
For an exceptional copy the offsets in residue order starting at
residue \(-h\) relative to its centre are
\(h+1,-h+1,\ldots,h-1,-h-1\).
The action therefore has exactly the objectives proved in
Theorem~\ref{thm:universal}. Replacing \(\rho\) by \(\rho^{-1}\)
gives its inverse. Each transfer visits one path in each tree.
\end{proof}

\section{Polynomial-time complexity}\label{sec:cost}
The preceding theorem counts queries. To turn that count into a time
bound we must account for the representation of a prefix, the
construction of its possible completions and the cost of the integers
held in the tables. We first give the abstract charge and then
specialize it to the partition encodings. Section~\ref{sec:formalopt}
records the bounds established for the executable representations.
\paragraph{Cost model.}
Charge \(Q\) per level, including a prefix query, branch and arithmetic.
Allow \(R\) each for preprocessing, two conversions to paths and two
conversions from paths, with the slot move charged within preprocessing's
allowance. Equivalently the five charges can be grouped as four
conversions and one combined setup and move. If \(M\ge1\),
\(L_X,L_Y\le M^d\) and \(Q,R\le M^t\), then
\[
 2(L_X+L_Y)Q+5R\le9M^{d+t}.
\]
These bounds are hypotheses on the supplied representations and cost
model. In particular an arbitrary count oracle need not be efficient.

\paragraph{Building the slot representation.}
Store each centre and type once with its multiplicity in binary.
Use the pairing in the proof of Theorem~\ref{thm:universal}, reserving
initial indices for fixed copies and pairing consecutive remaining
central indices. At a free zero choose the positive centre or the
first of a central pair. A prefix in a padded binary index specifies
a contiguous range, whose mass is its intersection size with the
valid indices. More explicitly, for indices $0,\ldots,N-1$ with
$N\le2^L$, let a prefix of length $a$ represent $v$ and put
$b=2^{L-a}$. Its mass is $\min(N-vb,b)$ with truncated subtraction.
This counts $[vb,(v+1)b)\cap[0,N)$. Splitting the interval proves
additivity. At the leaves the accepted words are precisely the binary
indices below $N$, so their lexicographic ranks are their values.
A fresh query costs $L+4$ units when one prefix update or doubling
costs one unit. There are $a$ prefix updates, $L-a$ doublings and
four other operations (length subtraction, multiplication,
truncated subtraction and minimum).

Conversion between block indices and slots uses prefix
sums of multiplicities. For polynomial weight range and period,
compute the histogram from root counts, doubling the number of free
zero representatives, and divide from the low end. Each coefficient
of the quotient is a difference of two sums of histogram entries
by the recurrence in Section~\ref{sec:optimal}. All multiplicities
therefore have polynomial bit length when the input depths are
polynomial. The histogram identity and fixed count ensure the root
equalities. This supplies the slot side of the interface.

\paragraph{A finite-state implementation of the prefix queries.}
Suppose a deterministic binary machine with $S$ states accepts the
paths of length $L$ for a given key. Start a list with its final-state
indicators. Replace each entry by the sum of the two successor entries
in the previous list. By induction, row $j$ counts accepted suffixes
of length $j$ and each entry is at most $2^j$. After following a prefix
of length $a$, read the current state in row $L-a$. The two child
counts add to the parent count and terminal counts are zero or one.

Charge one unit per initial entry, prefix transition and list position
inspected, three further units per updated state (two transitions and
one addition), and one per routing step in addition to the query.
Even rebuilding every table and scanning from the head for each read,
one path of either kind costs at most
\[
 L\big(2S+LS(2S+3)+L+1\big).
\]
Indeed, each update reads at most $2S$ positions, and the final lookup
costs at most $S$. This is a polynomial bound in the stated operation
model. The number of states and the cost of constructing a machine
for a particular key must still be bounded separately.

\paragraph{Using a slot number directly.}
When the slots for each key form an initial segment of the padded
indices, the evaluator can skip both slot traversals. Take the index
returned by the object machine, access that slot, rotate it, and
unrank the resulting slot number with the new object machine.
Indeed the decoded padded index has its original number, and
encoding a valid slot path gives its binary value. Thus if direct
access agrees with the slot decoder and numbering with the slot path,
the result agrees with the two transfers for either direction of rotation.
With common object depth $L$ and $S$ states per machine, the two object
traversals together cost at most $2L(2S+LS(2S+3)+L+1)$ in the model above.
Setup, object conversions, direct slot access, numbering and rotation
are separate charges.

\paragraph{Partition representations.}
For rank use the paired Frobenius arms and legs, decreasing strictly in
each column. A pair \((a,b)\) costs \(a+b+1\), the first difference
is the rank, and exchanging columns conjugates the partition. For crank
use the coordinates of Section~\ref{sec:crank}. At positive crank with
\(u=0\), remove the largest part \(v\) and use the remaining parts as
\(\beta\), with no residual ones. For \(v\ge u>0\) read paired
multiplicities of \(\alpha,\beta\) from \(v\) down to two, setting
unavailable entries to zero and using the residual area for \(e\).
At zero require equal columns for fixed objects, or a smaller first
unequal entry in the first column for free representatives. The state
records remaining area, current bounds, comparison status and, for
crank, \(u,v\) and current part size. Each coordinate is bounded by the
area \(N\) and the number of coordinates is constant. This gives
polynomially many states and polynomial branching in \(N\).

\paragraph{Counting and selecting continuations.}
Here is an explicit cost bound after the first pair has been chosen.
For area $N$, let $m=(N+1)^2$, $S=3(N+1)^4$ and $C=m(S+3)+1$.
Use a table of $S$ rows indexed by the three comparison modes and
four integer registers between zero and $N$. For rank the registers
are the remaining area and the two strict upper bounds, with a
spare zero. For crank they are the remaining area, $u,v$ and the
current part size $k$. A mode requires equality, requires a first
strict inequality in the prescribed direction, or imposes no further
restriction. Ending in the second mode is forbidden.

Try all $m$ pairs $(i,j)$. Rank consumes $1+i+j$, requires both
strict bounds and updates the bounds to $(i,j)$. Crank requires
$k\ge2$, consumes $k(i+j)$, forces $i=0$ if $k>u$ and decrements
$k$. In either case disallow overspending. Rank may stop at zero
remaining area. Crank stops below part size two, with any remaining
area assigned to $e$ if $u>0$ and with zero remaining area required
otherwise. No accepted continuation has length greater than $N$,
since remaining area for rank and part size for crank decrease strictly.

Initialize each entry with its terminal indicator. At the next depth
add to this indicator the previous counts for all permitted successors.
Even linear scans of a full table suffice. Charge one for a terminal
indicator, two per candidate for the branch and accumulation, and
one per list entry tested, allowing one extra for an empty list.
Initialization and $N$ updates then cost at most $S+NSC$.
At depth $d$ every count is at most $2^{(2N+1)d}$.
A path traversal using the last table, allowing one comparison
per candidate and one further charge per level, costs at most
$1+N(C+m+1)$. The charges describe the mathematical algorithm,
including one computation of each row of candidate counts per
visited node. They exclude the construction of the initial keys,
the deck and the conversion of diagrams to and from paths.

By Theorems~\ref{thm:width} and~\ref{thm:crankwidth} the cap is
feasible for ordinary rank throughout the two progressions and for
ordinary crank at \(k\ge1\) throughout the three progressions. The
corresponding exceptional counts are therefore precisely \(D\).
For rank at \(N=9,p=5\), \(s=2\) and
\[
 B=z^{-6}-z^{-5}+z^{-4}+z^{-2}+z^{-1}+z+z^2+z^4-z^5+z^6 .
\]
The exceptional centres are \(-5,0,5\) and the interval centres
are \(-2,0,2\), all with multiplicity one. Thus \(V=72\).

\begin{figure}[htbp]
\centering
\includegraphics[width=.96\linewidth]{slots.pdf}
\caption{Optimal slots for rank at size nine. Each dot uses one
partition of the indicated rank. Pair rows at opposite centres by
negating the column. The two central rows are invariant, accounting
for the two fixed objects. The variation is $3\cdot8+3\cdot16=72$.}
\label{fig:slots}
\end{figure}

Modified rank gives \(D=0\) by Theorem~\ref{thm:interval}.
For ordinary crank at \(k=0\) the single orbit has spread \(8,10,12\)
respectively. The first two exceed the cap and are treated separately
in Section~\ref{sec:ordinarycrank}.

\clearpage\part{Formal verification and conclusions}\label{part:7}
The formal record follows the mathematical arguments above. Finite tests of stored outputs are independent of the general existence proof.

\section{Formal verification in Lean}\label{sec:lean}
The accompanying archive keeps two Lean source trees, \texttt{construction}
and \texttt{optimization}, to preserve their import paths. All paths below
are relative to the indicated tree. Some modules occur in several builds.
A declaration count therefore cannot measure the number of independent
mathematical results. The evidence supplied with the two developments
records earlier checks. The stored-wire supplement has its own ledger.

\subsection{Rank cycles, boundary matching and strip transfers}
Work in \texttt{construction}.

The accompanying Lean~4.37.1 sources use the standard distribution.
They represent a partition by a weakly decreasing list of positive
natural numbers. The lemma \texttt{partsEq} identifies membership in
the finite enumeration at size \(n\) with precisely the shape condition
and sum \(n\). The empty list has rank zero. To avoid fractions the
coefficient code stores twice the energies \(T,Q,D\) used above.
Signs are stored as exponents modulo two.

\begin{table}[htbp]
\centering
\caption{Entry points in the formalisation. Names are relative to
\texttt{OPAC} in the first two data rows and \texttt{OPAC.Port} thereafter.}
\label{tab:lean}
\small
\begin{tabular}{lll}
\toprule
File & Declaration & Role\\
\midrule
\texttt{Bridge.lean}&\texttt{Bridge.signedBridge}&Definite lattice match\\
\texttt{Third.lean}&\texttt{Cell.threeSignedIdentities}&All three coefficient matches\\
\texttt{Outside.lean}&\texttt{endMatch}&Removal of lattice terms\\
\texttt{Descent.lean}&\texttt{labelledMatch}&Triangular descent\\
\texttt{Universal.lean}&\texttt{fiveLift}, \texttt{sevenLift}&Two-sided labelled maps\\
\texttt{Main.lean}&\texttt{pointLaws}&Single-input evaluation\\
\texttt{DirectRank.lean}&\texttt{Direct.raw}&Unlabelled walk\\
\texttt{DirectRank.lean}&\texttt{Direct.adj}&Two inverse directions\\
\texttt{DirectMain.lean}&\texttt{Direct.OPAC5}, \texttt{Direct.OPAC7}&Cycle laws\\
\bottomrule
\end{tabular}
\end{table}

The signed matches store the map together with its closure, involution
and parity proofs. The recursion that follows an alternating path uses
the accessibility proof obtained from finiteness. The residue checks in
\texttt{Tables} and \texttt{EndTable} evaluate the finite decoration lists
in the kernel. The passage to all integer indices and the induction
over partition sizes are separate proofs. The concluding theorems have
no rank-count or asymptotic hypotheses. Their reported axioms are
propositional extensionality, classical choice and quotient soundness.

In \texttt{Direct.lean}, \texttt{OPAC.Strip.pair} and
\texttt{progress} establish Lemma~\ref{lem:perfect}.
The function \texttt{shrink} uses \texttt{removeMatched} to splice
equal-port wires. The file \texttt{RoundRate.lean}
proves the one-round capacity inequality and the two resulting
integer bounds. The transposition example is checked in
\texttt{RoundSharp.lean}. The measure in \texttt{less} is erased from
\texttt{solve}. The proof in \texttt{DirectNine.lean} checks the
proposal list and the individual path entries of Example~\ref{ex:nine}.
The file \texttt{SmallFigures.lean} proves the displayed hook
transfer, the forced size-four orbit and the size-five seven-cycle.
The theorem \texttt{signedNine} verifies the full orbit of
\texttt{turn5 1}. The six round sizes at $n=24$ are checked on
the recorded wire table in \texttt{RecordedRounds}.

\paragraph{Reading the sources.}
The file \texttt{anc/signed/EntryPoints.lean} checks the fully qualified
names in Table~\ref{tab:lean}. The file \texttt{DirectMain.lean} gives the final assertion as a predicate
\texttt{Statement} on an ordinary function from lists to lists.
It includes preservation of membership in the partition set, the rank
formula for every iterate, the two inverse laws, the exact period at
each input and the equation \(fJf=J\). To examine just the lifted map,
\texttt{Main.lean} provides \texttt{point}, which takes a modulus flag, a size, a rank, a proof of the
progression condition and a pair consisting of a shape and a label.
The flag is false for five and true for seven. Its specification
requires the input to belong to one of the two indicated fibres with
the label in range.

The reflection and orbit results for the ordered-port action are in
\texttt{DirectReflections.lean} and \texttt{DirectCounts.lean}.

\paragraph{The main Lean statement.}
In the namespace \texttt{OPAC.Port.Direct} the source reads
\begin{verbatim}
theorem OPAC5 (k : Nat) : Statement 5 (5*k+4) (turn5 k) :=
  complete false _ _
\end{verbatim}
Here \texttt{Statement} has the meaning above. The theorem
\texttt{OPAC7} uses \texttt{7*k+5} and \texttt{turn7 k}.
The kernel checks the formal propositions. It does not certify the
translation of every prose step, novelty, priority, the scope intended
by the problem's author, or performance measurements.

\paragraph{The Ferrers action.}
Section~\ref{sec:grid} has its own build in \texttt{anc/grid}.
Its files use the namespace \texttt{OPAC.Grid}. The theorem
signatures in \texttt{GridMain.lean} are
\begin{verbatim}
theorem OPAC5 (k : Nat) : Laws 5 (5*k+4)
theorem OPAC7 (k : Nat) : Laws 7 (7*k+5)
\end{verbatim}
The predicate \texttt{Laws} concerns \texttt{forward} and
\texttt{backward}, the two directions of \(g\).
Theorem~\ref{thm:grid} uses \texttt{ferrers} and \texttt{between}.
The equality of the root counts follows from \texttt{pureBalance}.
The declaration \texttt{notSorted} proves Proposition~\ref{prop:gridorder}.
The two examples of incompatible keys are checked in \texttt{GridCases.lean}.
The file \texttt{SmallOrbit.lean} checks both orbits of Figure~\ref{fig:grid}
and the prefix counts of Example~\ref{ex:grid}. The operation and bit
bounds are in \texttt{GridCost.lean} and \texttt{GridBits.lean}.

The proof uses finite presentations of rank classes. The program
computing an image uses a table of counts. Run \texttt{bash verify.sh}
in \texttt{anc/grid} to replay the 68 modules and inspect the dependencies
of the four operations \texttt{forward}, \texttt{backward},
\texttt{jump} and \texttt{transport}. This audit checks Lean declarations
and their bodies. It does not inspect machine code.

\paragraph{Verification boundary.}
The signed files are in \texttt{anc/signed}. Use \texttt{bash verify.sh}
in each of the signed and grid directories separately. For the strip construction run \texttt{bash check.sh} in \texttt{anc}
after the signed build. The entry points \texttt{five} and \texttt{seven}
in \texttt{OPAC.Port.Hybrid} prove the same \texttt{Statement} on
ordinary partitions. \texttt{Coordinates.lean} removes the first row and
column recursively. If the remainder has width \(w\) and length \(l\),
the original dimensions are \(w+1+a_1\) and \(l+1+b_1\).
The successive pairs therefore record precisely the strip multiplicities.
The file proves inversion, rank and conjugation. \texttt{SelectStrip.lean}
checks the block choice and its laws. \texttt{Residual.lean} and
\texttt{Extension.lean} restrict adjacent bijections by splicing paths and
construct the reflected action on the remainder.
\texttt{Movement.lean} counts deleted cells in successive diagonal hooks
on the selected domain. \texttt{Patch.lean} proves the rectangle corner
and dimension obstruction.

The hybrid definition uses classical choice of uniquely specified
coordinates and endpoints. The kernel verifies the permutation laws.
The ten files from \texttt{Measure.lean} through \texttt{Corollary.lean}
in the build order prove the compression bound, tail estimates and movement
inequalities for this same action. The declarations \texttt{corollary},
\texttt{brackets}, \texttt{endpoint} and \texttt{means} use integer inequalities
and positive rational approximants. The file \texttt{RealCuts.lean} then gives a self-contained
real formulation. A nonnegative real is a bounded, downward closed,
rounded set of nonnegative rationals strictly below it. The empty
set represents zero. For $d\ge1$, take $d^\rho$ to be the supremum
of the positive rational powers from below. The cut for $d^{a/b}$
contains $x/y$ precisely when $x/y<j/t$ for some $t>0$ with
$j^b\le t^b d^a$. The same rule gives zero for $d=0$ and $a>0$.

The proof represents a cut by the supremum of $A(t)/t$ with
$A(t)u\le A(tu)$ and $A(t)\le Ct$. The lemma \texttt{sumCut}
shows that pointwise addition of these numerators represents
ordinary cut addition, using a common multiple to refine two
rational approximations. The lemma \texttt{powerSup} gives the
least-upper-bound property. The declaration \texttt{positiveRealLimit}
takes every positive real cut as input. It proves that the average
and the stated limit are real cuts and that eventually, in either
direction, subtracting $1/M$ from a rational strictly below the
first value gives a negative rational or one strictly below the
second. This is the two-sided convergence assertion. No external
library of real powers or Python execution is used in this proof.
Files \texttt{strips.py},
\texttt{check\_strips.py} and \texttt{density.py} supply the evaluator,
finite checks and coverage calculation.

\paragraph{An executable strip extension.}
For either direction, each cancellation walk needs at most
$|Y(n)|$ signed transfers. Indeed, record the partition on the starting
side just before each transfer. The first is outside the strip domain
and every later one is inside it. A repeated state would therefore have
two predecessors. Undoing the strip and signed maps gives the same
predecessor in both cases, contradicting minimality of the first repetition.
This argument applies separately at each rung of the ladder.

The evaluator in \texttt{HybridTotal.lean} uses $2^{n-1}$ as a safe limit
per walk. Every partition is a composition, and a composition is determined
by the cuts in the $n-1$ gaps between consecutive units. No list of
partitions is needed to set this limit. Peeling recovers the hook coordinates
by induction on the number of rows, so the coordinate check also succeeds.
The theorems \texttt{executableLaws} and \texttt{inverseLaws} establish
the cycle laws and both inverse identities for the executable signed
implementation. The bound counts calls to a signed transfer, without
bounding the work inside one call.

The program \texttt{strips.py} is separate code. It agreed with
this evaluator in both directions on all 2,242 partitions of 4, 9, 14, 19
and 24 for $p=5$ and of 5 for $p=7$. That is a test, not a proof about
the Python program.

\paragraph{Agreement with stored wires.}\label{sec:wires}
The tables store labelled maps for selected small sizes. For each source
port the assertion checks the original signed map, the forward lookup
and the inverse lookup. A wire counts once, including both directions.
The general cycle theorem and the total evaluator do not require
these tables. In particular, a run of the compiled comparison program
is separate from the kernel proof.

The original development checks the 850 wires at sizes 4, 9 and 14
modulo five. A second development covers the further 10,423 wires in
Table~\ref{tab:wires}. Every entry has a kernel proof.

\begin{table}[htbp]\centering
\caption{Stored-wire verification. The original 850 wires
are outside these totals.}\label{tab:wires}
\begin{tabular}{rrrrr}\toprule
Size & Modulus & Wires & Kernel checked & Pending\\\midrule
5 & 7 & 98 & 98 & 0\\
19 & 5 & 2,450 & 2,450 & 0\\
24 & 5 & 7,875 & 7,875 & 0\\
\midrule Total & & 10,423 & 10,423 & 0\\\bottomrule
\end{tabular}\end{table}
In \texttt{Whole.lean}, \texttt{confirmed5}, \texttt{confirmed19} and
\texttt{confirmed24} state that at every residue, partition and port the
forward and inverse lookups agree with the signed map. The declaration
\texttt{current} lists all 10,423 addresses once each, with both
directions and no address left over. These statements have no
remaining hypotheses. They depend only on propositional extensionality,
classical choice and quotient soundness.

\paragraph{How the tables were checked.}
The walks for different wires pass through many of the same steps of the
second coefficient family. In \texttt{Shared.lean} a recorded
alternating walk is proved to compute the match of
Theorem~\ref{thm:allcoeff} at \(k=2\) once its individual steps are
checked. The 51,270 distinct steps needed are then proved once each and cited.
\texttt{Ladder.lean} treats the descent to smaller sizes in the same way.
The recorded walks are untrusted input, since the kernel checks every step.
A clean build compiled and replayed all 2,117 modules from source.

\subsection{Optimal actions and their algorithms}\label{sec:formalopt}
Work in \texttt{optimization}.
\subsubsection{Verification of Theorem~\ref{thm:universal}}
The separate directory \texttt{anc/optimal} contains a standalone
Lean~4.37.1 development. Run \texttt{bash verify.sh} there for a clean
build and kernel replay. It adapts earlier modules to allow
\(p=3\). Its 51 modules overlap the earlier project and should not be
added to its count as distinct results.

In \texttt{OPAC.Variation.Perm}, \texttt{Laws} specifies residue
advancement, periodicity and reversal on the given finite world.
\texttt{Closure.lean} proves quotient existence and parity. The
declaration \texttt{universal} in \texttt{Universal.lean} gives the lower
bounds, equivalence and simultaneous attainment for an arbitrary
finite quotient satisfying the histogram equation. The declaration
\texttt{complete} in \texttt{Closure.lean} also handles necessity of
the quotient. \texttt{defect} uses integer ceiling division at zero,
equal to exact division by the parity lemma. The reported dependencies
of both main declarations are propositional extensionality, choice and
quotient soundness.

\paragraph{Refinements.}
In \texttt{Ceiling.lean}, \texttt{spectrum} and
\texttt{ceilingAttained} preserve the enumeration and weight map while
changing the involution. The declaration \texttt{slackIdentity}
in \texttt{Slack.lean} uses twice the displayed identity to avoid
division. In \texttt{EqualityB.lean}, \texttt{largeWindow} and
\texttt{noOuter} justify the finite range in \texttt{slackEquality}.
For Proposition~\ref{prop:countoptimal}, \texttt{restore} reconstructs
a deck for any capped action, \texttt{inventoryB} forces its counts
at the optimum and \texttt{labelling} identifies the fibres.
The result \texttt{leastEnumeration} counts the subtype of
permutations minimal against all capped competitors. Its numerator
and denominator use \texttt{factorAt} on the object histogram and
the two centre histograms, respectively.

\paragraph{Evaluation.}
In \texttt{PrefixRoute.lean}, the namespace \texttt{OPAC.Route}
contains \texttt{encode}, \texttt{decode}, \texttt{correct} and
\texttt{optimalStep}. The last theorem identifies the returned
successor with an optimal action on the supplied deck under the
encoding hypotheses and prescribed exceptional-copy count.
\texttt{queries} bounds the counted queries and \texttt{polynomial}
proves the budget inequality for supplied depth and cost bounds.
For a supplied deterministic machine, \texttt{Table.lean}
proves the tree laws, table entries and charged bounds for both
directions, including \texttt{roundTrip}. For a single padded block,
\texttt{IndexRange.lean} proves the prefix and leaf laws, the decoded
index identity and the $L+4$ query charge. In \texttt{DirectStep.lean},
\texttt{Direct.computed} proves agreement with the abstract step and
the bound on both object traversals under the direct access hypotheses.
The files \texttt{PartitionDP.lean}, \texttt{PathCount.lean} and
\texttt{OrderedPath.lean} verify the two continuation recurrences,
the counts of distinct accepted words, the charged bounds and
ordered decoding followed by encoding. The inverse identities for the abstract predecessor and its
query charge are in \texttt{InverseRoute.lean}.

\paragraph{Connecting the representations.}
Run \texttt{bash verify.sh} in \texttt{anc/codecs} after the partition
build. The rank files identify a row and a column removed at each
step with the next pair of Frobenius coordinates. The crank files use
\texttt{CrankCoords.lean} and prove inversion for the two multiplicity
lists. The two directions in \texttt{FibrePaths.lean} check that an
accepted word gives valid data of the prescribed size and weight,
and conversely that valid data with the prescribed first pair and
comparison mode give an accepted word. The lemmas \texttt{fixedRank}
and \texttt{fixedCrank} test equality with the reflected object.
\texttt{Orientation.lean} separates equality from the two possible
directions of the first unequal pair.

The cost functions in \texttt{Conversion.lean} charge by the lengths
of the lists scanned and emitted. With $N$ cells, reading and
reconstructing the rank coordinates costs at most $2+N(5N+8)$.
For the two crank multiplicity lists together the corresponding
bound is $2(2+N(4N+6))$, excluding the initial conversion to crank
data and its inverse. In \texttt{Roots.lean}, evaluation of all $N+2$
keys after the table build adds at most $(N+2)C$ charges.
The file \texttt{RootRoute.lean} includes selection of the first
pair. For a given key the ordered path-to-index and index-to-path
maps are inverse and each costs at most $(N+1)(C+m+1)$ after the
table has been built. The first pair adds at most $C+m$ charges
to the continuation bound. The two
keys at zero count fixed objects and representatives of free pairs.

For a known quotient support bound $[-R,R]$, \texttt{QuotientCost.lean}
recovers the coefficients by iterating
$B_i=P_{i-h}-P_{i-h-1}+B_{i-p}$ for $2R+1$ steps per position,
where $P_j=[z^j]P$. This uses $2(2R+1)^2$ histogram reads. If
$0\le P_j\le M$, the absolute value of every computed coefficient
is at most $(2R+1)M$. Testing $c_i\ge0$ on $[-R-1,R+1]$ and the
central condition is sufficient, since all further coefficients vanish.

These are component bounds. The file
\texttt{Blocks.lean} verifies that scanning a list of block lengths
and taking prefix sums are inverse indexing operations, each
examining at most the number of blocks. There is a labelling
difference at zero. The abstract construction reverses the
remaining indices after reserving the first $s'$ fixed copies.
The adjacent pairing used in the implementation is equivalent.
If there are $m$ copies, send $s'+2j$ to $s'+j$ and $s'+2j+1$
to $m-1-j$, leaving the fixed indices unchanged.
The declaration \texttt{equivalent} checks the intertwining relation
and \texttt{onto} checks the reverse indexing.
The file \texttt{Worked.lean} checks the two central examples,
including the quotient products, the failed capacity test and
the variation $32$ in Figure~\ref{fig:central}.

\paragraph{A complete charge for the ordered evaluator.}
For ordinary rank and crank the Lean evaluator takes a partition of
size $N\ge2$, a half-period $h$ and a direction. It returns a
partition or signals a missing slot. Write
\[
\begin{aligned}
 E&=1+N(2N+2)+9N+10+2(2+N(4N+6))+2+N(5N+8),\\
 U&=E+4(N+1)+(N+1)(C+m+1)+C+1,\\
 D_{\rm build}&=(2N+3)\big((6(2N+1)+1)(2(N+2)+4)+1\big).
\end{aligned}
\]
The charge for either direction is at most
\[
 N+1+2(S+NSC)+(N+2)C+D_{\rm build}+2U+4(2N+3)+3.
\]
Expanding gives a degree-eleven polynomial with leading term
$18N^{11}$. The declaration \texttt{OPAC.Engine.polynomial}
checks the full expansion of this upper bound.
The bound counts two table builds, one for the histogram and one
for navigation. Each of the $2N+3$ centres uses at most three
coefficient evaluations, each with at most $2(2N+1)$ histogram
probes. The charge allows two scans of the histogram per probe.
The two block scans use at most $2(2N+3)$ blocks each.
The term $E$ allows both encoding costs and the split or join of
crank data, including the successive cuts for transposition.
The units here are the table operations above, list passes charged
by length, and fixed groups of scalar operations per probe, block
or routing step. These are mathematical charges, with no conversion
to elapsed time. Bit operations are counted separately below.

In \texttt{anc/engine}, \texttt{endToEnd} proves this bound even on
failure and proves that every returned diagram is a partition of
the input size. A stronger statement in
\texttt{anc/alignment/Runtime.lean} excludes failure.
Suppose $h>0$, the histogram $P$ computed from the accepted paths
satisfies $P=HB$ in the centred convention, $B$ vanishes
outside $[-N,N]$, and the test~\eqref{eq:utest} holds for $B$ and
the fixed count computed from the same paths. Then for either
direction \texttt{OPAC.Engine.runtime} produces a partition of
size $N$ within the displayed charge. Its statistic advances by one
modulo $p$ in the forward direction and decreases by one in reverse.
The proof of \texttt{advance} reads the difference from the first
pair, checks both exceptional offsets modulo $p$ and accounts for
the sign change when the representative is reflected.

Here is how the hypotheses enter the proof. The recurrence
recovers the two multiplicities $c_i,d_i$ at each centre.
At zero, \texttt{rowsProper} uses the parity of $B_0$ and the
central capacity test to verify that the reserved copies fit and the
remaining copies pair evenly. Away from zero the reflected blocks
have equal multiplicities. To count all slots at weight $w$,
\texttt{correctTotals} writes the exceptional indicator as the
sum of the interval indicators at $w-1$ and $w+1$ minus the
indicator at $w$. Summing over centres gives exactly $P_w$.
At zero, \texttt{zeroSplit} separates the fixed slots and the two
orientations of the free slots. Thus the input index lies in a
block. The proof of \texttt{safeMove} checks the output index
after rotating and changing representative. The output path
decodes to a partition of the required size.

\paragraph{From a diagram to an optimal orbit.}
For rank on $N=5k+4,7k+5$ with $k\ge0$, and for crank on
$N=5k+4,7k+5,11k+6$ with $k\ge1$, take $p$ to be the
corresponding modulus. The declarations \texttt{rankEndToEnd}
and \texttt{crankEndToEnd} in \texttt{alignment/EndToEnd.lean}
prove that the two branches of \texttt{execute} return mutually
inverse maps within the displayed charge. The forward map has
exact period $p$, advances the statistic modulo $p$, is reversed
by the prescribed involution and attains the simultaneous bounds
above. These two declarations exclude the initial crank sizes, treated
next. The charge applies to the ordered Lean evaluator.

\begin{proof}
The path bijection identifies the entries of the precomputed
histogram with the partition counts, including the separate count
of fixed objects. Thus the partition coefficient identities and
capacity estimates supply the hypotheses of \texttt{runtime}.
For the stronger conclusion, index each diagram by a block, copy
and position. Encoding and decoding are inverse, including at
weight zero where the orientation of a free pair must be retained.
Rotation preserves the block and copy and adds one to the residue.
Reflection negates the position and exchanges the designated
copies, so conjugating rotation gives inverse rotation. The residue
distinguishes all $p$ positions. These are the coordinate and
permutation checks in \texttt{CoordinatesExec} through
\texttt{LawsExec}.

Each block has spread at most $p+1$. The only signed jumps are
$1-p,1,p+1$. If $L$ and $U$ count the first and last types,
summing the signed jumps around the cycles gives
$p(L-U)=|X|$, where $X$ is the set of diagrams. Consequently
total variation equals $2(p-1)(|X|/p+U)$.
A jump of $p+1$ can occur only at the bottom of an exceptional
copy, so its centre and copy index identify the source uniquely.
For the coefficient witness with ordinary and exceptional counts
$C_i,T_i$, respectively, we have
$B_i=C_i+T_{i-1}-T_i+T_{i+1}$ and $s\le C_0+T_0$.
Hence $-B_i\le T_i$ and $(s-B_0)/2\le T_0$.
Thus $d_i\le T_i$, even at zero, and $U\le\sum_i T_i$.
The variation lower bound forces equality. The exceptional-orbit
lower bound under the spread cap and the charge per exceptional
orbit then give the claimed minimum count. See \texttt{Price},
\texttt{BoundExec} and \texttt{OptimalExec}.
\end{proof}

\paragraph{The initial crank sizes.}
At $k=0$ the spread is $8$, $10$ or $12$, so the cap $p+1$ fails for
$p=5$ and $p=7$ and the test~\eqref{eq:utest} does not hold there.
The declaration \texttt{undispatched} in
\texttt{alignment/InitialCases.lean} shows that \texttt{execute} then
returns no partition for some inputs, for example $(4)$ at $p=5$.
At $p=11$ it already returns the correct cycle in both directions.
We therefore define \texttt{dispatch} in \texttt{alignment/Initial.lean}.
For crank with $(p,N)=(5,4),(7,5),(11,6)$ it reads the neighbour of the
input in a stored cycle of $p$ partitions. For all other inputs it calls
\texttt{execute}.

The kernel checks the three stored cycles against the full lists of
$5,7,11$ partitions. The declarations \texttt{initialFive},
\texttt{initialSeven} and \texttt{initialEleven} are indexed by $p$. Each proves that
both directions of \texttt{dispatch} give inverse maps with exact period
$p$, the residue law and reversal by $I$, that the cranks from zero are
those in the table of Section~\ref{sec:ordinarycrank}, and that
$W$, $\Delta$ and the total variation have the values listed there. They also prove
that every admissible action equals this one. The declaration
\texttt{crankDispatched} combines these cases with
\texttt{crankEndToEnd}, whose statement is unchanged. For all $k\ge0$,
\texttt{rankBest} and \texttt{crankBest} state the common conclusion.
One action, computed in both directions by \texttt{dispatch}, has exact
period $p$ and simultaneously has the least spread, the least maximum jump and the
least total variation among all admissible actions.

The dispatched evaluator is charged at most $N+8$ more than the bound
above. This covers one further pass to sum the input and at most seven
scalar tests. In the table branch the comparisons, the output and two
passes over the stored cycle are charged as well and stay within the
same bound. The total is a polynomial of degree eleven with leading term
$18N^{11}$, expanded in \texttt{pricedPolynomial}.

\paragraph{Bit operations.}
The unit charges treat numbers of growing length as single registers.
To remove this convention, let \(|x|\) be the number of binary digits of
\(x\), with \(|0|=1\). Charge \(|x|\) for reading, copying or testing
\(x\), charge \(|x|+|y|\) for a sum, difference or comparison, and charge
\(|x|\,|y|\) for a product or a division with remainder. With
schoolbook arithmetic one unit stands for a bounded number of operations
on single bits. The functions in \texttt{BitTable} to \texttt{BitTotal}
follow the recursion of the evaluator and charge each scalar operation
at its actual operands, including the list counters, the two table
builds, the construction of the deck and both conversions of diagrams.

The operand sizes are as follows. Every table entry is at most
\(2^{(2N+1)N}\). Hence a root count and each partial sum of a row are at
most \((N+1)^2\) times as large. The computed coefficients of \(B\) are at most
\(6(N+1)^4\) times as large, block multiplicities at most \(32(N+1)^4\)
times, and sums over all blocks at most \(384(N+1)^5\) times. All these
numbers have \(O(N^2)\) digits. States, parts and path symbols have
\(O(\log N)\) digits, and registers involving the half-period have
\(O(\log N+\log h)\) digits. Put \(L=|h|\) and
\(\omega=(2N+L+16)^2\). Every scalar operation then costs at most a fixed
multiple of \(\omega\). Two table builds dominate. They scan
\(O(N\cdot N^4\cdot N^2\cdot N^4)\) entries.
The declaration \texttt{OPAC.Bits.dispatchLe} proves
that for every partition of \(N\ge2\), every \(h\) and either direction the
dispatched evaluator costs at most
\[
 36(N+1)^{11}(2N+L+16)^2 .
\]
For fixed \(h\) this is a polynomial of degree thirteen in \(N\). The
bound is not claimed to be sharp. It concerns the stated bit costs of the
Lean definitions. Allocation, pointer moves and the running time of
compiled code are not modelled.

\paragraph{Other numberings and the Python program.}
The program \texttt{optimal.py} is a separate implementation. It differs
from the ordered evaluator in two choices. By default it numbers the
paths of a key by a rounding rule. It also lists all interval
blocks of a key before the exceptional ones, whereas Lean lists blocks by
centre. Neither choice affects the conclusions.

To see this, let \(c\) be any bijective numbering of the paths of each key by
an initial segment, and take the slot blocks in any order. Write \(G\)
for the map that reads a diagram's number, moves the slot and returns the
diagram with the resulting number, and \(F\) for the ordered action. Let
\(\Sigma\) send a diagram to the one whose ordered address is the address
read by \(c\), after moving the index to the same slot in the serial
block list. The key and orientation are unchanged, so \(\Sigma\)
preserves the weight and commutes with the reflection, and
\(G=\Sigma^{-1}F\Sigma\). Period, residue law, reversal, spread, largest
jump, total variation and the number of exceptional orbits are therefore
the same for \(G\) and \(F\). The file \texttt{Codings.lean} proves this
in \texttt{evaluated} and \texttt{evaluateOrder}.

For the rounding rule take the binary prefix tree of a key, with ordered
lists of children bisected, and the bisected interval of the same size.
Give the pair of roots the common size as joint count. When a node pair has joint
count \(m\), and \(r_b,c_j\) are the joint counts with one node replaced by its
child \(b\) or \(j\), give the pair of children the count
\[
 \left\lfloor\frac{r_bc_j}m\right\rfloor\ (b=j),\qquad
 \left\lceil\frac{r_bc_j}m\right\rceil\ (b\ne j),
\]
or zero if \(m=0\). Rows and columns still add up, since
\(\lfloor x\rfloor+\lceil k-x\rceil=k\) for integral \(k\). At the leaves this
leaves a permutation matrix. Descending the second tree along the
nonzero counts gives a bijection, and exchanging the trees inverts it.
This is \texttt{paired} in \texttt{Rounding.lean}. It uses two-way
rounding~\cite{KnuthRound} on a pair of trees.

In \texttt{Variants.lean} the four combinations are defined on
partitions, and \texttt{rankVariant} and \texttt{crankVariant} prove
the conjugation and the simultaneous optimality for each of them at all sizes
covered by \texttt{rankEndToEnd} and \texttt{crankEndToEnd}. The definitions
transcribe the Python functions by hand, so the theorems are about the Lean
definitions. As a test of the transcription, both programs were run in both
directions on every partition at the progression sizes in certain ranges.
For rank these are \(4\le N\le24\) at \(p=5\) and \(5\le N\le26\) at
\(p=7\). For crank they are \(9\le N\le24\), \(12\le N\le26\) and
\(17\le N\le28\) at \(p=5,7,11\). For each of the four combinations all 28{,}986
directional outputs agree. The option \texttt{centre\_order} of
\texttt{optimal.py} selects the Lean block order. With it and
\texttt{rounded=False} the program follows the ordered evaluator itself, whose list
form \texttt{executeReference} in \texttt{engine/Reference.lean} is
proved equal to \texttt{execute}.

\paragraph{Binary words.}
The declaration \texttt{OPAC.Words.binaryWords} in
\texttt{BinaryWords.lean} proves the optimization bounds for actual
triples of distinct positions. It supplies both inputs to
\texttt{WordProfile.lean}. For clarity, the kernel proof uses an
independent recurrence. Let \(H_n(t)\) count triples of sum \(t\) in
\(0,\ldots,n-1\). Removing the initial position or subtracting one
from all entries gives
\[
 H_{n+1}(t)=H_n(t-3)+
 \max\{0,\lfloor(t-1)/2\rfloor-\max(1,t-n)+1\}.
\]
Indeed the added triples are \((0,b,t-b)\). For \(2t\le3(n-1)\)
the first difference \(H_n(t)-H_n(t-1)\) is the number of
solutions of \(2a+3b=t-3\) in nonnegative integers minus
\(\max(0,\lfloor(t-n+1)/2\rfloor)\).
Taking the first difference of the proposed convolution cancels
all but its endpoints. The two expressions agree by residue classes,
and reversal supplies the other half. The fixed triples are enumerated
directly. \texttt{WordSize.lean} proves the cardinality and converts
the formal cost to the displayed polynomial in Theorem~\ref{thm:words}.
The script \texttt{triples.py}
checks every three-element subset for the 21 eligible lengths through 65.

\paragraph{Further formal results.}
The earlier development in \texttt{anc/partition} uses starting
indices in the text and midpoint indices internally. For a step \(b\)
the conversion is \(j\mapsto j+bh\).
\texttt{CountFormula.lean} counts actual permutations.
\texttt{RankConclusion.lean} proves the modified-rank bounds and
\texttt{VariationFull.lean} gives the sharp optima for both statistics.
\texttt{VariationProgression.lean} treats the exceptional crank orbits.
In \texttt{rankSharp} and \texttt{crankSharp} the lower bounds for unit
step range over all actions reversed by the reflection. For the crank this
is the full scope of Theorem~\ref{thm:crankwidth}. The first
assertion of Theorem~\ref{thm:width} also covers rank actions without that
symmetry, for which the lower bound is the written argument given there.

The proofs include the rank and crank comparisons used above.
For rank a partial-fraction calculation starts an induction on
Durfee squares. For crank the comparison starts at \(m=2\), the
least index needed here. For the five-core crank,
\texttt{CoreAllPowers.lean} establishes the positivity threshold,
\texttt{CoreXiong.lean} gives the action and
\texttt{CorePartitions.lean} proves both optima at size 34.
These conclusions take no external positivity theorem as an input.

The mixed products are signed matches in \texttt{MixedProduct.lean}.
The formal product proof can splice directly in the marked charge
coordinates. The dissections in \texttt{MixedResidue.lean} hold at
every degree. They use integer vectors modulo the constant vector,
encoding the relation \(1+\zeta+\cdots+\zeta^{p-1}=0\).
The file \texttt{MixedRoot.lean} gives the corresponding
specialisations at roots of unity. The Python comparisons through \(q^{700}\) are independent
checks. Run \texttt{verifyUniversal.sh}, \texttt{replay.sh} and
\texttt{verifyExtras.sh} as described in \texttt{anc/partition/README.txt}.
The smaller displays also have Lean statements. In \texttt{anc/optimal},
\texttt{fromCounts} is the second proof of necessity, \texttt{middle} and
\texttt{parityCount} give the range of middle positions and the parity
count, \texttt{rotationJump} gives the comparison with rotation, and
\texttt{twoOnes} treats the words with two ones. The drop
identity~\eqref{eq:drops} is \texttt{fallsQuotient} and the
test~\eqref{eq:dropcriterion} is \texttt{seedTest}. In
\texttt{RankTables.lean} the kernel checks the table for \(N<39\)
in Section~\ref{sec:modified} and the blocks and total variation at size nine
in Figure~\ref{fig:slots}, and \texttt{recognition} proves the
telescoping step used with~\eqref{eq:reduced}.

See the build notes in \texttt{anc/README.md} for the scope of the
clean rebuild and the earlier verification records.

\section{Discussion and open problems}\label{sec:questions}
At size nine the signed and boundary maps already disagree on the
successor of \((7,2)\). Both satisfy the rank and reflection laws.
The minimum-variation deck in Figure~\ref{fig:slots} answers a further
question about this same finite set. Its three exceptional orbits are
forced under the spread cap. Thus producing a successor, evaluating
it economically, and controlling its rank displacement are different
requirements.

\paragraph{Locality.}
Can a rule on Ferrers diagrams advance the rank with the prescribed
reflection on every orbit without an exceptional branch?
The obstruction in Section~\ref{sec:strips} specifies a restriction
that any proposed move set must address. A small change in integer
rank alone gives no bound on the number of individual cells transferred.

\paragraph{Beyond the spread cap.}
When the test in Theorem~\ref{thm:universal} fails, the lower bound
on variation still applies. What additional orbit types are needed
to compute the exact minimum in that regime? The two-one words in
Appendix~\ref{app:words} show why quotient positivity alone cannot
answer the question with prescribed reflection.

\paragraph{Restrictions on the arrows.}
A cycle inventory specifies the integer values to be visited. A
restriction on which two objects may be neighbours asks for a compatible
labelling of those visits. The size-nine obstruction in
Section~\ref{sec:nine} and the quotient obstruction in
Theorem~\ref{thm:eight} give two tests for such a refinement.
A useful algorithmic question is whether a restricted labelling,
when it exists, also admits efficient access to one successor.

\paragraph{Authorship and computational assistance.}
Simon Watts directed the research and used ChatGPT and Codex extensively
for mathematical development, drafting, implementation, literature
review and verification. Claude commented on earlier work and assisted
with partition counts, stored tables, the executable strip extension,
initial crank cases, alternative numberings, rounding, bit costs,
the shared-step proofs of the stored tables, additional proofs,
independent finite checks, comparison tests and exposition. The signed and
optimization developments were prepared separately before consolidation.
Formal verification applies only to the indicated statements.

\paragraph{Availability.}
The paper, its source and the accompanying archive are at
\url{https://github.com/SimonRJ/opac-001/tree/main/solution}.
The text is available under CC BY 4.0 and the code under the MIT
licence. This preprint has not been refereed.

\clearpage
\appendix
\section{Signed-set conventions and path reversal}\label{app:sign}
The path convention is fixed by Lemma~\ref{lem:splice}.
For an implementation, retain the summand and every copy index as
part of a vertex. A change of sign does not change those indices.
Starting at a retained vertex, apply the full match first. If the
image is retained, stop. Otherwise apply the complementary match
and repeat. In this description the full match is used once more
than the complementary match. Reading the traversed edges backwards
therefore starts with the same kind of edge. This is the reason the
inverse needs neither a stored orientation nor a search through
previous evaluations.

In the labelled calculation a sign is represented by its parity
exponent. The projection to a partition discards auxiliary data only
at the specified endpoint. During cancellation two vertices with
the same partition and different ports remain distinct. See
Sections~\ref{sec:extract} and~\ref{sec:divide} for the two uses of
this convention.

\section{Coefficient input for the signed expansions}\label{app:coefficient}
Appendices~\ref{sec:garvan}--\ref{sec:five} use the same \(T,\sigma\),
coefficient sets and lattice tags as Section~\ref{sec:fe}. The
partition component is given by \eqref{eq:reduced} and the signed
lattice component by Table~\ref{tab:tags}. The coefficient matching
theorem is Theorem~\ref{thm:allcoeff}. For the definite lattice
correspondence we use Lemma~\ref{lem:bridge}.
\paragraph{Signed input.}
We use the coefficient matching theorem of Theorem~\ref{thm:allcoeff},
which supplies a match on every \(Y_k(i,N)\). Its construction uses
neighbouring powers. In the mixed-base calculation the intermediate
vertices \(M_m\) are unrestricted partitions of the second size, carrying
the opposite sign. Pair them first with equal partitions of rank at most
\(c-3\). For the remaining pairs remove the first column of a partition
of rank at most \(c\) on the first side, discard zero rows and prepend a
row of length \(\ell(\lambda)+c-1\), omitting a zero row. This changes
the size by \(c-1\) and leaves the two boundary exceptions specified
below. See~Section~\ref{sec:fe} for the inverse and boundary checks.

For passage to generating functions the scalar calculation in
Section~\ref{sec:fe} takes place before reducing powers of \(z\)
modulo \(p\). The mixed-base proof uses the actual matches. The
dissections only require their signed sums.
\section{Two mixed-base Hecke--Rogers expansions}\label{sec:garvan}

Garvan asks for combinatorial proofs of the four expansions in
Theorem~2.4 of~\cite{Garvan} (preprint, Section~6, Problem~2).
Theorem~\ref{thm:allcoeff} treats the products in (2.18) and (2.20).
We now treat the products in (2.19) and (2.21). In each case the
translation decreases the power by one, so the proof needs only
the partition move of Section~\ref{sec:fe} and a quadratic descent.

For \(k=1,2\), set \(d=3-k\) and write
\[
 G_k(z,q)=\mathcal R(z,q^d)\,\frac{1-z^k}{1-z}
 \prod_{j\ge1}(1-q^{kj})(1-z^kq^{kj})(1-z^{-k}q^{kj}).
\]

\begin{theorem}\label{thm:mixed}
The following identities admit coefficientwise sign-reversing
involutions with the theta factors written as bilateral sums.
\begin{align}
 G_1(z,q)
 &=\sum_{b\ge0}\sum_{i=-b}^b
   \sigma(i) z^i q^{b(3b+1)/2-i^2}(1-q^{2b+1}),
   \label{eq:mixedone}\\
 G_2(z,q)
 &=\sum_{b\ge0}\sum_{i=-2b}^{2b+1}
   \sigma(b) z^i q^{3b^2+2b-T(i)}(1+q^{2b+1}).
   \label{eq:mixedtwo}
\end{align}
\end{theorem}

To compare \eqref{eq:mixedtwo} with (2.21) in Garvan's preprint~\cite{Garvan},
pair the terms at \(i=-m\) and \(i=m+1\) and put
\[
 U_j=\sum_{m=0}^j (z^{-m}+z^{m+1})q^{-m(m+1)/2}.
\]
The right side becomes
\[
 \sum_{n\ge0}\sigma(n)q^{3n^2+2n}U_{2n}
 -\sum_{n\ge1}\sigma(n)q^{3n^2-2n}U_{2n-2}.
\]
In particular the second upper limit is \(2n-2\), since \(n=b+1\)
in the term carrying \(q^{2b+1}\). This agrees with the second
upper limit in (2.21) of~\cite{Garvan}. As a check, extending it to
\(2n\) would introduce \(z^{-2}q^{-2}\) at \(n=1,m=2\).

\begin{proof}
The Jacobi triple product gives
\[
 (1-z)G_k(z,q)=
 \mathcal R(z,q^d)\sum_{m\in\mathbb Z}\sigma(m)z^{km}q^{kT(m)}.
\]
Pairing \(m\) and \(1-m\) gives the reduced interval
\eqref{eq:reduced} with one copy of each partition and energy
\(N=kT(m)+d|\lambda|\). Denote the resulting signed set at \(z^i q^N\)
by \(F\). Write \(H\) for the lattice terms on the corresponding
right side and \(Y(i,N)=F\sqcup(-H)\). Tag the first and second terms
of \(1\mp q^{2b+1}\) by \(A\) and \(B\), respectively.
At fixed \(b\) the least lattice energy is \(b(b+1)/2\) for \(k=1\)
and \(b(b+1)\) for \(k=2\). Thus each coefficient is finite and
negative energies give empty sets.

We match
\[
 Y(i,N)\sqcup \sigma(d)Y(i-1,N'),\qquad
 N'=N+d(i-1)+kT(d).
\]
As in~Section~\ref{sec:fe}, first retain only the lower bound on the
power on both sides. Put \(c=i-km\). The second side uses index
\(m+d\), so its rank bound is \(c-3\) since \(kd=2\).
The two partition signs are both \(\sigma(m)\), and
\[
 N'-kT(m+d)=N-kT(m)+d(c-1).
\]
Consequently the same intermediate vertices \(M_m\) and the same
column deletion and row insertion apply. The only exposed vertices are
\[
\begin{array}{c|ccc}
 &i&N&\text{sign}\\ \hline
 Z_m&km&kT(m)&\sigma(m)\\
 W_m&km+2&kT(m)-d&-\sigma(m)
\end{array}
\]
from the empty partition at \(c=0\) and \(c=2\), respectively.

For the lattice terms keep \(b\) and the tag fixed and send \(i\)
to \(i-1\) whenever both powers occur. For \(k=1\) the energy changes
by \(2i-1\) and the sign reverses. For \(k=2\) the energy changes by
\(i-1\) and \(\sigma(d)=-1\) reverses the sign. The table lists all
exposed lattice terms, using the original power \(i\) even on side~1.
Each column gives the partition partner of the indicated tag.
\[
\begin{array}{ccr|cc}
 k&\text{side}&i&A&B\\ \hline
 1&0&-b&Z_{-b}&W_{-b-2}\\
 1&1&b+1&W_{b-1}&Z_{b+1}\\
 2&0&-2b&Z_{-b}&W_{-b-1}\\
 2&1&2b+2&W_b&Z_{b+1}
\end{array}
\]
Indeed, on side~0 the two energies are the minimum at \(b\) and
that minimum plus \(2b+1\). On side~1 subtract \(2b+1=N'-N\)
from each to recover the original energy. These values and the
signs of \(-H\), including the side factor, give the displayed pairs.
For each \(k\), every \(Z_m\) and \(W_m\) occurs exactly once as
\(b\) ranges over the nonnegative integers.

Reflect \(m\) to \(1-m\) on \(L_m\) and to \(1-m-2d\) on
\(U_m,M_m\), whenever the partner is allowed. On \(M_m\) the
reflection is always allowed. Lemma~\ref{lem:splice} then removes
the extra vertices as in~Section~\ref{sec:fe}.
After \(t\) translations the energy is
\[
 N+t\bigl(d(i-1)+kT(d)\bigr)-dT(t).
\]
This is eventually negative. Starting at that empty coefficient
and splicing backwards gives the required match on \(Y(i,N)\).
\end{proof}

\paragraph{Matching the products themselves.}
For completeness the substitution of the Jacobi product in all four
expansions can also be made by signed matches. For a monomial \(y=z^k\)
and a base \(v\) equal to a positive power of \(q\), write
\[
 \prod_{i\ge1}(1-v^i)(1-yv^{i-1})(1-y^{-1}v^i).
\]
The last two factors specify strict lists \(P,B\) of nonnegative and
positive integers, respectively. The charge coordinates in the proof
of Lemma~\ref{lem:bridge}, with arbitrary charge \(t\) and no marked
position \(j\), identify them with \((t,\lambda)\) of signed weight
\(\sigma(t)y^t v^{T(t)+|\lambda|}\). The first factor gives a strict
positive list \(U\). Toggle the largest part of \(U\cup\lambda\),
moving one copy from \(U\) to \(\lambda\) if present in \(U\), and
otherwise from \(\lambda\) to \(U\). This reverses sign and leaves
only empty \(U,\lambda\), giving the bilateral sum.

Multiplication by \(1-z\) is reversible at the level of these
matches. Indeed, for a difference of two finite signed Laurent
polynomials \(A\), a match at power \(i\) in \((1-z)A\) pairs
\(A_i\sqcup(-A_{i-1})\). Start below the support and splice upward
by Lemma~\ref{lem:splice}. Finiteness holds at every fixed energy.
This justifies the cancellation in both bases. For the averaged
version of (2.18) clear the factor \(1/2\) by taking two copies and
transpose the lattice coordinates in the second copy.

\section{The seven-dissection of the rank series}\label{sec:seven}

Garvan~\cite[preprint, Sections~5--6]{Garvan} asks for a
Hecke--Rogers proof of Dyson's rank theorem at seven and of the
corresponding seven-dissection. We derive the entire dissection
from Theorem~\ref{thm:allcoeff}. The third family supplies the
third row of an invertible sine matrix. On three of the projections
the inverse matrix leaves just two lattice sums to evaluate.

Let \(\zeta\) be a primitive seventh root of unity. Write
\([G]_i\) for the part of \(G\) supported on powers congruent to
\(i\) modulo seven, retaining the original powers of \(q\), and put
\(R_i=[\mathcal R(\zeta,q)]_i\), reading subscripts modulo seven. Put
\[
 x=q^7,\qquad t=q^{49},\qquad \mathcal E=\prod_{n\ge1}(1-t^n),\qquad
 j(y;t)=\sum_{n\in\mathbb Z}\sigma(n)y^n t^{T(n)},\qquad j_r=j(x^r;t).
\]
Define \(c_r=\zeta^r+\zeta^{-r}\), \(d_r=\zeta^r-\zeta^{-r}\) and
\[
 \mathcal M_r=\frac{\mathcal R(x^r,t)}{1-x^r}
     -\begin{cases}0&r=1,\\1&r=2,3.\end{cases}
\]
These are the mock terms in the classical dissection. Indeed,
separating the Durfee square and the two partitions on its sides gives
\[
 \frac{\mathcal R(x^r,t)}{1-x^r}
 =\sum_{n\ge0}\frac{t^{n^2}}
 {\prod_{h=0}^{n}(1-x^r t^h)\prod_{h=1}^{n}(1-x^{-r}t^h)} .
\]

\par
\begin{theorem}[Seven-dissection]\label{thm:seven}
In this notation the dissection in
\cite[Chapter~2]{AB} is
\begin{align*}
 R_0&=(c_1-1)\frac{\mathcal E^2j_3}{j_1j_2}+(2-c_1)\mathcal M_1,
 & R_1&=q\frac{\mathcal E^2}{j_1},\\
 R_2&=c_1 q^2\frac{\mathcal E^2j_2}{j_1j_3}+(c_1-c_2)q^{-5}\mathcal M_3,
 & R_3&=(1+c_2)q^3\frac{\mathcal E^2}{j_2},\\
 R_4&=-c_2 q^4\frac{\mathcal E^2}{j_3},
 & R_5&=0,\\
 R_6&=-(1+c_3)q^6\frac{\mathcal E^2j_1}{j_2j_3}
       +(c_2-c_3)q^{-1}\mathcal M_2 .
\end{align*}
See also \cite[preprint, (1.5), (1.6) and (1.16)]{GS}.
\end{theorem}

\begin{proof}
We first invert the three identities.
Write \(H_k(z,q)\) for the signed generating function of the lattice
terms \(H_k(i,N)\), and \(U,V\) for the unmarked series of \(Q,D\)
with their signs from Section~\ref{sec:fe}. At \(z=1\), the three
identities of Theorem~\ref{thm:allcoeff} give
\[
 H_1(1,q)=U=\prod_{n\ge1}(1-q^n)^2,\qquad
 H_3(1,q)=2U+4V=6U.
\]
In particular
\begin{equation}\label{eq:seven-unmarked}
 U=V .
\end{equation}
Set \(b_1=b_2=1,\ b_3=2\), and define
\[
 K_k=\frac{\zeta^{-4k}(1-\zeta)}{b_k}H_k(\zeta,q),\qquad
 \Theta_r=\sigma(3-r)q^{T(4-r)}j_r\qquad(1\le k,r\le3).
\]
Pair the theta indices \(m\) and \(1-m\). The class \(m\equiv4\)
cancels. For \(m=7n+r-3\) we have
\[
 T(m)=49T(n)+7rn+T(4-r),\quad
 \zeta^{-4k}\bigl(\zeta^{km}-\zeta^{k(1-m)}\bigr)=d_{kr}.
\]
The remaining six classes thus give
\begin{equation}\label{eq:seven-transform}
 K_k=\sum_{r=1}^3 d_{kr}\Theta_r\mathcal R(\zeta,q),\qquad
 \Theta_r\mathcal R(\zeta,q)=-\frac17\sum_{k=1}^3 d_{kr}K_k .
\end{equation}
Indeed \(\sum_{k=1}^3d_{kr}d_{ks}=-7\) for \(r=s\) and vanishes
otherwise, by summing over all seven residues and halving.

\paragraph{The weights after inversion.}
Put \(u=a-1,\ v=b-1\). Modulo seven,
\[
 2(Q-4)\equiv u^2+4uv+v^2,\qquad 2(D-4)\equiv3(u^2+v^2).
\]
In the inverse formula average each summand with its transpose.
The multiplier of a signed point of either form becomes
\(-d_3/14\) times the appropriate weight
\begin{align*}
 W_Q&=d_r c_{u-v}
   +d_{2r}(c_{u+2v}+c_{2u+v})+d_{3r}c_{3(u+v)},\\
 W_D&=d_{3r}\bigl(c_{3(u+v)}+c_{3(u-v)}\bigr).
\end{align*}
For instance, the two second-family powers become \(4\pm(u+2v)\)
modulo seven. Multiplying by \(\zeta^{-8}(1-\zeta)\) gives
\(d_3c_{u+2v}\) before averaging. The factor \(1/2\) for the third
family accounts for \(b_3\).

\paragraph{The product terms and the zero component.}
At energy \(4\) modulo seven both forms require \(u=v=0\) modulo
seven, since \(3\) and \(-1\) are quadratic nonresidues. For the
definite form \(D(1+7a,1+7b)=4+49D(a,b)\), so
\[
 [V]_4=[U]_4=q^4\mathcal E^2.
\]
The weights are constant on this projection. Each
\(\Theta_r R_{4-T(4-r)}\) is therefore a constant times \(q^4\mathcal E^2\).
Reading the leading coefficient from the partitions of \(1,3,4\)
gives respectively \(1,1+c_2,-c_2\) for the leading coefficients
of \(R_1,R_3,R_4\), proving their formulas.

For \(R_5\) take \(r=1\) and energy \(1\) modulo seven.
Up to transposition and simultaneous negation, the possible
\((u,v)\) are \((1,0),(1,3)\) for \(Q\) and \((1,2),(1,-2)\)
for \(D\). Their weights are \(d_2\) on both \(Q\)-classes and
\(-d_2\) on both \(D\)-classes. Thus \eqref{eq:seven-unmarked}
gives \(\Theta_1R_5=0\).

\paragraph{The three remaining projections.}
Project the inverse formula for \(r\) to energy \(4-r^2\) modulo seven.
It selects \(\Theta_rR_{\nu_r}\), where
\(\nu_r=4-r^2-T(4-r)\) is \(0,-1,-5\), respectively.
Divide \(u,v\) by \(r\) in \(\mathbb F_7\).
The following table lists all solutions up to transposition and
negation, simultaneous for \(Q\) and independent for \(D\).
The column headed by size counts the distinct
ordered residues in each orbit.
\[
\begin{array}{cccl}
 \text{form}&(u/r,v/r)&\text{size}&\text{weight}\\ \hline
 Q&(1,-1)&2&d_r+5d_{3r}\\
 Q&(1,-3)&4&d_r-2d_{3r}\\
 Q&(3,3)&2&d_r-2d_{3r}\\
 D&(0,2)&4&2d_{2r}-2d_{3r}\\
 D&(3,3)&4&2d_{3r}-d_r
\end{array}
\]
To verify the table, put \(s=u/r,\ w=v/r\). The equations are
\((s+2w)^2=3w^2-2\) and \(s^2=4-w^2\), respectively. Testing
\(w=0,\pm1,\pm2,\pm3\) gives the listed pairs. The weights follow
from \(d_i c_j=d_{i+j}+d_{i-j}\).

Let \(A_r\) denote the signed \(Q\)-sum for the single ordered class
\((u,v)\equiv(r,-r)\), and \(B_r\) half the signed \(D\)-sum
for the entire orbit of \((0,2r)\).
Subtract the common weight \(d_r-2d_{3r}\) from the \(Q\)-rows
and add it to the \(D\)-rows. Equation~\eqref{eq:seven-unmarked}
shows that the total is unchanged. Only two rows survive, giving
\begin{equation}\label{eq:seven-two}
 \Theta_rR_{\nu_r}=-d_3d_{3r} A_r
 -\frac{d_3}{7}(d_r-4d_{3r}+2d_{2r})B_r .
\end{equation}

\paragraph{The cone sum.}
Set \(a=1+r+7m,\ b=1-r+7n\). Then
\[
 Q(a,b)=4-r^2+49Q(m,n)-7r(m-n).
\]
For \(r=1\) we have \(a=2+7m\), \(b=7n\), so the cone and its
signs are unchanged. For \(r=2,3\) the positive part requires
\(m\ge0,\ n\ge1\), and the negative part requires \(m<0,\ n\le0\).
Thus the positive part loses the points with \(n=0,\ m\ge0\), and
the negative part gains those with \(n=0,\ m<0\). Together these
changes subtract the entire line \(n=0\) with sign \(\sigma(m)\).
Its series after removing \(q^{4-r^2}\) is
\(\sum_m\sigma(m)t^{T(m+1)}x^{-rm}=j_r\).
Using the symmetry of \(H_1\) and its first-family identity gives
\[
 A_r=q^{4-r^2}\bigl(H_1(x^r,t)-\mathbf1_{r>1}j_r\bigr)
     =q^{4-r^2}j_r\mathcal M_r .
\]

\paragraph{The definite sum.}
Write \(S(a)=a(3a+1)/2\) and
\(L_u=\sum_{m\in\mathbb Z}\sigma(1+u+7m)q^{S(1+u+7m)}\).
The axial classes give \(B_r=L_0(L_{2r}+L_{-2r})\).
Here \(L_0=-q^2\mathcal E\) by Euler's pentagonal number theorem. For \(u=2r\)
expand the squares in \(L_{\pm u}\) and replace \(m\) by \(-m\) in
\(L_{-u}\). This yields
\[
 L_u+L_{-u}=-q^{2+(3u^2-7u)/2}
  \sum_{m\in\mathbb Z}\sigma(m)t^{m(3m-1)/2}
    x^{3um}(1+x^u t^m).
\]
The quintuple product identity in the required form is
\begin{equation}\label{eq:seven-quint}
 \sum_{m\in\mathbb Z}\sigma(m)t^{m(3m-1)/2}y^{3m}(1+yt^m)
       =\mathcal E\frac{j(y^2;t)}{j(y;t)} .
\end{equation}
For a short verification, multiply both sides by \(j(y;t)\).
Both resulting series \(F\) satisfy
\(F(ty)=t^{-1}y^{-4}F(y)\), by shifting the summation index.
It suffices to compare powers \(0,1,2,3\) of \(y\). On the left the
coefficient of \(y^i\) is
\[
 \sigma(i)\sum_m\left(
 t^{6m^2+(1-3i)m+T(i)}-t^{6m^2+(5-3i)m+T(i-1)}\right).
\]
The odd coefficients vanish by \(m\mapsto-m\) and \(m\mapsto1-m\),
respectively. The even ones are \(\mathcal E,-\mathcal E\) by separating even and
odd indices in Euler's series, as on the right.

It follows that
\[
 B_r=q^{4+6r^2-7r}\mathcal E^2\frac{j_{4r}}{j_{2r}},\qquad
 (B_1,B_2,B_3)=\mathcal E^2\left(q^3\frac{j_3}{j_2},
    -q^7\frac{j_1}{j_3},-q^2\frac{j_2}{j_1}\right),
\]
using \(j_{7-u}=j_u\) and \(j_{7+u}=-x^{-u}j_u\).
The coefficients of \(A_r,B_r\) in \eqref{eq:seven-two} simplify
by \(1+c_1+c_2+c_3=0\) to
\[
 \begin{array}{c|cc}
 r&A_r&B_r\\ \hline
 1&2-c_1&c_1-1\\
 2&c_3-c_2&-1-c_3\\
 3&c_1-c_2&-c_1
 \end{array}
\]
Dividing by \(\Theta_1=q^3j_1,\ \Theta_2=-qj_2,\ \Theta_3=j_3\) proves the
remaining three formulas.
\end{proof}

\section{The five-dissection by the same projection}\label{sec:five}

The same argument recovers Ramanujan's five-dissection
\cite[Section~4]{Garvan} using only $H_1,H_2$ at the common base $q$.
Use the notation of Section~\ref{sec:seven} with $\zeta$ now a primitive
fifth root, $x=q^5$, $t=q^{25}$, and all projections modulo five.
Here $\mathcal M_r=\mathcal R(x^r,t)/(1-x^r)-1$ for both $r=1,2$.

\begin{theorem}[Five-dissection]\label{thm:five}
Writing $R_i=[\mathcal R(\zeta,q)]_i$ with the actual powers of $q$
retained, we have
\[
\begin{aligned}
 R_0&=\mathcal E^2j_2/j_1^2+d_2^2\mathcal M_1,&
 R_1&=q\mathcal E^2/j_1,& R_2&=c_1q^2\mathcal E^2/j_2,\\
 R_3&=-c_1q^3\mathcal E^2j_1/j_2^2+d_1d_2q^{-2}\mathcal M_2,&
 R_4&=0 .
\end{aligned}
\]
\end{theorem}

\begin{proof}
Set $K_k=\zeta^{-3k}(1-\zeta)H_k(\zeta,q)$ for $k=1,2$ and
$(\Theta_1,\Theta_2)=(-qj_1,j_2)$. Group the triangular indices of
$\sum_m\sigma(m)\zeta^{km}q^{T(m)}$ in classes $3\pm r$ modulo five.
The class $3$ cancels under $m\mapsto1-m$, and the sums at $3-r$
give $\sigma(3-r)q^{T(3-r)}j_r$ before the root factor, since $j_{5-r}=j_r$. Thus
\[
 K_k=\sum_{r=1}^2 d_{kr}\Theta_r\mathcal R(\zeta,q),\qquad
 \Theta_r\mathcal R(\zeta,q)=-\frac15\sum_{k=1}^2 d_{kr} K_k ,
\]
since the matrix $(d_{kr})$ squares to $-5I$.

Put $u=a+1$, $v=b+1$. By Table~\ref{tab:tags}, averaging the
weights at $(a,b)$ and $(b,a)$ makes $\Theta_r\mathcal R$ the signed
cone sum at energy $Q$ with extra multiplier $-d_2W_r/10$, where
\[
 W_r=d_r c_{u-v}+d_{2r}(c_{u+2v}+c_{2u+v}).
\]
The cone sign here is the sign in $H_1$. We have
$2Q\equiv4+u^2+4uv+v^2$ and $2D\equiv4+3u^2+3v^2$ modulo five.
At $Q\equiv0$ the residue pairs $(u,v)$ up to exchange and
simultaneous negation are $(0,1),(1,1)$, on which $W_1=0$.
This gives $R_4=0$. At $Q\equiv2$ only $(0,0)$ occurs, with
$W_r=2(d_r+2d_{2r})$. Substituting $a=-1-5s$, $b=-1-5w$ reverses
the cone sign and gives $Q=2+25Q(s,w)$. The unweighted sum is
$-q^2H_1(1,t)=-q^2\mathcal E^2$, giving $R_1,R_2$.

It remains to project $\Theta_r\mathcal R$ at $2-r^2$ for $r=1,2$.
Substitution modulo five gives the following complete table,
again up to exchange and simultaneous negation.
\[
\begin{array}{c|cc}
 & (u,v) & W_r \\ \hline
 Q &(r,2r)&d_r+2d_{2r}\\
 Q &(r,-r)&d_r-3d_{2r}\\
 D &(0,r)&\text{---}
\end{array}
\]
Write $U_r$ for the full signed cone sum in this projection without
the multiplier and $V_r$ for its restriction to the second row.
By \eqref{eq:seven-unmarked} the full sum can be evaluated on $D$.
The axis $a=-1+5s$ contributes $-q\mathcal E$ by Euler's identity, and
$b=-1\pm r+5w$ contributes
\[
 -\sigma(r)q^{1+(3r^2-5r)/2}
 \sum_{w\in\mathbb Z}\sigma(w)t^{w(3w-1)/2}x^{3rw}
 (1+x^rt^w).
\]
Here we negated $w$ in the minus class. Counting both orders and
using \eqref{eq:seven-quint} gives
\[
 U_r=2\sigma(r)q^{2+(3r^2-5r)/2}\mathcal E^2 j_{2r}/j_r .
\]
For $V_r$ use $a=-1+r-5s$, $b=-1-r-5w$ and the transpose.
The weight is $q^{2-r^2}t^{Q(s,w)}x^{r(s-w)}$. The positive region
is $s\le0,w<0$ and the negative region is $s>0,w\ge0$.
Relative to the reversed cone in $(s,w)$, the correction is exactly
the line $s=0$ with sign $\sigma(w)$. It contributes $j_r$, so
\[
 V_r=2q^{2-r^2}\bigl(j_r-H_1(x^r,t)\bigr)
    =-2q^{2-r^2}j_r\mathcal M_r .
\]
Finally $[\Theta_r\mathcal R]_{2-r^2}=
-d_2\big((d_r+2d_{2r})U_r-5d_{2r}V_r\big)/10$.
Using $j_4=j_1$, $d_2^2=c_1-2$ and $d_1d_2=c_2-c_1$ yields
the stated $R_0,R_3$.
\end{proof}

\section{Finite residual counts and hook lists}\label{app:finite}
Here the symbols \(L,p\) and the strip coordinates refer to
Section~\ref{sec:strips}. We count the diagrams that need a fallback.
\paragraph{Reproducible counts.}
For \(L\ge1\) put \(u=L\bmod 2p\). The number of unselected positions is
\(r(L)=u-p\mathbf1_{\{u\ge p,\ u\ {\rm odd}\}}\).
To enumerate them, start at the left of the middle interval of length
$u$ and skip its central $p$ positions when the indicated condition holds.
The file \texttt{ResidualCount.lean} proves that this enumeration is
one-to-one and exhaustive. Since $r$ has period $2p$, summing over
$s_i=L-1$ independently at each position gives the following series.
Thus the exact generating function of the residual diagrams, including
the empty one, is
\[
 \sum_{D\ge0}q^{D^2}
 \prod_{i=1}^D\frac{\sum_{j=0}^{2p-1}r(j+1)q^{ij}}{1-q^{2pi}} .
\]
For the table, truncate at $D=\lfloor\sqrt n\rfloor$ and replace
each geometric factor $(1-q^a)^{-1}$ by
$\prod_{j=0}^9(1+q^{a2^j})$. The lemma \texttt{binaryExpansion} gives exactly the
terms through exponent $1023a$, sufficient since $n<1024$.
For the total use the ordinary Durfee product with two geometric
factors at each $i$. To check both finite polynomials, evaluate
at $b=2^{640}$ modulo $b^{n+1}$ and divide by $b^n$, discarding
the remainder. The sum of the coefficients is less than $b$ in
each case, so there is no carry. The lemma \texttt{Strip.Series.extract}
proves this digit rule. The six checks in \texttt{TableShares}
include the size bound and rounding to four decimal places. These are
coverage figures and give no bound on the running time of a residual walk.

\paragraph{From coefficients to hook lists.}
Write $s_i=j+2p b$ with $0\le j<2p$. A code $(j,t,b)$ records the
index $0\le t<r(j+1)$ in the unselected positions and a quotient
$0\le b<1024$. Periodicity gives $r(s_i+1)=r(j+1)$.
For $n<1024$, every hook in a diagram of size $n$ has $s_i\le n$,
so the quotient bound loses no terms. The numerator supplies the
choices of $t$ and the binary product supplies the choices of $b$.
Their combined exponent is $i s_i$. Read the hooks in decreasing
order of $i$ and add the square $D^2$.
In \texttt{HookCodes.lean}, \texttt{exactCount} identifies the residual
coefficient with the count of coded lists of the given weight, and
\texttt{censusNodup} excludes repetitions. In \texttt{ResidualDeck.lean},
\texttt{censusIff} and \texttt{censusUnique} show that the decoded lists
are exactly the legal unselected hook lists of that weight, each appearing
once, when $n<(d+1)^2$ and the sum stops at $d$.

\paragraph{From hook lists to partitions.}
A hook with $s_i$ and first coordinate $a_i$ is the pair $(L,a_i)$ with
$L=s_i+1$. Reversing the list gives the coordinates used for the strip
rule, and these are inverse to the reading of a diagram. For $n<1024$ and
$n<(d+1)^2$ the theorem \texttt{residualPopulation} therefore identifies
the residual coefficient with the number of partitions of $n$ that have no
selected block. The theorem \texttt{totalPopulation} identifies the
coefficient of the ordinary Durfee product with $P(n)$, using one geometric
factor for each of $a_i$ and $b_i$. The theorem \texttt{coverage} deduces
that the difference counts the partitions on which $T$ is a strip move and
that $P(n)>0$. The six theorems \texttt{partitions54} to
\texttt{partitions705} state the table in these terms, with each share
the nearest multiple of $0.0001\%$. These Lean statements are bounded by
$n<1024$. The series above for all degrees is proved in the text only.
\begin{center}
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
\(p\)&\(n\)&Direct share&\(p\)&\(n\)&Direct share\\
\midrule
5&54&83.1751\%&7&75&72.8908\%\\
5&254&99.2820\%&7&355&97.6807\%\\
5&504&99.9406\%&7&705&99.6800\%\\
\bottomrule
\end{tabular}
\end{center}

\section{A comparison for binary words}\label{app:words}
Use the centred position set and reversal of Section~\ref{sec:words}.
For example, the word supported on the two rightmost positions has
weight \(h+(h-1)=p-2\). Reversal sends it to the two leftmost positions.
\paragraph{A contrasting family.}
For words with two ones and any odd \(p=2h+1\ge5\), the same statistic
and reflection give \(s=h=|X|/p\). All orbits must therefore be
invariant. The triple argument is unnecessary here. The orbit containing
the maximum \(p-2\) also contains its negative, so every admissible
action has \(W=2(p-2)\). Rotation by the inverse of two gives such an
action. Indeed the only weight divisible by \(p\) is zero, and every
word of weight zero is fixed. Thus the cap fails for every odd
\(p\ge7\), even though the centred quotient \(z^{-(h-1)}(1+z^2+\cdots+z^{2h-2})\) is nonnegative.

\section{Theorem and verification index}\label{app:lean}
The following index uses the numbering of this manuscript. The source
file and a selected declaration identify an entry point. The accompanying
\texttt{declarations.tsv} gives the complete mapping supplied by the
two source projects, including auxiliary declarations. A related
declaration can formalize a step of a proof. Its precise hypotheses,
together with the scope in Section~\ref{sec:lean}, determine what has
been checked. The separate construction ledger also identifies informal
claims and finite tests. The letters in parentheses refer to the guide
to the main results and describe the selected formal scope. In particular,
the finite enumeration in Section~\ref{sec:intervals} is a computational
check (C), and the translation of the rational cuts into the usual real
limit is a written argument (W). The verification command produces
a file for each project in \texttt{log/}. Search its \texttt{-types.txt}
file for the qualified name in \texttt{declarations.tsv} to find the
statement, axiom report and direct dependencies of the type and proof.
The names \texttt{unpack}, \texttt{fitsBudget}, \texttt{density},
\texttt{exponential} and \texttt{firstRare} locate the five steps of
the strip estimate.

\begingroup\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}lp{.23\linewidth}p{.30\linewidth}p{.28\linewidth}@{}}
\toprule No. & Result & Source file & Entry point\\\midrule\endhead
\ref{thm:main} & Rank cycles (D) & \texttt{DirectMain.lean} & \texttt{OPAC5}\\
\ref{thm:lift} & Signed bijections (D) & \texttt{Universal.lean} & \texttt{fiveLift}\\
\ref{lem:splice} & Splicing (P) & \texttt{Splice.lean} & \texttt{splice}\\
\ref{prop:fe} & Functional equation (P) & \texttt{Functional.lean} & \texttt{path}\\
\ref{lem:first} & First family (P) & \texttt{Slice.lean} & \texttt{first}\\
\ref{lem:bridge} & Lattice bijection (P) & \texttt{Bridge.lean} & \texttt{signedBridge}\\
\ref{lem:weighted} & Weighted groups (P) & \texttt{Weighted.lean} & \texttt{halfSpec}\\
\ref{lem:flat} & Flat groups (P) & \texttt{Flat.lean} & \texttt{flat}\\
\ref{thm:allcoeff} & Coefficient matchings (P) & \texttt{Third.lean} & \texttt{threeSignedIdentities}\\
\ref{lem:perfect} & Matching (P) & \texttt{Direct.lean} & \texttt{legal}\\
\ref{prop:support} & Port reduction (P) & \texttt{Direct.lean} & \texttt{shrink}\\
\ref{prop:axis} & Reflection axes (P) & \texttt{DirectCounts.lean} & \texttt{fixedInteger}\\
\ref{thm:grid} & Ferrers cycles (P) & \texttt{Ferrers.lean} & \texttt{ferrers}\\
\ref{prop:gridorder} & Boundary order (P) & \texttt{GridResults.lean} & \texttt{notSorted}\\
\ref{thm:strips} & Strip extension (P) & \texttt{Hybrid.lean} & \texttt{five}\\
\ref{cor:moments} & Coverage and movement (P) & \texttt{RealCuts.lean} & \texttt{positiveRealLimit}\\
\ref{thm:universal} & Reflected cycles (D) & \texttt{Universal.lean} & \texttt{universal}\\
\ref{cor:fixed} & Fixed-point threshold (D) & \texttt{FixedThreshold.lean} & \texttt{fixedOptimum}\\
\ref{prop:attainable} & Attainability (P) & \texttt{Ceiling.lean} & \texttt{ceilingCount}\\
\ref{prop:slack} & Equality cases (P) & \texttt{Slack.lean} & \texttt{exactJump}\\
\ref{thm:criterion} & Interval criterion (P) & \texttt{Recover.lean} & \texttt{forcedQuotient}\\
\ref{prop:countoptimal} & Counting optima (D) & \texttt{EqualityB.lean} & \texttt{leastEnumeration}\\
\ref{thm:words} & Binary words (P) & \texttt{BinaryWords.lean} & \texttt{binaryWords}\\
\ref{thm:interval} & Modified ranks (P) & \texttt{RankConclusion.lean} & \texttt{quotientBound}\\
\ref{lem:tailbound} & Lemma (P) & \texttt{TailBound.lean} & \texttt{integerTailBound}\\
\ref{thm:width} & Optimal rank (P) & \texttt{RankConclusion.lean} & \texttt{rankSharp}\\
\ref{cor:one} & One exception (P) & \texttt{RankConclusion.lean} & \texttt{singleSharp}\\
\ref{cor:variation} & Rank variation (D) & \texttt{RankConclusion.lean} & \texttt{rankSharp}\\
\ref{thm:crank} & Crank intervals (P) & \texttt{TailFixedIdentity.lean} & \texttt{identityAt}\\
\ref{cor:repair} & Crank repair (P) & \texttt{VariationProgression.lean} & \texttt{deficitLiteral}\\
\ref{thm:crankwidth} & Optimal crank (D) & \texttt{CrankSharp.lean} & \texttt{crankSharp}\\
\ref{cor:othersteps} & Other steps (P) & \texttt{VariationFull.lean} & \texttt{rankAllSteps}\\
\ref{prop:intertwine} & Rank to crank (P) & \texttt{TransferCount.lean} & \texttt{interCount}\\
\ref{cor:core} & Five-core cycles (P) & \texttt{CoreXiong.lean} & \texttt{xiong}\\
\ref{thm:cut} & Crossing fibres (P) & \texttt{SpecificCut.lean} & \texttt{specificLower}\\
\ref{thm:eight} & Size 34 (P) & \texttt{CorePartitions.lean} & \texttt{eight\_partitions}\\
\ref{thm:prefix} & Prefix counts (H) & \texttt{PrefixRoute.lean} & \texttt{optimalStep}\\
\ref{thm:mixed} & Mixed products (P) & \texttt{MixedProduct.lean} & \texttt{productOne}\\
\ref{thm:seven} & Seven-dissection (P) & \texttt{MixedRoot.lean} & \texttt{rootDissection7}\\
\ref{thm:five} & Five-dissection (P) & \texttt{MixedRoot.lean} & \texttt{rootDissection5}\\
\bottomrule\end{longtable}\endgroup

\paragraph{Reproduction.}
Run \texttt{bash verify.sh} at the archive root with Lean 4.37.1.
The two source trees contain their own build notes
and must retain their separate module paths. Build the signed project
before the strip extension, then run \texttt{bash check-total.sh} in
\texttt{construction/anc}. For the optimization project use its
top-level \texttt{verify.sh}. For the independent stored-wire
supplement run \texttt{python3 build\_all.py 2} from a clean extraction.
It resumes after an interruption and needs about 7~GB of free memory.
Inspect the declaration types and axiom reports as well as the exit
status. The tests of Python output are recorded separately.


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt plus 1pt}
\bibitem{Dyson}
F.~J. Dyson, Some guesses in the theory of partitions,
\emph{Eureka} \textbf{8} (1944), 10--15.

\bibitem{ASD}
A.~O.~L. Atkin and P. Swinnerton-Dyer,
Some properties of partitions,
\emph{Proc. London Math. Soc.} (3) \textbf{4} (1954), 84--106.
\href{https://doi.org/10.1112/plms/s3-4.1.84}{doi:10.1112/plms/s3-4.1.84}.

\bibitem{Stanton}
D. Stanton, The rank and cranks,
\emph{Open Problems in Algebraic Combinatorics}, OPAC-001 through OPAC-005,
2 September 2019.
\url{https://realopacblog.wordpress.com/2019/09/02/rankcrank/}.

\bibitem{DC}
P.~G. Doyle and J.~H. Conway, Division by three,
\url{https://arxiv.org/abs/math/0605779}.

\bibitem{AG}
G.~E. Andrews and F.~G. Garvan, Dyson's crank of a partition,
\emph{Bull. Amer. Math. Soc.} (N.S.) \textbf{18} (1988), 167--171.
\href{https://doi.org/10.1090/S0273-0979-1988-15637-6}{doi:10.1090/S0273-0979-1988-15637-6}.

\bibitem{Propp}
J. Propp, Bijective proof of Ramanujan's congruence,
\href{https://mathoverflow.net/questions/119190}{MathOverflow question 119190} (2013).

\bibitem{Ram1919}
S.~Ramanujan, Some properties of \(p(n)\), the number of partitions of \(n\),
\emph{Proc. Cambridge Philos. Soc.} \textbf{19} (1919), 207--210.
\url{https://ramanujan.sirinudi.org/Volumes/published/ram25.html}.

\bibitem{BEK}
F. Breuer, D. Eichhorn and B. Kronholm,
Polyhedral geometry, supercranks, and combinatorial witnesses of
congruences for partitions into three parts,
\href{https://arxiv.org/abs/1508.00397}{arXiv:1508.00397}.

\bibitem{LLZ}
M. Li, H. Lin and W. J. T. Zang,
\emph{Explicit bijections of Ramanujan congruences based on rank and
crank}, preprint, \href{https://arxiv.org/abs/2612.39290v1}{arXiv:2612.39290v1}, 2026.

\bibitem{Garvan}
F.~G. Garvan, A new approach to the Dyson rank conjectures,
\emph{Ramanujan J.} \textbf{61} (2023), 545--566.
\href{https://doi.org/10.1007/s11139-021-00530-8}{doi:10.1007/s11139-021-00530-8}.
See also \href{https://arxiv.org/abs/2012.06676}{arXiv:2012.06676}.

\bibitem{BT}
J.~G. Bradley-Thrush,
Evaluation of Hecke--Rogers series and expansions of the rank function,
\emph{Ramanujan J.} \textbf{65} (2024), 1949--1970.
\href{https://doi.org/10.1007/s11139-024-00842-5}{doi:10.1007/s11139-024-00842-5}.

\bibitem{GM}
A.~M. Garsia and S.~C. Milne, A Rogers--Ramanujan bijection,
\emph{J. Combin. Theory Ser. A} \textbf{31} (1981), 289--339.
\href{https://doi.org/10.1016/0097-3165(81)90062-5}{doi:10.1016/0097-3165(81)90062-5}.

\bibitem{Franklin}
F. Franklin, Sur le d\'eveloppement du produit infini
\((1-x)(1-x^2)(1-x^3)(1-x^4)\cdots\),
\emph{C. R. Acad. Sci. Paris} \textbf{92} (1881), 448--450.

\bibitem{DQ}
P.~G. Doyle and C. Qiu, Division by four,
\url{https://math.dartmouth.edu/~doyle/docs/four/four.pdf}.

\bibitem{Hall}
P. Hall, On representatives of subsets,
\emph{J. London Math. Soc.} \textbf{10} (1935), 26--30.
\href{https://doi.org/10.1112/jlms/s1-10.37.26}{doi:10.1112/jlms/s1-10.37.26}.

\bibitem{BGRT}
K. Bringmann, K. Gomez, L. Rolen and Z. Tripp,
Infinite families of crank functions, Stanton-type conjectures, and unimodality,
\emph{Res. Math. Sci.} \textbf{9} (2022), article 37.
\href{https://doi.org/10.1007/s40687-022-00333-3}{doi:10.1007/s40687-022-00333-3}.
See also \href{https://arxiv.org/abs/2108.12979}{arXiv:2108.12979}.

\bibitem{BMR}
K. Bringmann, S.~H. Man and L. Rolen,
Unimodality of ranks and a proof of Stanton's conjecture,
\href{https://arxiv.org/abs/2209.12239}{arXiv:2209.12239} (2022).

\bibitem{AAcone}
P. Alexandersson and N. Amini,
The cone of cyclic sieving phenomena,
\emph{Discrete Math.} \textbf{342} (2019), 1581--1601.
\href{https://doi.org/10.1016/j.disc.2019.01.037}{doi:10.1016/j.disc.2019.01.037}.
See also \href{https://arxiv.org/abs/1804.01447}{arXiv:1804.01447}.

\bibitem{RSdihedral}
S. Rao and J. Suk, Dihedral sieving phenomena,
\emph{Discrete Math.} \textbf{343} (2020), article 111849.
\href{https://doi.org/10.1016/j.disc.2020.111849}{doi:10.1016/j.disc.2020.111849}.
See also \href{https://arxiv.org/abs/1710.06517}{arXiv:1710.06517}.

\bibitem{ChaoLiang}
C.-C. Chao and W.-Q. Liang, Arranging \(n\) distinct numbers on a line
or a circle to reach extreme total variations,
\emph{European J. Combin.} \textbf{13} (1992), 325--334.
\href{https://doi.org/10.1016/S0195-6698(05)80011-3}{doi:10.1016/S0195-6698(05)80011-3}.

\bibitem{LST}
Y.-J. Liao, M.-Z. Shieh and S.-C. Tsai, Arranging numbers on circles to
reach maximum total variations, \emph{Electron. J. Combin.}
\textbf{14} (2007), article R47.
\href{https://doi.org/10.37236/965}{doi:10.37236/965}.

\bibitem{Armstrong}
D. Armstrong, Lattice points and rational $q$-Catalan numbers,
\emph{Ann. Comb.} (2026).
\href{https://doi.org/10.1007/s00026-026-00819-9}{doi:10.1007/s00026-026-00819-9}.

\bibitem{FMR}
A. Folsom, J. Males and L. Rolen, Equidistribution and partition
polynomials, \href{https://arxiv.org/abs/2209.15114}{arXiv:2209.15114}.

\bibitem{Vallender}
S. S. Vallender, Calculation of the Wasserstein distance between
probability distributions on the line, \emph{Theory Probab. Appl.}
\textbf{18} (1974), 784--786.
\href{https://doi.org/10.1137/1118101}{doi:10.1137/1118101}.

\bibitem{NW}
A. Nijenhuis and H. S. Wilf,
\emph{Combinatorial Algorithms for Computers and Calculators},
2nd ed., Academic Press, 1978.

\bibitem{KnuthRound}
D. E. Knuth, Two-way rounding,
\emph{SIAM J. Discrete Math.} \textbf{8} (1995), 281--290.
\href{https://doi.org/10.1137/S0895480194264757}{doi:10.1137/S0895480194264757}.
See also \href{https://arxiv.org/abs/math/9504228}{arXiv:math/9504228}.

\bibitem{DysonSym}
F.~J. Dyson, A new symmetry of partitions,
\emph{J. Combin. Theory} \textbf{7} (1969), 56--61.
\href{https://doi.org/10.1016/S0021-9800(69)80006-2}{doi:10.1016/S0021-9800(69)80006-2}.

\bibitem{BG02}
A. Berkovich and F.~G. Garvan, Some observations on Dyson's new
symmetries of partitions,
\emph{J. Combin. Theory Ser. A} \textbf{100} (2002), 61--93.
\href{https://doi.org/10.1006/jcta.2002.3281}{doi:10.1006/jcta.2002.3281}.
See also \href{https://arxiv.org/abs/math/0203111}{arXiv:math/0203111}.

\bibitem{JiZang}
K.~Q. Ji and W.~J.~T. Zang,
Unimodality of the Andrews--Garvan--Dyson cranks of partitions,
\emph{Adv. Math.} \textbf{393} (2021), article 108053.
\href{https://doi.org/10.1016/j.aim.2021.108053}{doi:10.1016/j.aim.2021.108053}.
See also \href{https://arxiv.org/abs/1811.07321}{arXiv:1811.07321}.

\bibitem{BG08}
A. Berkovich and F.~G. Garvan, The BG-rank of a partition and its
applications,
\emph{Adv. in Appl. Math.} \textbf{40} (2008), 377--400.
\href{https://doi.org/10.1016/j.aam.2007.04.002}{doi:10.1016/j.aam.2007.04.002}.
See also \href{https://arxiv.org/abs/math/0602362}{arXiv:math/0602362},
whose equation numbers are cited here.

\bibitem{GKS}
F. Garvan, D. Kim and D. Stanton, Cranks and \(t\)-cores,
\emph{Invent. Math.} \textbf{101} (1990), 1--17.
\href{https://doi.org/10.1007/BF01231493}{doi:10.1007/BF01231493}.

\bibitem{Xiong}
H. Xiong, Sharp Euler-factor positivity for the BG-rank-refined five-core crank,
\href{https://arxiv.org/abs/2610.28186}{arXiv:2610.28186} (2026).

\bibitem{Wilf}
H. S. Wilf, A unified setting for sequencing, ranking,
and selection algorithms for combinatorial objects,
\emph{Adv. Math.} \textbf{24} (1977), 281--291.
\href{https://doi.org/10.1016/0001-8708(77)90059-7}{doi:10.1016/0001-8708(77)90059-7}.

\bibitem{AB}
G.~E. Andrews and B.~C. Berndt,
\emph{Ramanujan's Lost Notebook, Part III},
Springer, New York, 2012.
\href{https://doi.org/10.1007/978-1-4614-3810-6}{doi:10.1007/978-1-4614-3810-6}.

\bibitem{GS}
F.~G. Garvan and R. Sarma,
New symmetries for Dyson's rank function,
\href{https://arxiv.org/abs/2301.08960}{arXiv:2301.08960} (2023).

\end{thebibliography}
\end{document}